\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs}
\usepackage[left=26mm,right=26mm,top=26mm,bottom=26mm,headheight=15pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage{enumitem,needspace,fancyhdr,titlesec,xcolor}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{link}{HTML}{17545B}
\hypersetup{
  unicode=true, colorlinks=true, linkcolor=link, citecolor=link, urlcolor=link,
  pdfauthor={Kyeonghun Min},
  pdftitle={The Unlimiting Unleashing Hypothesis Conjecture (UUHC)},
  pdfsubject={Common unary chains on cyclotomic progressions},
  pdfkeywords={cyclotomic integers, tetration, path products, Kummer theory, unlikely intersections},
  pdfdisplaydoctitle=true, bookmarksnumbered=true, bookmarksopen=false
}

\setlist{itemsep=2pt,parsep=0pt,topsep=4pt,leftmargin=1.9em}
\setlist[enumerate,1]{label=(\arabic*)}
\titleformat{\section}{\large\bfseries}{\thesection.}{.6em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{.55em}{}
\titlespacing*{\section}{0pt}{3.1ex plus 1ex minus .4ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2.35ex plus .6ex minus .35ex}{.85ex}
\hypersetup{bookmarksdepth=2,linktoc=all}
\makeatletter
\renewcommand*\l@section{\vskip .82025pt plus .2pt\@dottedtocline{1}{0pt}{2.25em}}
\makeatother
\allowdisplaybreaks[1]
\newtheoremstyle{result}{8pt plus 2pt minus 1pt}{5pt plus 1pt minus 1pt}
  {\normalfont}{}{\bfseries}{.}{.55em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont\itshape(#3)}}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\lead}[1]{\par\addvspace{5.5pt plus 1.5pt}\noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Qa}{\overline{\mathbb Q}}
\newcommand{\V}{V_\star^\circ}
\newcommand{\cT}{\mathcal T}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\pre}{C_0}
\newcommand{\al}{\mathsf A}
\newcommand{\un}{\mathsf U}
\newcommand{\rr}{\mathsf R}
\newcommand{\ir}{\mathsf I}
\newcommand{\trd}{\operatorname{trdeg}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\F}{\mathbb F}
\newcommand{\GG}{\mathbb G_m}
\newcommand{\dd}{\mathrm d}
\newcommand{\dl}{\mathrm d\!\log}

\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{UUHC}{title}
\begin{center}
{\LARGE\bfseries The Unlimiting Unleashing\\[3pt] Hypothesis Conjecture (UUHC)\par}
\vspace{6pt}
{\large\itshape Common unary chains on cyclotomic progressions\par}
\vspace{15pt}
{\large Kyeonghun Min\par}
\end{center}

\begin{abstract}
The Unlimiting Unleashing Hypothesis Conjecture asks whether two expressions on disjoint endpoint sets can have the same nonzero value. The inputs are path products from a primitive arithmetic progression in \(\Z[\zeta_{2^n}]\). The same chain of integer powers and tetrations acts on each row before multiplication along the paths. Both trees use addition or both use multiplication. Each node has its own unary chain.

In algebraic evaluations every intermediate value, including each positive tower level, is algebraic. After pruning zero branches, at most two tetrations of height at most three suffice at each tree node. Both bounds are sharp. No uniform height bound for the common initial chain can preserve all leaf values, even on a fixed integer progression. We count admissible pairs over all algebraic initial chains. For fixed level and visited interval, only finitely many triples of starting term, step and exponent admit an algebraic multiplicative collision in the power case. At \(n\le3\) such a collision requires at least four disjoint pairs of adjacent endpoints. At \(m=\pm1\), every sufficiently long interval has row relation rank at most one, uniformly in the cyclotomic level.

Assuming finiteness of optimal subvarieties in tori, we prove that algebraic collisions have relative density zero among admissible pairs at \(n\ge3\), for every fixed finite endpoint set of size at least two. Counting the common exponent as part of the input gives joint density zero at every level under the same hypothesis. With Schanuel's conjecture as well, both density conclusions hold for unrestricted evaluations.
\end{abstract}

\begingroup\small
\par
\endgroup

\section{Introduction}\label{sec:introduction}
Paths on the same side of the origin are nested. Paths on opposite sides meet only at the origin. How does this overlap constrain the values obtained from their products?

Let \(w_j=t+jW\). For an endpoint \(s\ne0\), let \(J_s\) consist of the consecutive integers from \(0\) to \(s\), including both endpoints. The input attached to \(s\) is
\[
             X_s=\prod_{j\in J_s}\pre(w_j),
\]
where the same unary chain \(\pre\) is applied at every visited row. In the earlier formulation \cite{Min}, \(\pre\) was a common power with exponent \(m\ne0\). It commutes with the product. Tetration can assign a different exponent to each row even though the operation is the same. Definition~\ref{definition:primitive-admissible-system} extends the coefficient test by choosing the least positive exponent relative to the original term. It recovers the earlier test for ordinary powers.

A \emph{collision} is an equality of nonzero outputs on disjoint supports. We ask which progressions are admissible and how often an admissible progression supports a collision.

\lead{The two cases}
Height \(-1\) gives zero, which no unary step can turn into a nonzero value. Delete height-one identities from \(\pre\). If only powers remain, multiply their exponents to get \(m\ne0\), taking the empty product as \(1\). This is the \emph{power case}. In the \emph{tower case} at least one height is two or greater. Each leaf acts on its entire path product.

\clearpage
\pdfbookmark[1]{Main results}{overview}
\markboth{Introduction}{Introduction}
\subsection*{Main results}
Fix the level \(n\) and a finite set \(K\) of at least two endpoints. Put \(d=2^{n-1}\), \(\ell=|J|\), counting the origin. Count each \((t,W)\) in the coefficient box of radius \(B\) once, regardless of its witnesses.

\lead{Unconditional results}
An algebraic initial tower forces a common direction and excludes algebraic multiplicative collisions (Proposition~\ref{proposition:common-direction-in-the-tower-case}). For \(n>1,\ \ell\ge4\), the number of pairs admitting an algebraic initial chain is asymptotic to \(c_{n,K}(2B+1)^{2d-2}\), with \(c_{n,K}>0\) (Theorem~\ref{theorem:a-bound-simultaneous-in-the-exponent}). For fixed \(n,J\), Theorem~\ref{theorem:finiteness-of-exceptional-data} gives finitely many triples \((t,W,m)\) supporting a nonzero row relation in the power case.

At \(m=\pm1\), sufficiently long intervals have row relation rank at most one. At \(n\le3\), every algebraic multiplicative collision needs at least eight endpoints (Theorem~\ref{thm:ranklong} and Corollary~\ref{cor:paired}).

\lead{Relative density}
Assume toric finiteness (Z) from Section~\ref{sub:tori}. In each family, algebraic collisions have density zero among the indicated admissible inputs.
\par\medskip
\begingroup\small
\renewcommand{\arraystretch}{1.2}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll r@{}}
\toprule
Initial chain & Level & Counted inputs & Theorem\\
\midrule
Chains with a tower of height \(\ge2\) & All & Pairs \((t,W)\) & \ref{theorem:all-initial-tower-chains}\\
Powers with the restrictions of \S\ref{sec:density-for-ordinary-powers-at-the-integer-level} & \(n=1\) & Pairs \((t,W)\) & \ref{theorem:density-in-the-integer-power-case}\\
All chains, or \(m=1\) or \(-1\) separately & \(n\ge3\) & Pairs \((t,W)\) & \ref{theorem:cyclotomic-density}\\
Powers with \(0<|m|\le A\) & All & Triples \((m,t,W)\) & \ref{theorem:all-level-joint}\\
\bottomrule
\end{tabular*}\par\endgroup
\medskip
\noindent
The last row lets \(A,B\) grow independently and does not settle individual exponents. Under (SC), Theorem~\ref{theorem:reduction-to-algebraic-evaluations} extends the results to unrestricted evaluations, limited in row two to Theorem~\ref{theorem:density-in-the-integer-power-case}\,(1).

\lead{Unary chains and decision}
Section~\ref{sec:finiteness-and-decision-for-a-fixed-progression} treats fixed progressions. Section~\ref{sec:nodebounds} gives sharp node bounds. For \(\ell\ge4\), Corollary~\ref{cor:singletransfer} characterizes simultaneous algebraic leaf transfers to or from a single initial tower preceded by a power.

\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Cyclotomic integers and admissibility}\label{sec:cyclotomic-integers-and-admissibility}
Let \(\Qa\) be the field of algebraic numbers in \(\C\), let \(\mu_\infty\) be the group of all roots of unity and put \(\zeta_N=\exp(2\pi i/N)\). For integers \(n\ge1\), write
\[
 E_n=\Q(\zeta_{2^n}),\qquad R_n=\Z[\zeta_{2^n}]=\mathcal O_{E_n},\qquad
 R_\infty=\bigcup_{q\ge1}R_q .
\]
Fix \(n\), and put \(E=E_n,\ R=R_n,\ \zeta=\zeta_{2^n},\ d=2^{n-1}\). The field has degree \(d\), and \(1,\zeta,\ldots,\zeta^{d-1}\) form an integral basis \cite[Chapter~2]{Washington}. All coefficients refer to these bases.

Fix \(t,W\in R\), \(W\ne0\), and a finite nonempty \(K\subseteq\Z\setminus\{0\}\). At row \(j\) the original term is \(w_j=t+jW\). The path to \(s\in K\) visits
\[
 J_s=[\min(0,s),\max(0,s)]\cap\Z,\qquad
 J=\bigcup_{s\in K}J_s,\qquad \ell=|J|.
\]
Write \(L_s=|s|+1\) for the length of a path. The number of distinct rows visited by all paths is
\(\ell=1+\max(K\cup\{0\})-\min(K\cup\{0\})\).

Choose one finite nonempty chain \(\pre\) of the unary operations of Section~\ref{sec:expressions-and-uuhc}. Use it separately on every visited row, before forming any product. Put
\[
 z_j=\pre(w_j),\qquad B_s=\prod_{j\in J_s}w_j,\qquad
 X_s=\prod_{j\in J_s}z_j .
\]
The common exponent \(m\) is defined only in the power case. Then \(r=|m|\), \(z_j=w_j^m\) and \(X_s=B_s^m\). In the tower case there is no additional common power implicit in \(X_s\). We use \(z_j\) itself in each path product. The integers in the coefficient test below are determined by the rows and \(\pre\).

\Needspace{4.5\baselineskip}
\begin{definition}[Primitive admissible system]\label{definition:primitive-admissible-system}
The data \((n,\pre,t,W,K)\) are \emph{admissible} under the following four conditions.
\begin{enumerate}
\item All \(w_j,z_j\) are defined and nonzero, and the \(z_j\) are pairwise distinct.
\item For every \(j\) the following minimum exists.
\[
 e_j=\min\{e\in\Z_{>0}:z_j^e=w_j^p
        \ \text{for some }p\in\Z\setminus\{0\}\}.
\]
For the coefficient test alone, put
\[
 y_j=\begin{cases}
 z_j^{e_j} & z_j^{e_j}\in R_\infty,\\
 z_j^{-e_j} & z_j^{e_j}\notin R_\infty ,
 \end{cases}
 \qquad
 y_j=\sum_{h=0}^{2^{q-1}-1}c_{jh}\zeta_{2^q}^{\,h},\qquad c_{jh}\in\Z .
\]
Use \(q=n\) by default. This works because one of \(z_j^{\pm e_j}\) is a positive power of \(w_j\) and \(E\cap R_\infty=R\). A common higher level gives the same test.
\item For distinct positions \((j,h),(k,b)\) with \(c_{jh}c_{kb}\ne0\), set \(u=|c_{jh}|,\ v=|c_{kb}|\) and require
\[
 \gcd(u,v)=1,\qquad u\nmid v,\qquad v\nmid u .
\]
Include positions in the same row. Count each visited row only once.
\item The progression is primitive, meaning \(tR+WR=R\).
\end{enumerate}
\end{definition}

The support of row \(j\) is \(\{h:c_{jh}\ne0\}\). Only the test uses \(y_j\). For \(\pre=P_m\) we have \(e_j=1\), recovering the test in~\cite{Min}. Each \(z_j\) is algebraic since \(z_j^{e_j}\in E\). Algebraicity of intermediate tower levels is a separate question.

\Needspace{4.5\baselineskip}
\begin{lemma}[Restriction and change of level]\label{lemma:restriction-and-change-of-level}
Condition (3) says exactly that the nonzero absolute coefficients exceed one and are pairwise coprime. Restriction to a nonempty subset of endpoints preserves admissibility. Passing to a higher cyclotomic level leaves the test unchanged.
\end{lemma}
\begin{proof}
Each nonzero coefficient has another one to compare with since \(\ell\ge2\). Among coprime positive integers divisibility forces the divisor to be one. Restriction removes rows and changes no remaining \(e_j\). Since \(\zeta_{2^q}=\zeta_{2^{q+1}}^2\), passing up one level inserts zeros. A B\'ezout identity persists, and a common prime ideal has a prime above it.
\end{proof}

\section{Expressions and UUHC}\label{sec:expressions-and-uuhc}

\lead{Integer powers and tetration}
For a nonzero integer $k$, put $P_k(a)=a^k$. At $a=0$ this is defined only for $k>0$. For $a\ne0$ use the principal logarithm
\[
 \Log a=\log|a|+i\arg a,\qquad -\pi<\arg a\le\pi .
\]
Define integer-height tetration with base $a$ by the recurrence
\[
 T_a(-1)=0,\qquad T_a(0)=1,\qquad
 T_a(h+1)=\exp\!\bigl((\Log a)T_a(h)\bigr)\quad(h\ge0).
\]
Height \(0\) is reserved for the recurrence. Height $-1$ is a boundary value, and lower heights are undefined. The basic rule excludes tetration with base zero. The extended rule also allows $T_0(-1)=T_0(1)=0$. We use only integer heights here. For an extension to complex heights, see~\cite{Paulsen}.

Use this grammar for the common initial chain \(\pre\) and for each node chain. A chain has positive finite length and has the form
\[
 C=F_b\circ\cdots\circ F_1 .
\]
Each $F_i$ is either $a\mapsto P_k(a)$ or $a\mapsto T_a(h)$, with the exponent or height chosen anew at each step. Apply the maps in order, starting with $F_1$.

\Needspace{4.5\baselineskip}
\begin{lemma}[Domains]\label{lemma:domains}
Under either rule, every unary operation defined at zero returns zero. Under the extended rule the following cases are excluded or undefined.
\[
 \begin{aligned}
 P_k(a)&\qquad k=0\quad\text{or}\quad(a=0,\ k<0),\\
 T_a(h)&\qquad h=0,\quad h<-1\quad\text{or}\quad(a=0,\ h>1).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
For a nonzero base, each positive level is an exponential and hence nonzero. The remaining cases follow from the boundary values above and the definition of integer powers.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{lemma}[Chains]\label{lemma:chains}
Write $C\parallel D$ for the concatenation of two chains, first $C$ and then $D$. Then
\[
 (C\parallel D)(a)=D(C(a)).
\]
The left side is defined exactly when $C(a)$ is defined and $D$ is defined at that value. A single undefined step makes the whole evaluation undefined. If the final value is nonzero, the input and all intermediate values are nonzero and all tetration heights are positive.
\end{lemma}
\begin{proof}
Induct on the length of the second chain. At each new step the preceding operations must be defined, and their output must lie in the domain of the next operation. Apply Lemma~\ref{lemma:domains} and observe that height $-1$ gives zero.
\end{proof}

When comparing two expressions, fix a single binary operation $\star\in\{+,\times\}$ throughout both. For nonempty $S\subseteq K$, denote the values of expressions using exactly $S$ by $V_\star(S)$ under the extended rule and by $\V(S)$ under the basic rule. The extended value sets are the smallest sets closed under the following two rules
\[
 \frac{s\in K}{C(X_s)\in V_\star(\{s\})},
 \qquad
 \frac{a\in V_\star(S)\quad b\in V_\star(T)\quad S\cap T=\varnothing}
      {C(a\star b)\in V_\star(S\cup T)}.
\]
Each evaluation must be defined. Choose \(C\) independently at every node. The common chain \(\pre\) has already been applied to the rows and is fixed for both trees. The basic rule uses the same construction with its own domains.

\Needspace{4.5\baselineskip}
\begin{lemma}[Support of an expression]\label{lemma:support-of-an-expression}
The support of an expression is the set of endpoints used at its leaves, and each endpoint in the support occurs exactly once. Enlarging the class of permitted chains can only enlarge the set of values attainable on a fixed support. Appending a chain defined at the root output preserves the support.
\end{lemma}
\begin{proof}
A leaf uses one endpoint. At a binary node the child supports are disjoint, so every endpoint of their union is used exactly once. Every earlier construction remains valid when more chains are allowed. The last assertion follows from Lemma~\ref{lemma:chains}.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{conjecture}[UUHC]\label{conjecture:uuhc}
For every primitive admissible system of Definition~\ref{definition:primitive-admissible-system}, for either choice of $\star\in\{+,\times\}$ and every nonempty proper subset $S\subsetneq K$,
\[
 \bigl(\V(S)\cap\V(K\setminus S)\bigr)\setminus\{0\}=\varnothing .
\]
\end{conjecture}

A \emph{collision} is a pair of expressions on disjoint nonempty supports with the same nonzero output. For the chosen operation, \emph{separation} means the absence of such pairs.

\Needspace{4.5\baselineskip}
\begin{lemma}[Complementary and disjoint supports]\label{lemma:complementary-and-disjoint-supports}
Excluding collisions between complementary nonempty supports in every admissible system is equivalent to proving separation in every admissible system. The equivalence still holds for any class of permitted chains specified independently of $K$.
\end{lemma}
\begin{proof}
Given a collision on disjoint nonempty supports \(S,T\), restrict the endpoint set to $S\cup T$. Lemma~\ref{lemma:restriction-and-change-of-level} preserves admissibility, and every retained path product is unchanged. Conversely, $S$ and $K\setminus S$ are disjoint, so separation for arbitrary disjoint supports applies to this complementary pair. The argument quantifies over all admissible systems. In a fixed system, two disjoint supports need not be complementary.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{theorem}[Pruning zero branches]\label{theorem:pruning-zero-branches}
Under either rule, every nonzero output can be obtained on a nonempty subset of the original support by an expression in which all intermediate values are nonzero and all tetration heights are positive.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lemma:chains} to the final chain. This suffices at a leaf. At a multiplication node, apply the induction hypothesis to both children. At an addition node do the same if both children have nonzero outputs. If one child gives zero, keep only the other child, prune it and append the parent's chain to its root chain. Both children cannot give zero. The surviving leaf supports remain disjoint.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{theorem}[Reduction to positive heights]\label{theorem:reduction-to-positive-heights}
The separation statements for all primitive admissible systems are equivalent under the following three rules.
\begin{enumerate}
\item The basic rule, which excludes tetration with base zero.
\item The extended rule, which also allows the two boundary values at base zero.
\item The basic rule restricted to positive tetration heights.
\end{enumerate}
\end{theorem}
\begin{proof}
The classes of permitted evaluations are nested in the order (3), (1), (2). Thus separation under (2) implies separation under (1), which implies separation under (3).

Conversely, suppose there is a collision under the extended rule. Applying Theorem~\ref{theorem:pruning-zero-branches} to both expressions leaves only nonzero intermediate values and positive heights. Their supports remain nonempty and disjoint. Restrict the endpoint set if necessary as in Lemma~\ref{lemma:complementary-and-disjoint-supports}. Hence separation under (3) implies separation under (2).
\end{proof}

\Needspace{4.5\baselineskip}
\begin{theorem}[Reduction to negative powers]\label{theorem:reduction-to-negative-powers}
Hold the initial chain fixed. Let $V_\star^-(S)$ denote the set of values under the extended rule when ordinary powers at the nodes are restricted to negative exponents. For every nonempty support $S$,
\[
 V_\star^-(S)=V_\star(S).
\]
For universal separation under the basic rule, one may simultaneously restrict tetration to positive heights and ordinary powers to negative exponents. The conclusion still holds if all computed values are required to be algebraic.
\end{theorem}
\begin{proof}
If $a\ne0$ and $k>0$, then
\[
 P_{-k}(P_{-1}(a))=(a^{-1})^{-k}=a^k .
\]
At input zero, replace $P_k(0)$ by $T_0(1)$ under the extended rule. In either case the value passed to the next step is unchanged, giving the same value on exactly the same support.

For universal separation, first apply Theorem~\ref{theorem:pruning-zero-branches}. Then all heights are positive and the replacement at input zero is unnecessary. The new reciprocal operations preserve algebraicity. The same substitution works simultaneously in all copies of \(\pre\) since each admitted row has nonzero output. It leaves every \(z_j\) and \(e_j\) unchanged.
\end{proof}

\subsection{Collisions expressed by equations of degree at most two}

Fix an admissible system and a single binary operation \(\star\). By Theorem~\ref{theorem:pruning-zero-branches} it suffices to encode evaluations with nonzero intermediate values. Specify two expression trees on disjoint nonempty supports, using \(\star\) at every binary node. Include the common chain once per row and specify all node chains, exponents and positive heights. Denote these data by \(\cT\). Label each term, path product, result of a binary operation, step of a chain and positive level of tetration. For each label \(v\), impose
\[
 y_v=\exp x_v,\qquad -\pi<\operatorname{Im}x_v\le\pi.
\]
Thus \(x_v\) is the principal logarithm of the computed value \(y_v\). Every \(y_v\) is automatically nonzero.

\lead{Logarithmic congruences}
The notation \(A\equiv_{\exp}B\) introduces a fresh pair of variables \((u,z)\) with \(u=A-B\), \(z=1\) and \(z=\exp u\). There is no restriction on the imaginary part of \(u\). This encodes the equivalence
\[
 \exp A=\exp B\quad\Longleftrightarrow\quad A-B\in 2\pi i\Z.
\]
The imaginary-part bound still applies to the logarithms of all computed values.

\lead{Equations in evaluation order}
Label \(w_j,z_j,X_s\) by \(D_j,E_j,M_s\), respectively. Connect \(D_j\) to \(E_j\) by the steps of \(\pre\). Let \(a,b\) denote input labels and \(c\) the output label. Impose the equations
\[
 \begin{aligned}
 y_{D_j}&=t+jW, & x_{M_s}&\equiv_{\exp}\sum_{j\in J_s}x_{E_j},\\
 x_c&\equiv_{\exp}kx_a &&\text{(integer power)},\\
 y_c&=y_a+y_b &&\text{(addition)},\\
 x_c&\equiv_{\exp}x_a+x_b &&\text{(multiplication)},\\
 x_{b_{j+1}}&\equiv_{\exp}x_a y_{b_j}
  &&\text{(tetration, \(b_1=a,\ 1\le j<h\))}.
 \end{aligned}
\]
The output label of the tetration is \(b_h\). Equate the two final \(y\)-values. Let \(V_{\cT}\) be the zero set of the polynomial part, including the auxiliary polynomial equations. Denote the graph of the exponential function on all \(N\) pairs by \(\Gamma_N\) and the region specified by the imaginary-part bounds by \(D_{\cT}\).

\Needspace{4.5\baselineskip}
\begin{theorem}[Intersection with the exponential graph]\label{theorem:intersection-with-the-exponential-graph}
For a fixed admissible system and a fixed operation~\(\star\), separation holds if and only if
\[
 V_{\cT}\cap\Gamma_N\cap D_{\cT}=\varnothing
\]
for every \(\cT\). The equations defining \(V_{\cT}\) have coefficients in \(E\) and total degree at most two.
\end{theorem}
\begin{proof}
Given a collision, prune the zero branches and substitute the actual values and their principal logarithms. In each congruence, the difference \(A-B\) and its exponential \(1\) uniquely determine the auxiliary variables. This gives a point of the intersection.

Conversely, the imaginary-part bounds determine each logarithm uniquely. Exponentiating both sides of every congruence and using the addition equations recovers the evaluation step by step. Each tetration level reuses the principal logarithm of the base, exactly as in the original recurrence. The graph condition makes all computed values nonzero, and the final equation makes the outputs equal. The only quadratic terms in this representation arise when advancing one level of tetration.
\end{proof}

\begin{remark}\label{remark:branch-choice}
The coefficients recording which terms belong to each path occur only in linear equations. Admissibility must be checked beforehand. The degree bound alone gives no procedure for deciding whether the intersection is empty. Dropping the bounds on imaginary parts would allow other branches of the logarithm.
\end{remark}

\Needspace{4.5\baselineskip}
\begin{proposition}[Reducing the number of exponential graph pairs]\label{proposition:reducing-the-number-of-exponential-graph-pairs}
Let \(h_1,\ldots,h_a\) be the heights of all tetrations of height at least two in the complete calculation, including one copy of \(\pre\) per visited row. The same collision condition can be expressed using polynomial equations of degree at most two, principal-logarithm bounds and at most
\[
 \sum_{i=1}^a h_i
\]
pairs on the exponential graph. If there are no such tetrations, polynomial equations alone suffice.
\end{proposition}
\begin{proof}
For each variable \(v\) representing a computed value, introduce \(q_v\) and impose \(vq_v=1\) to exclude zero. With inputs \(a,b\) and output \(c\), the equations for addition, multiplication and inversion, respectively, are
\[
 c=a+b,\qquad c=ab,\qquad ac=1.
\]
Repeated use of these equations constructs the path products and integer powers. For a negative exponent, first take the reciprocal. Tetration of height one is the identity.

For height \(h\ge2\), use
\[
 \begin{gathered}
 e^L=a,\qquad -\pi<\operatorname{Im}L\le\pi,\qquad b_1=a,\\
 \tau_j=Lb_j,\qquad e^{\tau_j}=b_{j+1}\qquad (1\le j<h).
 \end{gathered}
\]
The graph pairs are \((L,a)\) and \((\tau_j,b_{j+1})\), and the output is \(b_h\). Only \(L\) requires an imaginary-part bound. Both \(L\) and the \(\tau_j\) may vanish. Thus each tetration uses at most \(h\) pairs.

Equate the two final values. An actual collision supplies a solution, and any solution recovers the evaluation in order. Theorem~\ref{theorem:pruning-zero-branches} and Lemma~\ref{lemma:complementary-and-disjoint-supports} give the equivalence for the universal statement as well.
\end{proof}

\subsection{Integer zeros of exponential sums}

In a single admissible system, choose pairwise disjoint nonempty supports \(S_1,\ldots,S_L\). Fix \(\star\) and take \(Z_j\in\V(S_j)\setminus\{0\}\) and \(a_j\in\C^\times\). Define
\[
 f(u)=\sum_{j=1}^L a_jZ_j^u,\qquad
 Z(f)=\{u\in\Z\setminus\{0\}:f(u)=0\},\qquad
 Z_{\max}(L,1)=\sup_f|Z(f)|.
\]
The supremum ranges over all admissible systems, both operations and all the choices just specified. We take the supremum of an empty family to be zero.

\Needspace{4.5\baselineskip}
\begin{theorem}[Uniform bound on the number of zeros]\label{theorem:uniform-bound-on-the-number-of-zeros}
We have \(Z_{\max}(1,1)=0\), and
\[
 \text{UUHC}\quad\Longleftrightarrow\quad
 \forall L\ge1,\quad Z_{\max}(L,1)<\infty.
\]
Put \(M_1=0\) and define \(M_L\) for \(L\ge2\) by the sum below. Under UUHC,
\[
 Z_{\max}(L,1)\le M_L,\qquad
 M_L=\sum_{q=2}^L\binom Lq
   \exp\!\left(2\bigl(6(q-1)\bigr)^{3(q-1)}\right).
\]
\end{theorem}
\begin{proof}
A single term cannot vanish. Under separation, \(Z_i/Z_j\) has infinite order for \(i\ne j\), since otherwise appending the same positive integer power to both expressions would give a collision.

At each zero choose a nonempty set of terms with vanishing sum that is minimal under inclusion. Let \(I\) be its index set, \(q=|I|\ge2\) and \(i_0=\min I\). Then
\[
 \sum_{j\in I\setminus\{i_0\}}
  \frac{-a_j}{a_{i_0}}\left(\frac{Z_j}{Z_{i_0}}\right)^u=1,
\]
and no nonempty subsum on the left vanishes. The vector of powers uniquely determines \(u\). If \(q=2\), there is at most one solution. If \(q\ge3\), the vectors belong to an infinite cyclic group. Apply the unit equation theorem of Evertse, Schlickewei and Schmidt~\cite[Theorem~1.1, p.~808]{ESS}, henceforth the ESS theorem, with \(q-1\) variables and rank one. Its numerical bound also covers \(q=2\). Summing over all possible \(I\) gives the displayed bound.

Conversely, failure of separation gives \(Z_1=Z_2\ne0\) on two disjoint supports. Then \(Z_1^u-Z_2^u\) vanishes for every nonzero integer \(u\), so \(Z_{\max}(2,1)=\infty\).
\end{proof}

\begin{remark}\label{remark:zero-criterion}
The equivalence is unconditional. To obtain the bound in the forward direction, separation first rules out roots of unity as ratios of nonzero values on disjoint supports. The ESS theorem alone does not rule them out.
\end{remark}

\section{Algebraic evaluations and multiplicative independence}\label{sec:algebraic-evaluations-and-multiplicative-independence}
Let \(\un\) denote the extended rule. Under \(\al\), require that all intermediate values and positive tower levels, including those of \(\pre\), be algebraic. Logarithms and exponential arguments need not be algebraic. For fixed data write \(\operatorname{Sep}_\star(\mathcal D)\) for separation under rule \(\mathcal D\). Statements about a fixed \(\al\)-system assume that its initial chain is algebraic throughout. Theorem~\ref{theorem:pruning-zero-branches} applies to both rules.

Write \(G_0=\Qa^\times/\mu_\infty\) additively and denote the class of $a$ by $[a]$. An $n$th root of an algebraic number is algebraic, and an $n$th root of a root of unity is a root of unity. Thus division by a positive integer is well defined and unique in $G_0$, making it a $\Q$-vector space.

\Needspace{4.5\baselineskip}
\begin{lemma}[Action of a chain]\label{lemma:action-of-a-chain}
If a chain under $\al$ sends $a$ to $b\ne0$, then $[b]=\lambda[a]$ for some $\lambda\in\Q^\times$.
\end{lemma}
\begin{proof}
Raising a number to an integer power multiplies its class by the exponent. In a tetration with base $a\notin\{0,1\}$, let $v$ be the preceding level and $u=\exp(v\Log a)$ the next. Since $a,v,u$ are algebraic, the Gelfond--Schneider theorem~\cite[Chapter~X]{Niven} (see also \cite[Theorem~2, p.~1]{MS}) gives $v\in\Q$. Writing $v=c/q$ gives $u^q=a^c$ with $c\ne0$. For base $1$, every positive level is $1$. Height $1$ always acts as the identity. The multiplier of one tetration is the level immediately preceding its output. Multiply the factors of the successive operations in the chain.
\end{proof}

We also use two auxiliary rules on the trees, with the initial chain held fixed. Under \(\ir\) only nonzero integer powers are allowed at a node. Under \(\rr\), a nonzero algebraic input \(b\) may be sent to any nonzero algebraic \(u\) with \([u]=\lambda[b]\) for some \(\lambda\in\Q^\times\). Equivalently \(u^q=\eta b^p\) for some integers \(q>0\), \(p\ne0\) and some \(\eta\in\mu_\infty\). For a fixed algebraic initial chain, the node rules on pruned trees satisfy \(\ir\subseteq\al\subseteq\rr\) by Lemma~\ref{lemma:action-of-a-chain}. We use the same rule \(\rr\) over algebraically closed function fields of characteristic zero, with classes taken modulo roots of unity in that field.

\Needspace{4.5\baselineskip}
\begin{theorem}[Criterion for a multiplicative collision]\label{theorem:criterion-for-a-multiplicative-collision}
For a fixed admissible \(\al\)-system the following are equivalent.
\begin{enumerate}
\item There is a multiplicative collision on disjoint supports under $\al$.
\item After the paths are formed, integer powers and multiplication suffice for a collision.
\item Some $b\in\Z^K$ has at least two nonzero entries and satisfies $\prod_{s\in K} X_s^{b_s}\in\mu_\infty$.
\end{enumerate}
\end{theorem}
\begin{proof}
After pruning zero branches, the output class is $\sum_s\lambda_s[X_s]$. Each $\lambda_s$ is the product of the nonzero rational factors along the path from the corresponding leaf to the root. Since the supports are disjoint, subtracting the two expressions and clearing denominators gives (3). Conversely, partition the endpoints with $b_s\ne0$ into two nonempty sets $S,T$. If the root of unity has order $N$, then
\[
 \prod_{s\in S}X_s^{Nb_s}=\prod_{s\in T}X_s^{-Nb_s}.
\]
Use these exponents at the leaves and $P_1$ at the internal nodes to obtain (2). Clearly (2) implies (1).
\end{proof}

The restriction in (2) concerns only the trees. The equivalence also holds with \(\rr\) in (1), even if only the outputs of the initial chain are known to be algebraic. Indeed the calculation uses just the rational node multipliers. A one-term relation alone supplies no disjoint pair.

The roots of unity in $E$ form $\langle\zeta\rangle$. A root of order $p$ for an odd prime $p$ would give a root of order $2^np$, contradicting the cyclotomic degree formula. The same formula rules out a root of order $2^{n+1}$. Multiplication by any power of $\zeta$ and complex conjugation both act on the basis by signed permutations.

\Needspace{4.5\baselineskip}
\begin{lemma}[Nonunits and the coefficient test]\label{lemma:nonunits-and-the-coefficient-test}
Every \(w_j\) is a nonunit. Write \(z_j^{e_j}=w_j^{p_j}\) and \(\alpha_j=p_j/e_j\). Then \(y_j=w_j^{|p_j|}\) and \([z_j]=\alpha_j[w_j]\). In the power case \(y_j=w_j^r\) and no \(X_s\) is torsion.
\end{lemma}
\begin{proof}
If $w_j$ were a unit, then $y=y_j$ would be a unit as well. All embeddings of $E$ commute with complex conjugation, so $y/\bar y$ is an algebraic integer all of whose conjugates have absolute value $1$. Such a number is a root of unity. Indeed, the minimal polynomials of its positive powers have bounded degrees, and their integral coefficients are bounded as elementary symmetric functions of their roots. Thus the powers take only finitely many values.

Now $y=\zeta^a\bar y$. The absolute values of the nonzero coordinates are distinct, so the signed permutation must fix every occupied position $h$ with positive sign. Thus $2h\equiv a\pmod{2d}$, with at most one solution in $0\le h<d$. A unit with just one nonzero coordinate has coefficient $\pm1$, contrary to Lemma~\ref{lemma:restriction-and-change-of-level}. Products of nonunits are nonunits, and a negative power of a nonzero nonunit of $R$ cannot be an algebraic integer in any extension. The remaining assertions follow.
\end{proof}

\lead{The least exponent}
In Lemma~\ref{lemma:nonunits-and-the-coefficient-test} write \(\alpha_j=a/b\) in lowest terms with \(b>0\). If \(N\) is the order of \(z_j^b/w_j^a\), then
\[
                    (e_j,p_j)=(bN,aN).
\]
Indeed \([w_j]\ne0\), so \(z_j^e=w_j^p\) with \(e>0\) forces \((e,p)=k(b,a)\). This equality of powers holds precisely for \(N\mid k\).

\subsection{Common directions and algebraic towers}
Call \(w_j=(A+jD)\omega\) a \emph{common direction} if \(A,D\in\Z\) and \(\omega\in\langle\zeta\rangle\). A \emph{monomial} in \(R\) has just one nonzero coordinate in the standard integral basis. Consider the group
\[
 \mathcal R=\{x\in\Qa^\times:x^N\in\Q^\times\text{ for some integer }N\ge1\}.
\]
Using positive real powers, write each $x\in\mathcal R$ uniquely as $x=\xi\prod_p p^{a_p}$ with $\xi\in\mu_\infty$ and rational exponents $a_p$, all but finitely many zero.

\Needspace{4.5\baselineskip}
\begin{lemma}[Radicals of rational numbers in the cyclotomic field]\label{lemma:radicals-of-rational-numbers-in-the-cyclotomic-field}
If $z\in E^\times\cap\mathcal R$, then for some $q\in\Q^\times$ and $h\in\Z$,
\[
\begin{array}{ll}
n=1 & z=q,\\
n=2 & z=qi^h\ \text{or}\ q(1+i)i^h,\\
n\ge3 & z=q\zeta^h\ \text{or}\ q\sqrt{2}\,\zeta^h .
\end{array}
\]
In particular, a row $y_j$ passing the coefficient test belongs to $\mathcal R$ exactly when it is a monomial.
\end{lemma}
\begin{proof}
Since $z^N\in\Q^\times$ for some $N\ge1$, all conjugates have the same absolute value. Complex conjugation commutes with the Galois group, so $z\bar z\in\Q_{>0}$. Odd primes are unramified in $E$, and $z$ and $\bar z$ have equal valuations above them since their $N$th powers coincide. Hence all odd prime valuations of $z\bar z$ are even, making it a rational square or twice one.

Now $(z/|z|)^{2N}=1$. For $n\ge3$, both possibilities give $|z|\in E$, so the phase is a power of $\zeta$. For $n=2$, the two forms follow from $z/\bar z\in\{\pm1,\pm i\}$. For $n\ge3$, $\sqrt2=\zeta^{d/4}-\zeta^{3d/4}$. The two-coordinate forms fail the coefficient test because the absolute values coincide. Conversely, the $2^n$th power of a monomial is rational.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{proposition}[Common direction in the tower case]\label{proposition:common-direction-in-the-tower-case}
In the tower case let \(|K|\ge2\) and assume \(\pre\) is algebraic throughout. Let \(k\) be the product of the ordinary exponents before the first tetration of height at least two, with empty product \(1\). Then
\[
 t=\omega A,\quad W=\omega D,\quad A,D\in\Z,\quad
 \omega\in\langle\zeta\rangle,\quad \omega^k=\pm1 .
\]
The integers \(q_j=|A+jD|\) exceed one and are pairwise coprime. The classes \([X_s]\) are independent. Conversely, on a common direction with \(D\ne0\) and pairwise coprime \(q_j>1\), every common chain with positive heights and algebraic evaluations throughout is admissible. Such tower chains exist.
\end{proposition}
\begin{proof}
The second level at base \(w_j^k\) is algebraic. Gelfond--Schneider gives \(w_j^k\in\Q\), including the trivial base \(1\). By Lemma~\ref{lemma:radicals-of-rational-numbers-in-the-cyclotomic-field}, \(w_j\) has one occupied position or two of equal absolute value. The integral test row \(w_j^{|p_j|}\) must be a monomial. Its sole coefficient has precisely the prime divisors of the integer \(|w_j|^2\), by squaring absolute values. Thus the latter integers exceed one and are pairwise coprime.

A two-position term has even squared modulus, so at most one occurs. In a consecutive triple \(u-2v+w=0\), the outer terms agree modulo \(2R\). If one outer term had two positions, its reduction would have zero or two occupied positions, while the other outer term would be an odd monomial. If the middle term had two positions, the two outer odd monomials would have to occupy the same position, and so would their average. Thus all triples consist of monomials. The three nonzero terms of a triple must occupy a single position by linear independence of the basis. Overlap propagates this direction, and rationality of \(w_j^k\) gives the phase condition.

Now \([z_j]=\alpha_j[q_j]\) with \(\alpha_j\ne0\). In any relation, a prime of the farthest used endpoint on one side eliminates that endpoint. Repeat on both sides. 
Conversely the coprimalities give primitivity from two adjacent rows. For any common chain as stated, Lemma~\ref{lemma:action-of-a-chain} gives \([z_j]=\alpha_j[q_j]\) with \(\alpha_j\ne0\). Thus the outputs are distinct. The least-exponent calculation above applies since \([w_j]=[q_j]\ne0\). Each test row has one nonzero coefficient with exactly the prime divisors of \(q_j\). In particular \(x\mapsto T_{x^{2^n}}(2)\) is an admissible tower chain.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[Independence of path products]\label{corollary:independence-of-path-products}
For an admissible \(\al\)-system with \(|K|\ge2\), $\operatorname{Sep}_\times(\al)$ holds exactly when $([X_s])_{s\in K}$ is linearly independent over $\Q$ in $G_0$.
\end{corollary}
\begin{proof}
In the power case use Lemma~\ref{lemma:nonunits-and-the-coefficient-test}. In the tower case Proposition~\ref{proposition:common-direction-in-the-tower-case} supplies independent classes. Apply Theorem~\ref{theorem:criterion-for-a-multiplicative-collision}.
\end{proof}

\section{Reduction under Schanuel's conjecture}\label{sec:reduction-under-schanuel-s-conjecture}
For a subfield $F\subseteq\C$, let $\operatorname{acl}(F)$ be its algebraic closure in $\C$. We use the following form of Schanuel's conjecture~\cite{LangSC} for arbitrary $z_1,\ldots,z_a\in\C$.
\[
 \operatorname{trdeg}_{\Q}\Q(z_1,\ldots,z_a,e^{z_1},\ldots,e^{z_a})
 \ \ge\ \dim_{\Q}\operatorname{span}_{\Q}\{z_1,\ldots,z_a\}. \tag{SC}
\]
This is the statement of \cite[Theorem~1.1, p.~1]{SC}. We use it as an explicit hypothesis. Related disjointness results appear in \cite{BE,Cheng}.

\Needspace{4.5\baselineskip}
\begin{theorem}[Reduction to algebraic evaluations]\label{theorem:reduction-to-algebraic-evaluations}
Assume (SC). For each admissible system and each fixed $\star$,
\[
 \operatorname{Sep}_\star(\un)\quad\Longleftrightarrow\quad
 \operatorname{Sep}_\star(\al).
\]
Under (SC) the initial chain is algebraic throughout by Lemma~\ref{lemma:no-return-in-a-unary-chain}. The system and operation stay fixed. The algebraic witnesses may use different trees, supports or outputs.
\end{theorem}

\Needspace{4.5\baselineskip}
\begin{lemma}[Forms of algebraic tetration]\label{lemma:forms-of-algebraic-tetration}
Suppose that for a nonzero algebraic base $a$ every positive level up to height $h\ge1$ is algebraic. The output is an integer power of $a$, a height-$2$ value with rational base, or a height-$3$ value with negative integer base.
\end{lemma}
\begin{proof}
The cases \(h=1\) and \(a=1\) are immediate. Otherwise, by Gelfond--Schneider, every positive level before the last is rational. In particular, $a\in\Q$. Write $a=c/q$ in lowest terms. If $q>1$, then $T_a(2)^q=a^c$. If $T_a(2)$ were rational, comparing valuations at a prime $p\mid q$ would give $q\mid c\,v_p(q)$, impossible since $\gcd(c,q)=1$ and $0<v_p(q)<q$.

For a positive integer base, every positive level is an integer power of the base. For $a=-1$ every positive level is $-1$. If $a=-N$ with $N\ge2$, level two is $a^{-N}$ and the argument of level three is $\pi a^{-N}$ modulo $2\pi$. Thus level three is nonreal, ruling out an algebraic fourth level.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{lemma}[Logarithms and exponential arguments]\label{lemma:logarithms-and-exponential-arguments}
Assume (SC). Starting with the empty list, build a finite list $D=L\sqcup Z$ one entry at a time, keeping it linearly independent over $\Q$. With $M=\Q(D,e^D)$ evaluated at the start of each step, allow the following two moves.
\begin{itemize}
\item Append $\lambda$ to $L$ if $e^\lambda$ is algebraic over $M$.
\item Append $z$ to $Z$ if $z$ is algebraic over $M$.
\end{itemize}
Then the combined list of elements of $L$ and $e^Z$ is algebraically independent over $\Q$. In particular, $L$ is linearly independent over $\operatorname{acl}(\Q(e^Z))$.
\end{lemma}
\begin{proof}
At each step $\Q(D,e^D)$ is algebraic over $\Q(L,e^Z)$. Only $\lambda$ in the first move or $e^z$ in the second can increase the transcendence degree. By (SC),
\[
 |D|\le \operatorname{trdeg}_{\Q}\Q(D,e^D)
 =\operatorname{trdeg}_{\Q}\Q(L,e^Z)\le |D|.
\]
Hence the displayed generators of $\Q(L,e^Z)$ are algebraically independent. Passing to an algebraic extension of the base field preserves transcendence degree, so $L$ is linearly independent over $\operatorname{acl}(\Q(e^Z))$. Also, if an argument is a rational linear combination of earlier arguments, clearing denominators shows that its exponential is algebraic over the field of the earlier exponentials.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{lemma}[No return in a unary chain]\label{lemma:no-return-in-a-unary-chain}
Under (SC), a chain with algebraic input and nonzero algebraic final output has only algebraic intermediate values and tower levels.
\end{lemma}
\begin{proof}
At the first transcendental level take a basis \(L\) of the rational span of \(2\pi i\) and the logarithms of the algebraic bases used so far. The new argument is an algebraic multiple of such a logarithm. It lies outside this span since its exponential \(v\) is transcendental. Append it to \(Z\). Lemma~\ref{lemma:logarithms-and-exponential-arguments} gives algebraic independence of \(L\) and \(v\).

Before the next tower level of height at least two, only a nonzero integer power can intervene. Its new argument is \(v^a H\), \(a\ne0\). On continuing the same tower, \(a=1\) and \(H\) is the old base logarithm. On starting another, \(H=\Log(v^a)\) is \(a\) times the preceding argument plus an integral multiple of \(2\pi i\). In both cases \(H\ne0\), and \(H\) and all earlier arguments are algebraic over the field generated by \(L\) and the exponentials preceding \(v\). Thus \(v^a H\) lies outside their rational span. Append it and repeat. A final integer power stays transcendental, a contradiction.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{lemma}[Laurent monomials with nonproportional exponent vectors]\label{lemma:laurent-monomials-with-nonproportional-exponent-vectors}
Let $u_1,\ldots,u_b$ be algebraically independent over a field $F$ of characteristic zero. Write $M_i=c_i u^{v_i}$ with $c_i\in F^\times$ and $0\ne v_i\in\Z^b$. Assume that no two distinct indices have rationally proportional exponent vectors. Form well-defined expressions $f_1,\ldots,f_a$ from constants in $F$ and the $M_i$ using addition and nonzero integer powers. Suppose each expression contains at least one $M_i$ and each $M_i$ occurs at most once across all the expressions. Then $1,f_1,\ldots,f_a$ are linearly independent over $F$.
\end{lemma}
\begin{proof}
Order $\Z^b$ lexicographically. For a nonzero Laurent polynomial let $\nu$ be its least exponent vector, and extend this valuation to fractions by subtraction. Set $\nu(0)=+\infty$. For every subexpression $f$ containing a monomial, we show that some $c\in F$ makes $\nu(f-c)$ a nonzero integer multiple of one of the vectors $v_i$ occurring in $f$. If this valuation is negative, we may take $c=0$.

This is immediate for a monomial. At an addition, subtract the constants on the two sides. The two remainders have valuations in different rational directions, so the smaller valuation survives. If one side is constant, adjust only the constant being subtracted.

For a power, if $\nu(f)\ne0$, use $\nu(f^k)=k\nu(f)$. If $\nu(f)=0$, write $f=c+g$ with $c\ne0$ and $\nu(g)>0$. For $k>0$ the coefficient $kc^{k-1}$ of the linear term is nonzero, so $\nu(f^k-c^k)=\nu(g)$. For $k=-\ell<0$ use
\[
 f^{-\ell}-c^{-\ell}=\frac{c^\ell-f^\ell}{f^\ell c^\ell}.
\]
The denominator has valuation zero, giving the same result.

In any linear relation, collect the constants separately. The remainders have pairwise distinct nonzero valuations. Any nontrivial sum therefore has a unique term of least valuation and cannot vanish.
\end{proof}

\subsection{The additive case}
\begin{proof}[Proof of Theorem~\ref{theorem:reduction-to-algebraic-evaluations} for addition]
By Lemma~\ref{lemma:no-return-in-a-unary-chain} the common chain is algebraic, since (2) of Definition~\ref{definition:primitive-admissible-system} makes every \(z_j\) algebraic. Assume $\operatorname{Sep}_+(\al)$ and take two expressions under $\un$ on disjoint supports with nonzero outputs. Prune the zero branches of both. Assign a grade $\rho$ to each occurrence of a value in the evaluation. Initial path products have grade zero. Integer powers and height $1$ preserve the grade, and addition takes the larger of the two grades. In a tetration with base $a$ and preceding level $b$, assign the next level the grade
\[
 \rho\bigl(\exp(b\Log a)\bigr)=
 \begin{cases}
 0 & \rho(b)=0,\ b\in\Q,\\
 \rho(b)+1 & \text{otherwise}.
 \end{cases}
\]
The first level of each tetration is the base itself.

Grades never decrease along a branch. Every value of grade zero is algebraic, since any rational power of a nonzero algebraic number is algebraic. For a grade-zero value in a tree, all steps below it have grade zero. Stop at that value by shortening a chain or a tetration, using \(P_1\) for an unchanged input. Immediately after a binary operation, append $P_1$. Reusing a base within a tetration introduces no new leaf.

An entry into grade $j\ge1$ is a tetration step that raises the grade from $j-1$ to $j$. Two distinct entries into the same grade cannot lie on a common branch, since grades never decrease. Their supports are therefore disjoint. Once a branch reaches positive grade, the only operations available before the next increase are addition, integer powers and the identity.

\lead{Grade 1}
Let $H_0$ be the $\Q$-span of $2\pi i$ and the logarithms of all required bases of grade zero. Choose a basis from these generators as the initial list $L$ in Lemma~\ref{lemma:logarithms-and-exponential-arguments}. Write the exponential arguments at the steps that first reach grade $1$ as
\[
 z_i=b_i\lambda_i,\qquad b_i\in\Qa\setminus\Q,\qquad
 \lambda_i=\Log a_i\ne0.
\]
Base $1$ would have kept the grade at zero. For $i\ne j$, the logarithms $\lambda_i,\lambda_j$ cannot be rational multiples of each other. Otherwise $a_i^p=a_j^q$ for some nonzero integers $p,q$, giving a collision between two algebraic evaluations on disjoint supports.

Extend any one $\lambda_i$, or any pair $\lambda_i,\lambda_j$ with $i\ne j$, to a basis of $H_0$. Its exponentials are algebraic, so (SC) makes the basis algebraically independent over $\Q$ and hence linearly independent over $\Qa$. Comparing coefficients yields
\[
 z_i\notin H_0,\qquad z_i-qz_j\notin H_0\quad(i\ne j,\ q\in\Q^\times).
\]
Choose a sublist $Z_1$ of the $z_i$ whose images modulo $H_0$ form a basis of the span of all these images. Add them by the second move of Lemma~\ref{lemma:logarithms-and-exponential-arguments}. Let $D_1$ be a common denominator of the rational coordinates of the $z_i$ in $L\cup Z_1$. Then $e^{z_i}$ is a Laurent monomial in the variables $e^{z/D_1}$ for $z\in Z_1$, with a nonzero algebraic coefficient. Raising each variable to the power $D_1$ gives the algebraically independent exponentials of Lemma~\ref{lemma:logarithms-and-exponential-arguments}, so the variables are algebraically independent as well. The two exclusions above say that the exponent vectors are nonzero and pairwise nonproportional.

\lead{Induction hypotheses}
Let $Z_{\le j}$ consist of the arguments selected through grade $j$. Put $F_0=\Qa$ and $F_j=\operatorname{acl}(\Q(e^{Z_{\le j}}))$. Every value of grade at most $j$ belongs to $F_j$. Moreover, if $j\ge1$ and $b_1,\ldots,b_a$ are values of grade $j$ from pairwise disjoint supports, then
\begin{equation}
 1,b_1,\ldots,b_a\quad\text{are linearly independent over } F_{j-1}.
 \label{eq:grade}
\end{equation}

For $j=1$, cut only at tetration steps that enter grade $1$. Treat each such output as one monomial. Above the cuts each monomial occurs only once, and inputs of grade zero are constants in $F_0$. Lemma~\ref{lemma:laurent-monomials-with-nonproportional-exponent-vectors} gives \eqref{eq:grade}.

\lead{The induction step}
Write the arguments at entry to grade $j+1$ as $z_i=b_i\lambda_i$, where $\rho(b_i)=j$, $\lambda_i=\Log a_i$ and $a_i\in F_j$. By induction a base of positive grade cannot equal $1$, and a tetration with grade-zero base $1$ never reaches positive grade. Hence $\lambda_i\ne0$. The $b_i$ have pairwise disjoint supports.

Consider the required logarithms in turn, appending each to $L$ if it is linearly independent over $\Q$ of the current list. Their exponentials belong to $F_j$. For $H=\operatorname{span}_{\Q}(L\cup Z_{\le j})$ we have
\[
 L\ \text{linearly independent over }F_j,\qquad
 H\subseteq\operatorname{span}_{F_{j-1}} L .
\]
The first assertion follows from Lemma~\ref{lemma:logarithms-and-exponential-arguments}. For the second, follow the order of insertion. Each omitted logarithm is a rational linear combination of earlier entries. Every argument selected at grade $i\le j$ is a product of an available logarithm and an element of $F_{i-1}\subseteq F_{j-1}$. At each stage we added the necessary logarithms first.

Suppose $\sum_i q_i b_i\lambda_i\in H$ with $q_i\in\Q$. Write $\lambda_i=\sum_k c_{ik}L_k$ with $c_{ik}\in F_{j-1}$. Comparing coefficients of $L$ over $F_j$ gives
\[
 \sum_i q_i c_{ik} b_i\in F_{j-1}\qquad\text{for every }k.
\]
By \eqref{eq:grade} all $q_i c_{ik}$ vanish. Each row has a nonzero entry, so all $q_i$ vanish.

We may therefore include all these arguments in $Z_{j+1}$. Each $z_i=b_i\lambda_i$ is algebraic over $\Q(D,e^D)$, where $D$ is the current list of logarithms and exponential arguments in Lemma~\ref{lemma:logarithms-and-exponential-arguments}. By Lemma~\ref{lemma:logarithms-and-exponential-arguments}, the new exponentials are algebraically independent over $F_j$. Cutting at the entries into grade $j+1$ yields monomials in distinct coordinate directions, so Lemma~\ref{lemma:laurent-monomials-with-nonproportional-exponent-vectors} proves \eqref{eq:grade} at the next grade. The remaining operations up to that grade take place in $F_{j+1}$. Both induction claims follow.

If the outputs have different grades, apply \eqref{eq:grade} to the higher one to rule out equality. If both have the same positive grade, apply it to the pair. If both have grade zero, the assumed algebraic separation suffices.
\end{proof}

\subsection{The multiplicative case}
\begin{proof}[Proof of Theorem~\ref{theorem:reduction-to-algebraic-evaluations} for multiplication]
Prune both expressions as in Theorem~\ref{theorem:pruning-zero-branches}. The case $|K|=1$ is immediate. Suppose $|K|\ge2$ and $\operatorname{Sep}_\times(\al)$ holds. By Corollary~\ref{corollary:independence-of-path-products} the list
\[
 L=\bigl(2\pi i,(\Log X_s)_{s\in K}\bigr)
\]
is linearly independent over $\Q$. Indeed, clearing denominators and exponentiating a relation gives a relation among the path products. Start the construction of Lemma~\ref{lemma:logarithms-and-exponential-arguments} with this $L$.

The principal logarithm of each intermediate value is a linear combination of the entries of $L$ over the field generated by the values computed so far. Multiplication adds logarithms, and integer powers multiply them by integers. At the next level of a tetration the logarithm of the base is multiplied by the nonzero value of the preceding level. Returning to the principal logarithm alters only the coefficient of $2\pi i$.

Process the tetration arguments in order, appending each to $Z$ whenever it lies outside the rational span of the existing list. Each new argument is algebraic over $\Q(D,e^D)$, where $D$ includes both the initial logarithms in $L$ and the arguments already selected in $Z$. For a dependent argument, clearing denominators makes its exponential algebraic over the earlier exponentials. Thus every computed value belongs to $\operatorname{acl}(\Q(e^Z))$, over which $L$ is linearly independent by Lemma~\ref{lemma:logarithms-and-exponential-arguments}.

In the final logarithm, each leaf coefficient is a product of nonzero factors along its branch. The children of a multiplication have disjoint supports. In tetration, every coefficient in the base logarithm is multiplied by the nonzero preceding level. Subtracting the logarithms of outputs on disjoint supports leaves a nonzero leaf coefficient, so the outputs differ. For both operations the converse follows from $\al\subseteq\un$. This completes the proof of Theorem~\ref{theorem:reduction-to-algebraic-evaluations}.
\end{proof}

\section{Galois constraints on algebraic addition}\label{sec:galois-constraints-on-algebraic-addition}
Let $F=\Q^{\mathrm{ab}}\subset\Qa$ be the maximal abelian extension of $\Q$. It contains $E$ and all roots of unity. Recall the group \(\mathcal R\) of radicals introduced in Section~\ref{sec:algebraic-evaluations-and-multiplicative-independence}.

\Needspace{4.5\baselineskip}
\begin{theorem}[Radicals of rational numbers and their classes]\label{theorem:radicals-of-rational-numbers-and-their-classes}
For \(x=\xi\prod_p p^{a_p}\in\mathcal R\), we have
\[
 x\in F\quad\Longleftrightarrow\quad 2a_p\in\Z\ \text{for every prime }p.
\]
Consequently we have a group isomorphism
\[
 G=\mathcal R/(\mathcal R\cap F^\times)\ \simeq\ \bigoplus_p\Q/\Z,\qquad
 x(\mathcal R\cap F^\times)\longmapsto (2a_p+\Z)_p .
\]
\end{theorem}
\begin{proof}
Remove the root of unity and put $u=\prod_p p^{a_p}>0$. If $u\in F$, then $\Q(u)$ is a real abelian Galois extension of $\Q$. Choose $N$ with $u^N\in\Q$. The only possible real roots of $X^N-u^N$ are $\pm u$, so $u^2\in\Q$. Conversely, if $u^2\in\Q$, then $u$ lies in an abelian extension of degree at most two. Prime factorization in $\Q$ identifies the kernel. Halving rational representatives in each component gives surjectivity.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{lemma}[Stability under chains]\label{lemma:stability-under-chains}
In an algebraic evaluation, a chain with nonzero output starting in $\mathcal R$ stays in $\mathcal R$. Starting outside $\mathcal R$, it remains outside and acts as a single nonzero integer power.
\end{lemma}
\begin{proof}
Nonzero integer powers preserve membership in $\mathcal R$ in both directions. By Lemma~\ref{lemma:forms-of-algebraic-tetration} and its proof, an algebraic tetration of height at least two has rational base, and every positive level is a rational power of that base.
\end{proof}

\subsection{Kummer extensions and subexpressions}
For a finite subgroup $H\le G$, choose representatives $r_h\in\mathcal R$ of $h\in H$, with $r_0=1$. The field $L_H=F(r_h:h\in H)$ is independent of the choices. If $N$ is the exponent of $H$, then
\[
 H\longrightarrow F^\times/(F^\times)^N,\qquad h\longmapsto r_h^N(F^\times)^N
\]
is an injective homomorphism. Indeed, $r_h^N=f^N$ with $f\in F^\times$ implies $r_h/f\in\mu_N\subset F$. By Kummer duality~\cite{Lang},
\[
 \operatorname{Gal}(L_H/F)\simeq\operatorname{Hom}(H,\mu_N),\qquad
 [L_H:F]=|H|,\qquad L_H=\bigoplus_{h\in H}F r_h .
\]

Each summand in the last decomposition is a character eigenspace. Multiplication adds the classes up to a factor in $F^\times$. Uniqueness of the expansion in $L_{H+H'}$ gives
\begin{equation}
 L_H L_{H'}=L_{H+H'},\qquad L_H\cap L_{H'}=L_{H\cap H'}.
 \label{eq:kummer-fields}
\end{equation}

In an algebraic additive expression with zero branches pruned, select the subtrees maximal under inclusion among those whose outputs belong to $\mathcal R$. Replace each by its output. These subtrees have disjoint supports. All remaining nodes have outputs outside $\mathcal R$, so their chains act as integer powers by Lemma~\ref{lemma:stability-under-chains}. Any remaining original leaf has input in \(F\). In the power case this follows from \(X_s\in E\). In the tower case every \(X_s\) is in \(\mathcal R\) by Proposition~\ref{proposition:common-direction-in-the-tower-case}, so Lemma~\ref{lemma:stability-under-chains} puts every leaf under a selected subtree. For \(|K|=1\), Lemma~\ref{lemma:forms-of-algebraic-tetration} gives rationality of the first tower base \(w_j^k\), so \(w_j\), \(z_j\) and \(X_s\) belong to \(\mathcal R\) directly.

Let $S$ be the support of the pruned expression and $H_S$ the subgroup generated by the classes of the selected outputs. This subgroup depends on the expression as well as on $S$. If no subtree is selected, $H_S=0$. The subgroup is finite, being abelian and generated by finitely many elements of finite order. Induction on the remaining operations shows that the final value belongs to $L_{H_S}$.

\Needspace{4.5\baselineskip}
\begin{theorem}[Field containing a collision value]\label{theorem:field-containing-a-collision-value}
If two pruned algebraic additive expressions on disjoint supports $S,T$ have the same output $z\ne0$, then
\[
 z\in L_{H_S\cap H_T},\qquad [F(z):F]\mid |H_S\cap H_T|.
\]
\end{theorem}
\begin{proof}
Apply \eqref{eq:kummer-fields} to the fields containing the outputs and use the tower law for degrees.
\end{proof}

\subsection{Subfields preserved by powers}
For $0\ne z=\sum_{h\in H}c_hr_h\in L_H$, set
\[
 A(z)=\{h:c_h\ne0\},\qquad D(z)=\langle h-h':h,h'\in A(z)\rangle .
\]
Each $c_h$ is the coefficient after combining all terms of that class and carrying out all cancellations.

\Needspace{4.5\baselineskip}
\begin{theorem}[Field generated by a power]\label{theorem:field-generated-by-a-power}
For $h_0\in A(z)$ and $k\in\Z\setminus\{0\}$,
\[
 F(z^k)=L_{D(z)+\langle kh_0\rangle}.
\]
In particular, $F(z)=L_{\langle A(z)\rangle}$.
\end{theorem}
\begin{proof}
An element $\sigma\in\operatorname{Gal}(L_H/F)$ fixes $z^k$ precisely when $\sigma z=\omega z$ for some $\omega$ satisfying $\omega^{|k|}=1$. By the eigenspace decomposition, the character corresponding to $\sigma$ must take the same value $\omega$ on all of $A(z)$. Equivalently, it is trivial on $D(z)$ and on $kh_0$. Apply Kummer duality and the Galois correspondence. Changing $h_0$ changes $kh_0$ by an element of $D(z)$.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[Degree drop under a power]\label{corollary:degree-drop-under-a-power}
Fix $h_0\in A(z)$ and $k\in\Z\setminus\{0\}$. Put $M=\langle A(z)\rangle$ and let $b$ be the order of $h_0+D(z)$ in $M/D(z)$. Then
\[
 [F(z):F(z^k)]=\gcd(b,|k|),\qquad L_{D(z)}\subseteq F(z^k).
\]
\end{corollary}
\begin{proof}
The group $M/D(z)$ is cyclic with generator $h_0+D(z)$. The subgroup generated by $k$ times this generator has index $\gcd(b,|k|)$. Apply Theorem~\ref{theorem:field-generated-by-a-power} and the Kummer correspondence.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Preservation of two additive branches}

\begin{theorem}[Incomparable subfields]\label{theorem:incomparable-subfields}
Suppose $a,b\in L_H$ and neither $F(a)$ nor $F(b)$ contains the other. Then $a+b\ne0$ and for every nonzero integer $k$,
\[
 F((a+b)^k,a)=F((a+b)^k,b)=F(a,b).
\]
Consequently $(a+b)^k$ belongs to neither subfield.
\end{theorem}
\begin{proof}
If $a=-b$, the two fields would coincide. Now suppose $\sigma\in\operatorname{Gal}(F(a,b)/F)$ fixes $b$ and $(a+b)^k$. For some root of unity $\omega$,
\[
 \sigma(a)-\omega a=(\omega-1)b .
\]
The extension is abelian, so the left side belongs to $F(a)$. Since $b\notin F(a)$, we have $\omega=1$, and $\sigma$ fixes $a$ as well. Apply the Galois correspondence and interchange $a,b$ to obtain both equalities.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[A necessary condition for an additive collision]\label{corollary:a-necessary-condition-for-an-additive-collision}
Compare two pruned algebraic additive expressions. Suppose the inputs $a,b$ to the last addition in one expression satisfy Theorem~\ref{theorem:incomparable-subfields}, with $F(a)=L_{H_a}$ and $F(b)=L_{H_b}$. If the other output lies in $L_{H_T}$, a collision requires
\[
 H_a\subseteq H_b+H_T,\qquad H_b\subseteq H_a+H_T .
\]
If a collision occurs and $H_a\cap H_b=0$, then $|H_T|\ge\max(|H_a|,|H_b|)$.
\end{corollary}
\begin{proof}
By Theorem~\ref{theorem:incomparable-subfields} no positive power of $a+b$ is rational, so the final chain acts as an integer power by Lemma~\ref{lemma:stability-under-chains}. A collision therefore implies $F(a,b)\subseteq L_{H_b+H_T}$ and the analogous inclusion with $a,b$ interchanged. The subgroup inclusions follow from \eqref{eq:kummer-fields}. If $H_a\cap H_b=0$, then $H_a$ embeds into $(H_T+H_b)/H_b$, whose order is at most $|H_T|$. Symmetry yields the bound for $H_b$.
\end{proof}

\section{Separation by private prime ideals}\label{sec:separation-by-private-prime-ideals}
For a nonzero prime ideal $\mathfrak p$ of $R$, write $v_{\mathfrak p}(x)$ for the exponent of $\mathfrak p$ in the factorization of the principal fractional ideal $(x)$. In a finite extension containing the computed values, extend the valuation by choosing a prime ideal above $\mathfrak p$ and dividing its valuation by the ramification index.

\Needspace{4.5\baselineskip}
\begin{definition}[Private prime ideal of an endpoint]\label{definition:private-prime-ideal-of-an-endpoint}
We say that every endpoint has a private prime ideal if for each $s\in K$ there exists a prime ideal $\mathfrak p_s$ with
\[
 v_{\mathfrak p_s}(w_s)>0,\qquad
 v_{\mathfrak p_s}(w_j)=0\quad(j\in J,\ j\ne s).
\]
The comparison includes visited positions that are not endpoints.
\end{definition}

\Needspace{4.5\baselineskip}
\begin{lemma}[Endpoint valuation matrix]\label{lemma:endpoint-valuation-matrix}
If every endpoint has a private prime ideal, the vectors of finite valuations of the path products $X_s$ are linearly independent over $\Q$.
\end{lemma}
\begin{proof}
At the private prime ideal of an endpoint $s$, the valuation of a path product is
\[
 v_{\mathfrak p_s}(X_u)=\alpha_s\,v_{\mathfrak p_s}(w_s)\,\mathbf 1_{s\in J_u}.
\]
Group the endpoints by side of the origin and order each group by increasing distance from the origin. Each diagonal block is upper triangular with nonzero diagonal entries. Both off-diagonal blocks vanish. Thus the columns are linearly independent.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{theorem}[Private prime ideals and multiplicative separation]\label{theorem:private-prime-ideals-and-multiplicative-separation}
If every endpoint has a private prime ideal, multiplicative separation holds under \(\rr\), hence also under \(\al\) for an algebraic initial chain.
\end{theorem}
\begin{proof}
All finite valuations of a root of unity vanish. Applying Lemma~\ref{lemma:endpoint-valuation-matrix} to $\prod_sX_s^{b_s}\in\mu_\infty$ gives $b_s=0$ for all $s$. Theorem~\ref{theorem:criterion-for-a-multiplicative-collision} proves the assertion.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[Private primes under Schanuel's conjecture]\label{corollary:private-primes-under-schanuel-s-conjecture}
Assuming (SC), the same hypothesis implies $\operatorname{Sep}_\times(\un)$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{theorem:reduction-to-algebraic-evaluations} to Theorem~\ref{theorem:private-prime-ideals-and-multiplicative-separation}.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{theorem}[Additive expressions with positive internal multipliers]\label{theorem:additive-expressions-with-positive-internal-multipliers}
Suppose every endpoint has a private prime ideal and the row multipliers \(\alpha_s\) have a common sign on each side separately among the used endpoints. This sign condition is automatic in the power case. Compare two algebraic additive expressions on disjoint supports. Assume that all intermediate values and both final outputs are nonzero. Suppose each chain following a binary operation has a positive rational multiplier as in Lemma~\ref{lemma:action-of-a-chain}. Leaf multipliers may have either sign.

If all the endpoints used lie on one side of the origin, or if exactly one lies on one of the two sides, the outputs differ.
\end{theorem}
\begin{proof}
Let $u_s$ be the output of leaf $s$. Write $\lambda_s$ for its multiplier in Lemma~\ref{lemma:action-of-a-chain} and set \(a_s=\alpha_s\lambda_s\). At a private prime for \(s\), the valuation of another leaf \(u_j\) is \(\lambda_j\alpha_s v_{\mathfrak p_s}(w_s)\mathbf 1_{s\in J_j}\). When nonzero it has the sign of \(a_j\) by the sign hypothesis.

If some $a_s<0$, choose a side with such endpoints and take the farthest one on that side with $a_s<0$. At $\mathfrak p_s$, the valuation of \(u_s\) is negative. Every endpoint \(u\) farther out on the same side has \(a_u>0\) and hence positive valuation at this prime. The paths of all remaining leaves have valuation zero. Every subexpression built solely from the other leaves has nonnegative valuation by the nonarchimedean inequality and positivity of the internal multipliers. The chosen branch therefore retains a negative valuation, the unique minimum at each addition. The other expression has nonnegative valuation.

Now suppose all $a_s$ are positive. If all endpoints lie on one side, use the private prime ideal of the second closest endpoint. Only the path to the closest endpoint has valuation zero. All others have positive valuation. If both sides occur and one has a single endpoint, use the private prime ideal of the nearest endpoint on the opposite side. Again, exactly one leaf has valuation zero. Along its branch zero remains the minimum valuation, while the other expression has positive valuation.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Prime ideals fixed by conjugation}

\begin{proposition}[Independence of rows]\label{proposition:independence-of-rows}
In any admissible system let \(I\subseteq J\). Suppose every prime ideal dividing two different terms \(w_i,w_j\) with \(i,j\in I\) is fixed by complex conjugation. Then the classes \([w_i]\), \(i\in I\), are independent, and so are the classes \([z_i]\). In particular, it suffices that every prime ideal over a nonzero difference \(i-j\) for \(i,j\in I\) be fixed by conjugation.
\end{proposition}
\begin{proof}
In a relation modulo torsion, each prime ideal of a participating row must divide a second participating row. Otherwise its valuation would leave just one nonzero summand. Thus the ideal of each participating term is invariant under conjugation. The same holds for its test row \(y_i=w_i^{|p_i|}\). The quotient \(y_i/\overline{y_i}\) is then a unit, of absolute value one at every embedding. The signed permutation argument of Lemma~\ref{lemma:nonunits-and-the-coefficient-test} shows that \(y_i\) is a monomial. Its sole absolute coefficient exceeds one and is coprime to those of the other participating rows. Taking a prime divisor of this coefficient excludes its participation. This proves independence for the original rows and hence also for their nonzero rational multiples \([z_i]=\alpha_i[w_i]\).

Finally, a common prime ideal divides \((i-j)W\) and cannot divide \(W\), by primitivity. It therefore divides \(i-j\).
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[Path classes and short intervals]\label{corollary:path-classes-and-short-intervals}
Under the hypothesis of Proposition~\ref{proposition:independence-of-rows} with \(I=J\), all path classes are independent. This applies at \(n=1\) for every interval and at every level when \(\ell=3\). In the latter case both operations separate under \(\rr\) on the trees, without a hypothesis on intermediate levels of the admissible initial chain.
\end{corollary}
\begin{proof}
Expand a path relation in the independent row classes. The farthest endpoint used on either side occurs in just one participating path. Removing it and repeating proves independence. At \(n=1\) conjugation is trivial. In a three-row interval all nonzero differences have absolute value one or two, and the unique prime ideal over two is fixed by conjugation. There are at most two endpoints, so a collision would equate nonzero rational multiples of two independent classes.
\end{proof}

\section{Prime divisors of coefficients and density}\label{sec:prime-divisors-of-coefficients-and-density}
Sections~\ref{sec:prime-divisors-of-coefficients-and-density}--\ref{sec:rigidity-of-coefficient-supports} concern the power case \(\pre=P_m\) unless stated otherwise. We assume \(|K|\ge2\) and use \(d=2^{n-1}\), \(r=|m|\). By Lemma~\ref{lemma:nonunits-and-the-coefficient-test}, the elements tested in an admissible system are \(y_j=w_j^r\) for either sign of \(m\). Use the basis at level \(n\). A missing coordinate is a zero entry, and full support means that all \(\ell d\) entries are nonzero. Rational primes divide integer coordinates, and prime ideals divide cyclotomic integers.

\subsection{A prime-by-prime criterion}
For each rational prime \(p\), put
\[
 M_p=\{(j,h): c_{jh}\ne0,\ p\mid c_{jh}\}.
\]
The coefficient condition is equivalent to \(|M_p|\le1\) for every \(p\) together with \(|c_{jh}|>1\) for every nonzero coefficient. At most one nonzero coefficient is even.

\Needspace{4.5\baselineskip}
\begin{lemma}[A finite test along a line]\label{lemma:a-finite-test-along-a-line}
Suppose that the \(2d\) integer coordinates of \((t,W)\) vary along \(\mathbf a+u\mathbf b\), where \(\mathbf a,\mathbf b\in\Z^{2d}\), \(\mathbf b\ne0\), and \(u\in\Z\). Discard the identically zero coordinate polynomials of \((t+jW)^r\). Suppose that the remaining polynomials \(f_1,\ldots,f_N\in\Z[u]\) are nonconstant and pairwise coprime in \(\Q[u]\). Using resultants, put
\[
 D=\prod_{i<l}|\operatorname{Res}(f_i,f_l)|,\qquad
 G_p=\{v\in\mathbb F_p:\#\{i:f_i(v)=0\}\le1\}.
\]
Exclude the finitely many parameters for which some \(f_i(u)\) is \(0\) or \(\pm1\). The coefficient condition then holds if and only if \(u\bmod p\in G_p\) for every \(p\mid D\). If every such \(G_p\) is nonempty, infinitely many \(u\) pass the coefficient test.
\end{lemma}
\begin{proof}
The adjugate of the Sylvester matrix expresses each resultant as a combination of the two input polynomials over \(\Z[u]\). Every common prime divisor of two specialized values therefore divides \(D\). Apply the Chinese remainder theorem to the remaining finite list of congruence conditions.
\end{proof}

This test concerns only the coefficients. One must separately check \(W\ne0\), nonvanishing of the terms, distinctness of their powers and the primitivity condition.

\subsection{Full support and density}
For a positive integer \(B\), consider the box \([-B,B]^{2d}\cap\Z^{2d}\). Density is the limiting proportion in these boxes as \(B\to\infty\). To compute relative density within a family, restrict both counts to that family and divide by its size in the box, assumed positive for all large \(B\).

\lead{Quantifiers}
Count a pair \((t,W)\) once even when several chains work. In the power case at level \(n=1\), admissibility means precisely that the integers \(|w_j|\) exceed one and are pairwise coprime. This is independent of \(m\). A collision for any \(m\ne0\) can then be evaluated with the original \(B_s\) by prepending \(P_m\) at the leaves. For \(d>1\), the admissible exponents may depend on the pair. Theorem~\ref{theorem:a-bound-simultaneous-in-the-exponent} controls their union directly.

\Needspace{4.5\baselineskip}
\begin{lemma}[Units at odd primes]\label{lemma:units-at-odd-primes}
For every odd prime \(p\) and every power of two \(d\ge2\) there is a unit \(U\) of \(\mathcal B_p=\F_p[X]/(X^d+1)\) such that \(U^{d-1}\) has all \(d\) coefficients nonzero. For \(r\mid d-1\), take the constant local progression with value \(U^{(d-1)/r}\).
\end{lemma}
\begin{proof}
For \(p\ge d\) take \(U=1-X\). All binomial coefficients of order \(d-1\) are units modulo \(p\), and \(1^d+1\ne0\). For \(p<d\) it suffices to construct a full-support \(V\) with \(V^M=1,\ \gcd(M,d-1)=1\). Indeed use \(U=V^a\) with \(a(d-1)\equiv1\bmod M\).

Put \(f=\ord_{2d}(p)\), \(h=d/f\). These are powers of two and \(f\ge2\). First let \(f>h\), so \(d\ge8\) and \(f\ge4\) (at \(d=4,p=3\) one has \(f=h=2\)). Set \(Q=p^{f/2}\). We have \(Q^2\equiv1\bmod 2d,\ Q\not\equiv1\bmod 2d\) and \(Q\equiv1\bmod 8\), hence \(Q\equiv1+d\bmod 2d\) and \(X^Q=-X\). A prime \(q\mid\gcd(d-1,Q+1)\) would be odd with \(\ord_q(p)=f\), giving \(q\ge f+1\) and \((d-1)/q\equiv-1\bmod f\). This would imply \(d-1\ge(f+1)(f-1)=f^2-1\), contradicting \(d=fh<f^2\).

For \(c\in\F_p^\times\) with \(c^d\ne-1\), the element
\[
 F(cX)=\frac{1+cX}{1-cX}
       =\frac{1-c^d+2\sum_{i=1}^{d-1}c^i X^i}{1+c^d}
 \quad\text{satisfies}\quad F(cX)^Q=F(cX)^{-1}.
\]
If \(p-1\) has an odd prime factor, choose \(c\) of odd order greater than one. Then \(c^d\ne\pm1\) and \(V=F(cX), M=Q+1\) work. Otherwise \(F(X)=X+\cdots+X^{d-1}\). Put
\[
 D=\begin{cases}
 bX^{d/2},\quad b^2=-1,\ b\ne2 & p>3,\\
 X^{d/4}+X^{3d/4} & p=3.
 \end{cases}
\]
Here \(D^2=1\). In the first case \(4\mid p-1\), and in the second \(-2=1\). Put \(e_\pm=(1\pm D)/2,\ V=(e_++X^{-1}e_-)F(X)\). Orthogonality of the idempotents gives \(V^{2d(Q+1)}=1\). Direct expansion gives
\[
 2V=2\sum_{i=0}^{d-1}X^i-1-X^{d-1}-(1+X^{-1})D .
\]
The last term changes distinct interior positions. The end coefficients are \(1\), the others \(2\) or \(2-b\), with \(b=1\) when \(p=3\). This proves the claim for \(f>h\).

Now suppose \(f\le h\) and let \(L=h/f\). We construct \(V\) with \(V^{2d}=1\). First we check that
\[
 v_2(p^f-1)=v_2(2d),\qquad v_2(p^2-1)=v_2(4h).
\]
For \(f\ge4\), the proof of \(p^{f/2}\equiv1+d\bmod 2d\) above used only \(f\ge4\). Thus \(p^{f/2}-1\) has valuation \(v_2(d)\) and \(p^{f/2}+1\) has valuation \(1\). For \(f=2\), one of \(p\pm1\) is divisible by \(d\), so \(p<d\) forces \(p=d-1\), giving the same result. After the first squaring, each further squaring increases the valuation of the difference from one by exactly one. This proves both formulas.

Write \(d=bN\), \(Y=X^b\). For every \(\eta^N=-1\) prescribe \(V=A_\eta X^{j_\eta}\) on \(Y=\eta\), where \(0\le j_\eta<b\). The interpolating idempotent is \(N^{-1}\sum_{k=0}^{N-1}(Y/\eta)^k\). Thus the unique representative of degree below \(d\) satisfies
\[
 [X^{j+bk}]V=\frac1N\sum_{j_\eta=j}A_\eta\eta^{-k}
       \qquad (0\le j<b,\ 0\le k<N).
\]

\lead{If \(p\equiv1\bmod4\)}
Use \(b=f,\ N=h\) and \(\omega\in\F_p^\times\) of order \(2h\). For \(0\le j<f,\ 0\le a<L\), prescribe \(\omega^a X^j\) at \(\eta=\omega^{1+2(jL+a)}\). Every component occurs once, and \(V^{2d}=1\). The coefficient is
\[
 h^{-1}\omega^{-(1+2jL)k}\sum_{a=0}^{L-1}(\omega^{1-2k})^a\ne0,
\]
since the ratio has order \(2h>L\).

\lead{If \(p\equiv3\bmod4\)}
Use \(b=f/2,\ N=2h\). Take \(\omega\in\F_{p^2}\) of order \(4h\). Then \(\omega^p=-\omega^{-1}\) since \(p\equiv2h-1\bmod4h\), and \(\omega\) is a nonsquare. Any nonzero \(z\) with \(z^p=\pm z\) is a square since \((\pm1)^{(p+1)/2}=1\). In particular a nonsquare has nonzero trace. From \((1+\omega)^p=-\omega^{-1}(1-\omega)\) choose \(c\in\{\omega,-\omega\}\) with \(1+c\) a nonsquare and \(1-c\) a square.

For \(0\le j<b,\ 0\le a<L\), set \(u=2a-(L-1),\ \eta=\omega^{1+4(jL+a)}\). At \(\eta,-\eta\) prescribe \(\omega^u X^j,c\omega^u X^j\), respectively, and use the Frobenius conjugates at \(\eta^p,-\eta^p\). The first two kinds exhaust exponents congruent to \(1\bmod4\), the others those congruent to \(3\bmod4\). Thus \(V\) descends to \(\F_p\) and \(V^{2d}=1\). Put \(\rho=\omega^{1+4jL+2(L-1)}\). The coefficient is
\[
 (2h)^{-1}\operatorname{Tr}\!\left((1+(-1)^k c)\rho^{-k}S_k\right),
 \quad S_k=\sum_{a=0}^{L-1}(\omega^{1-2k})^{2a-(L-1)} .
\]
The ratio has order \(2h>L\). By symmetry \(S_k^p=(-1)^{L-1}S_k\), so \(S_k\) is a nonzero square. The first factor is a nonsquare for even \(k\), the second for odd \(k\), never both. The trace is nonzero.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{theorem}[Full support in primitive systems]\label{theorem:full-support-in-primitive-systems}
Fix \(n,m,K\) in the power case. An admissible system with all \(\ell d\) coefficients of the \(w_j^r\) nonzero exists exactly when
\[
 n=1\qquad\text{or}\qquad n\ge2,\quad\ell=3,\quad r\mid d-1 .
\]
In these cases full-support systems have positive density. For fixed \(m\) the density of all admissible systems is the same as that of the full-support systems.
\end{theorem}
\begin{proof}
Suppose \(d>1\). Put \(\mathcal B_p=\F_p[X]/(X^d+1)\). In the quotient \(R/(1-\zeta)=\F_2\), adjacent terms cannot both vanish. After powering, a nonzero residue gives an odd coefficient sum. As \(d\) is even, at least one coefficient is even, possibly zero. The table admits at most one nonzero even coefficient. Thus at least \(\lfloor\ell/2\rfloor-1\) positions are zero. Full support requires \(\ell=3\), and the even coefficient must be in the middle row. Both outer rows reduce to
\[
 1+X+\cdots+X^{d-1}=(X+1)^{d-1}\quad\text{in }\mathcal B_2 .
\]
The \(X+1\) multiplicity of a nonzero \(r\)-th power here is a multiple of \(r\), giving \(r\mid d-1\).

Conversely prescribe the two outer terms modulo \(2\) as \((1-X)^{(d-1)/r}\). For the middle term take an \(r\)-th root of the coefficient vector of ones with one entry changed to zero. This is possible because the vector is a unit, \(r\) is odd and the unit group is a finite \(2\)-group. Two adjacent terms determine \(t_2,W_2\). For every odd prime \(p\), the construction in Lemma~\ref{lemma:units-at-odd-primes} gives a unit \(U\in\mathcal B_p\) for which \(U^{d-1}\) has no zero coordinate. Set \(t_p=U^{(d-1)/r}, W_p=0\). For \(d=1\), use \(t_p=1,W_p=0\) at every prime.

The coordinate polynomials \(f_{j,h}\) of \((t+jW)^r\), in the \(2d\) integer coordinates of \(t,W\), are pairwise coprime over \(\Q\). Distinct rows use disjoint variables after an invertible linear change. Within one row, use evaluations at all \(d\) roots of \(X^d+1\) as independent coordinates. Taking \(r\)-th powers in these coordinates is finite and surjective, and the output coordinates are obtained by an invertible linear transformation. Two zeros impose codimension two.

Index the polynomials by \(\alpha\) and put \(g_\alpha=\prod_{\beta\ne\alpha}f_\beta\). The \(g_\alpha\) have gcd one and vanish simultaneously precisely when at least two coordinates vanish. Let \(h_\nu\) be the nonzero maximal minors of the integral matrix of \((a,b)\mapsto at+bW\). They vanish simultaneously modulo \(p\) exactly when primitivity fails there. They include both norm polynomials in disjoint variables, so their gcd is one.

The \(g_\alpha h_\nu\) have gcd one. Their common zeros are precisely the failures of either test. The local choices and \cite[Theorem~1.5 and Remark~1.6, p.~3]{BD} give positive density. Excluding \(W=0\), coefficients \(0,\pm1\) and equal powered rows costs density zero. Admissibility at \(r\) excludes units by Lemma~\ref{lemma:nonunits-and-the-coefficient-test}, so inversion preserves the test and distinctness at \(-r\). For fixed \(m\), a missing coordinate lies on a proper hypersurface.
\end{proof}

\subsection{Counting inputs with a missing coefficient}

Write \(N_{n,K}(B)\) for the number of pairs in the box that admit at least one power \(P_m\), allowing all \(m\ne0\). This is also the count for \emph{all} algebraic initial chains. Indeed every progression admitting an algebraic tower chain already admits \(P_1\), by Proposition~\ref{proposition:common-direction-in-the-tower-case}. The admissibility of \(P_1\) here concerns the input count alone. It gives no transfer of a collision from the tower case.

We give separate arguments for bounded nonlinear powers and for an unlimited range of exponents. Together they show that inputs requiring a power beyond \(P_1\) contribute a lower-order term when \(\ell\ge4\).

\Needspace{4.5\baselineskip}
\begin{proposition}[Bounded nonlinear powers]\label{proposition:bounded-nonlinear-powers}
For \(d>1\) and \(\ell\ge4\), the number of pairs admissible for some odd \(r\) with \(3\le r<d\) is \(O_{n,K}(B^{2d-2-\delta})\) for some \(\delta>0\).
\end{proposition}
\begin{proof}
There are finitely many exponents and \(d\ge4\) whenever the range is nonempty. Since the trace of \(\zeta^a\) vanishes for \(0<|a|<d\), a missing coordinate \(h\) in the powered row of \(x=w_j\) gives the homogeneous equation
\[
 F_h(x)=\operatorname{Tr}_{E/\Q}(\zeta^{-h}x^r)
       =\sum_{\sigma:E\hookrightarrow\C}\sigma(\zeta^{-h})\sigma(x)^r=0 .
\]
This integer form is diagonal with nonzero coefficients in the embedding coordinates, hence defines a smooth hypersurface in \(\mathbb P^{d-1}\). For two different rows with missing coordinates, count them independently. They determine \((t,W)\), and each has \(O_{n,K}(B^{d-2+2/(d+1)})\) possibilities by Heath-Brown~\cite[Theorem~1, p.~14]{HB94}.

Otherwise exactly one row has missing coordinates. Indeed each of two disjoint adjacent pairs contains a unit at \((1-\zeta)\), and each such row has an even coordinate, possibly zero, since its coordinate sum is odd and \(d\) is even. Only one nonzero coordinate in the entire table can be even. Thus the unique incomplete row is a unit there, and a second unit row is complete with exactly one even coordinate. All remaining rows are nonunits at this prime. Hence the two units have indices of the same parity and agree modulo \(2R\). The incomplete row therefore has exactly one missing coordinate. A complete nonunit row has all coordinates odd, so \(r\mid d-1\) as in Theorem~\ref{theorem:full-support-in-primitive-systems}.

Count the incomplete row \(x\), allowing \(W\) to vary freely. For \(d\ge16\), Heath-Brown~\cite[Theorem~2, p.~14]{HB94} gives \(O_{n,K}(B^{d-3+15/(d+5)})\) choices. For \(d=8\) we have \(r=7\). Verzobio~\cite[Theorem~1.1 and (1.2), p.~1]{Verzobio} gives \(O_\epsilon(H^{5+2/\sqrt7+\epsilon})\) projective points of height at most \(H\).

For \(d=4\) we have \(r=3\). The smooth cubic surface is geometrically irreducible. No allowed point lies on any of its lines. Indeed, on a line the four embedding coordinates restrict to binary linear forms, none identically zero if the line contains such a point. Cubes of at most four pairwise nonproportional binary linear forms are independent by the Vandermonde determinant. Hence cancellation occurs within each proportionality class. There is no singleton, and the forms span a space of dimension two, so both classes have size two. At the point, two conjugates of \(z=\zeta^{-h}x^3\) are therefore negatives of one another. Some Galois element sends \(z\) to \(-z\). The support of \(z\) is \(\{1,2,3\}\), with distinct absolute coefficients, so the signed permutation would send both \(\zeta\) and \(\zeta^2\) to their negatives, an impossibility. Heath-Brown~\cite[Theorem~6, p.~557]{HB02} bounds the remaining projective points by \(O_\epsilon(H^{52/27+\epsilon})\).

The integer-vector bounds above apply directly in the box for \(x\). In both projective bounds take \(\epsilon\) small enough that the exponent lies strictly between \(1\) and \(d-2\). Summing at \(H=(1+|j|)B/c\) over positive contents \(c\le(1+|j|)B\) preserves that exponent, proving the result.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{lemma}[Lattice points on subanalytic sets]\label{lemma:lattice-cells}
Let \(1\le h\le N\) and let \(D\subseteq\Z_2^N\) be subanalytic of dimension at most \(h\). For a nonempty set, dimension is the largest number of coordinates onto which the projection has nonempty interior. Set \(\dim\varnothing=-\infty\). There are \(O_D(B^h)\) integer points of \(D\) in \([-B,B]^N\). If \(D\) contains no nonempty relatively open subset of an affine \(h\)-plane over \(\Q_2\), there are
\[
                         O_D(B^{h-1/(h+2)})
\]
such points.
\end{lemma}
\begin{proof}
Use the uniform parametrization theorem of Cluckers, Comte and Loeser~\cite[Defini\-tions~3.2.1--3.2.2 and Theorem~3.2.3, pp.~23--24]{CCL}. Its index set is finite over \(\Q_2\) because the residue rings are finite. For dimension \(m\), order one gives finitely many \(1\)-Lipschitz maps from subsets of \(\Z_2^m\) covering the set. Thus it meets \(O(2^{am})\) residue classes modulo \(2^a\). Take \(2B<2^a\le4B\). This bound is uniform in definable families, splitting by dimension, a definable condition by the projection criterion.

It remains to consider \(m=h\). Use order two and choose a power of two \(M\asymp_h B^{(h+1)/(h+2)}\) with \(M^{h+2}>(h+1)!(2B)^{h+1}\). Split each parameter domain modulo \(M\). Within one class for a single map all image differences lie in \(M\Z_2^N\). Measured from the preimage of a fixed integer point in the class, each difference is its linear Taylor term modulo \(M^2\). Thus every minor of order \(h+1\) of these differences is divisible by \(M^{h+2}\), since the linear terms have rank at most \(h\). For integer points in the box, the real determinant bound forces each such minor to vanish.

The integer points in this class therefore lie in an affine \(h\)-plane \(L\). The intersection \(D\cap L\) has dimension at most \(h-1\), since an \(h\)-coordinate projection with interior would be invertible on \(L\) and give an open piece. Fix one integer point \(y\) of the class. Apply the uniform order-one bound to the family
\[
                 \{v\in\Z_2^N:y+Mv\in D\cap L\}
\]
of dimension at most \(h-1\), with parameters \(L,y\) and \(M\in\Q_2^\times\). Every point in the class has the form \(y+Mv\) with integral \(v\) of size at most \(2B/M\). Summing over \(O_D(M^h)\) classes gives \(O_D(M^h(B/M)^{h-1})\), as claimed.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{lemma}[Simultaneous missing coordinates]\label{lemma:simultaneous-missing}
Choose \(k=2\) or \(3\) distinct row indices and a column \(h_j\) in each. Suppose \(d\ge2\) for \(k=2\) and \(d\ge4\) for \(k=3\). Count pairs \((t,W)\) for which these terms are units at \((1-\zeta)\) and
\[
                    C_{h_j}(w_j^r)=0
\]
on the chosen rows for some common integer \(r\ge2\), where \(C_h\) extracts coefficient \(h\) in the integral basis. The count is \(O_{n,J}(B^{2d-1})\) for two rows and \(O_{n,J}(B^{2d-2-1/(2d)})\) for three.
\end{lemma}
\begin{proof}
Work in \(F=\Q_2(\zeta)\) with \(\mathcal O=\Z_2[\zeta]\), in the same basis. Since \(2\) is totally ramified, \(F/\Q_2\) is Galois of degree \(d\). A unit \(u\) satisfies \(u^d\equiv1\pmod{2\mathcal O}\), hence \(u^{2d}\equiv1\pmod{4\mathcal O}\). For \(\rho=a+2dz\) with \(0\le a<2d\) integral and \(z\in\Z_2\), put
\[
               u^\rho=u^a\exp\big(z\log(u^{2d})\big).
\]
This interpolates integer powers multiplicatively. It is locally analytic and subanalytic in the \(\Q_2\)-coordinates, since \(\log(1+4v)\) and \(\exp(4v)\) are restricted power series for \(v\in\mathcal O\). Its derivative in \(u\) is \(\rho u^{\rho-1}\).

\lead{Dimension}
Let \(D\subseteq\mathcal O^2\) be the subanalytic set obtained by allowing \(\rho\in\Z_2\setminus\{0,1\}\) in place of \(r\), with the same unit conditions. Write \(\operatorname{Tr}=\operatorname{Tr}_{F/\Q_2}\). Since \(dC_h(v)=\operatorname{Tr}(\zeta^{-h}v)\), the rows of the Jacobian in \((t,W)\) are represented under the trace pairing, up to a common nonzero factor, by
\[
              (g_j,jg_j),\qquad g_j=\zeta^{-h_j}w_j^{\rho-1}.
\]
Any two are independent over \(\Q_2\). At rank \(k\) the implicit function theorem gives \(2d+1-k\) parameters, including \(\rho\).

If three rows are dependent, subtracting a multiple of the first component of the relation from the second eliminates one index. The other two \(g_i,g_j\) are proportional over \(\Q_2\), so
\[
          (w_j/w_i)^{\rho-1}=\lambda\zeta^{h_j-h_i},
          \qquad \lambda\in\Q_2^\times .
\]
The derivative in \(w_j/w_i\) is invertible, so this ratio is locally a function of \((\rho,\lambda)\). The single equation for \(w_i\) leaves \(d-1\) further parameters. These two rows determine \((t,W)\), and \(d+1\le2d-2\).

By second countability this gives a countable cover by analytic images of at most \(2d+1-k\) parameters. Every projection to more coordinates has Haar measure zero since the maps are Lipschitz on sufficiently small balls. Thus \(\dim D\le2d+1-k\). Lemma~\ref{lemma:lattice-cells} proves the two-row bound.

\lead{Excluding affine pieces}
Suppose \(k=3\) and \(D\) contains a relatively open piece of an affine plane of dimension \(2d-2\). Any two chosen rows determine the pair, so some row \(x=w_i\) has projection rank at least \(d-1\) on the plane. Holding \(x\) fixed lets \(W\) vary in a fixed direction space \(U\subset F\) of dimension at least \(d-2\).

Choose \(x\) in the relatively open row image so that its conjugates have distinct \(2d\)-th powers. The coincidences of conjugate powers lie in finitely many linear subspaces \(\sigma x=\xi x\), with \(\sigma\ne1\) and \(\xi^{2d}=1\). Each has dimension at most \(d/2\), since the quotient of two nonzero solutions belongs to the fixed field of \(\sigma\). Thus these finitely many subspaces cannot cover the row image of rank at least \(d-1>d/2\). If \(\dim U\le d/2\), we can avoid \(U\) as well.

For this \(x\) only finitely many \(\rho\) solve the row equation. Otherwise on one coset \(\rho=a+2dz\) the restricted power series
\[
     \sum_\sigma\sigma(\zeta^{-h_i} x^a)\,\big((\sigma x)^{2d}\big)^z
\]
would vanish identically, contradicting the Vandermonde determinant at \(z=0,\ldots,d-1\). Here we used the one-variable zero bound. Dividing by a linear factor at a zero strictly decreases the last index of a coefficient of maximal absolute value in a nonzero restricted series.

Some fixed eligible \(\rho\) therefore works on a relatively open part of the fiber in \(W\), since finitely many closed sets cover it. For either other row \(y=w_j\), the first and second derivatives along this fiber show that the nondegenerate form
\[
 (u,v)\longmapsto\operatorname{Tr}_{F/\Q_2}\bigl(\zeta^{-h_j}y^{\rho-2}uv\bigr)
\]
vanishes on \(U\times U\) and on \(\{y\}\times U\), since \(\rho\ne0,1\). Hence \(d-2\le\dim U\le d/2\). Only \(d=4\), \(\dim U=2\) remain. Then \(U=U^\perp\) for each form, so both other rows belong to \(U\). Their affine combination \(x\) does as well, contrary to its choice. Lemma~\ref{lemma:lattice-cells} proves the improved count \(O_{n,J}(B^{2d-2-1/(2d)})\).
\end{proof}

\Needspace{4.5\baselineskip}
\begin{theorem}[Counting the union over all powers]\label{theorem:a-bound-simultaneous-in-the-exponent}
Fix \(n>1\) and \(K\) with \(|K|\ge2\).
\begin{enumerate}
\item For \(\ell=3\), the number of pairs admitting a power with at least one missing coordinate is \(O_{n,K}(B^{2d-1})\). The density of the union is the sum of the positive full-support densities for the positive divisors of \(d-1\).
\item For \(\ell\ge4\) there is a constant \(c_{n,K}>0\) such that
\[
             N_{n,K}(B)\sim c_{n,K}(2B+1)^{2d-2}.
\]
For \(d=2\) these pairs are exactly the admissible common directions. For \(d\ge4\) the number admitting any \(|m|>1\) is \(O_{n,K}(B^{2d-2-\eta})\) for some \(\eta>0\). For \(\ell\ge4\) and every \(d>1\), the proportion of these pairs admitting \(P_1\) tends to one.

\end{enumerate}
\end{theorem}
\begin{proof}
We use the elementary common-direction criterion in Theorem~\ref{theorem:sufficient-conditions-for-a-common-direction}, proved independently of these counts. Every even admissible exponent puts the pair in a common direction, already counted at \(r=1\). Such pairs contribute \(O_n(B^2)\).

Call a row regular if all its nonzero coefficients are odd. At least \(\ell-1\) rows are regular. For \(r\ge d\) a regular row comes from a unit at \((1-\zeta)\), since otherwise its power vanishes modulo \(2R\). Thus its support has odd cardinality, strictly less than \(d\). For \(\ell=3\), use two such rows in Lemma~\ref{lemma:simultaneous-missing}. For the finitely many \(r<d\) any missing coordinate cuts out a proper hypersurface, with \(O_{n,K}(B^{2d-1})\) integer points by the polynomial grid bound. For a full table the order of either outer term modulo \(2R\) at \(X+1\) is \((d-1)/r\), as in Theorem~\ref{theorem:full-support-in-primitive-systems}. Thus two distinct positive exponents cannot give full tables on the same pair. This proves (1).

\lead{Exponent one}
Suppose \(\ell\ge4\). At \(r=1\), a missing coordinate forces a whole column to vanish. Indeed, if an entry is zero at \(s\), its column is \((j-s)c\). The adjacent row rules out \(|c|=1\), and two nonzero entries would violate coprimality for \(|c|>1\). By Theorem~\ref{theorem:full-support-in-primitive-systems} there must be a missing coordinate. The admissible pairs therefore lie in the union of the \(d\) coordinate planes \(t_h=W_h=0\), where \(t_h,W_h\) denote coefficients in the integral basis.

On each plane the remaining linear forms \(t_i+jW_i\) are pairwise nonproportional, and the norm polynomials for \(t,W\) are nonzero in disjoint sets of variables. Thus the coprime-polynomial argument in Theorem~\ref{theorem:full-support-in-primitive-systems} applies on the plane. At every prime use the local choice
\[
              t=\zeta^h\sum_{i=1}^{d-1}\zeta^i
                =\zeta^h\frac{1+\zeta}{1-\zeta},\qquad W=0.
\]
This is a unit because \(1+\zeta\) and \(1-\zeta\) generate the same prime ideal. All remaining coordinates of \(t\) are \(\pm1\), so none vanishes modulo the prime. The exclusions \(W=0\) and \(t_i+jW_i\in\{0,\pm1\}\) for \(i\ne h\) cost only lower-order terms in the global count. Each plane has a positive relative density, the same by rotation, and their pairwise intersections have lower dimension. The count at \(r=1\) is therefore asymptotic to \(c_{n,K}(2B+1)^{2d-2}\), where \(c_{n,K}\) is \(d\) times this density.

\lead{The other powers}
For \(d=2\), a regular row at odd \(r\ge d\) has one nonzero coordinate. The common-direction criterion applies, and the linear case already has just one surviving column. This proves the assertions at \(d=2\).

Let \(d\ge4\). Proposition~\ref{proposition:bounded-nonlinear-powers} handles the odd powers \(3\le r<d\). For the remaining odd powers take three regular rows. There are finitely many choices of their indices and of one missing coordinate in each. Lemma~\ref{lemma:simultaneous-missing} gives \(O_{n,K}(B^{2d-2-1/(2d)})\) possibilities. Together with the bound for even exponents this proves (2).
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[Collisions in the ambient box]\label{corollary:collisions-in-the-ambient-box}
For fixed \(n>1\) and \(K\) with \(|K|\ge2\), at most \(O_{n,K}(B^{2d-2})\) pairs in the full box of size \((2B+1)^{2d}\) admit a collision for some admissible algebraic initial chain under \(\al\). Under (SC) this also holds under \(\un\).
\end{corollary}
\begin{proof}
For \(\ell=3\) there are no algebraic collisions by Corollary~\ref{corollary:path-classes-and-short-intervals}. For \(\ell\ge4\) count all admissible inputs by Theorem~\ref{theorem:a-bound-simultaneous-in-the-exponent}. Use Theorem~\ref{theorem:reduction-to-algebraic-evaluations} for \(\un\).
\end{proof}

For \(\ell\ge4\) the ambient bound alone allows a positive proportion of collisions among admissible pairs. Section~\ref{sec:cyclotomic-density} treats this relative density.

\Needspace{7\baselineskip}
\subsection{Private primes in the full box}

\begin{theorem}[Private prime ideals]\label{theorem:private-prime-ideals}
For fixed \(n\) and finite \(J\), the pairs \((t,W)\) for which every visited position has a private prime ideal have density one, also relatively in each positive-density subfamily.
\end{theorem}
\begin{proof}
Discard the pairs with a zero row, a set of density zero. For a fixed \(s\), take primes \(p>\max J-\min J\) congruent to \(1\bmod 2^n\). Mapping \(\zeta\) to an element of order \(2^n\) in \(\F_p^\times\) gives a prime kernel. In the residue field the conditions \(t+sW=0,\ W\ne0\) have probability \((p-1)/p^2\) and give a private prime. For any finite list of such primes these tests are independent in the limit by the Chinese remainder theorem. Their failure probabilities have product tending to zero by divergence of the prime reciprocal sum in this progression \cite{Davenport,Sutherland}. Take the finite union over \(s\).
\end{proof}

\section{Common divisors and multiplicative relations}\label{sec:common-divisors-and-multiplicative-relations}
The multiplicative dependence of translates of algebraic numbers is studied in \cite{DS}. Here the translates \(t/W+j\) share a denominator, and the coefficient test concerns the integral terms \(t+jW\). Primitivity gives \(g_{\mathfrak p}=\min\{v_{\mathfrak p}(t),v_{\mathfrak p}(W)\}=0\) at every prime ideal \(\mathfrak p\). Subtracting the common valuation therefore leaves \(v_{\mathfrak p}(w_j)\) unchanged. Set
\[
 \Delta_J=\prod_{\substack{i<j\\i,j\in J}}(j-i).
\]
Let \(\Sigma\) consist of all archimedean places of \(E\) and the prime ideals dividing \(\Delta_J\). A \(\Sigma\)-unit is a nonzero number with zero valuation at every place outside \(\Sigma\).

\Needspace{4.5\baselineskip}
\begin{lemma}[Restriction on common prime ideals]\label{lemma:restriction-on-common-prime-ideals}
A prime ideal \(\mathfrak p\notin\Sigma\) divides at most one term \(w_j\). If it divides a term, it is private to that position.
\end{lemma}
\begin{proof}
If \(\mathfrak p\) divides both \(w_i\) and \(w_j\), it divides \((j-i)W\). For \(i\ne j\) and \(\mathfrak p\notin\Sigma\), \(j-i\) is invertible in the residue field, so \(\mathfrak p\) divides both \(W\) and \(t\), contradicting primitivity.
\end{proof}

Call \(j\) exceptional if \(w_j\) is a \(\Sigma\)-unit. Under primitivity,
\(v_{\mathfrak p}(w_j)=v_{\mathfrak p}(t/W+j)-\min\{v_{\mathfrak p}(t/W),0\}\),
so this property depends only on \(t/W\).

\Needspace{4.5\baselineskip}
\begin{theorem}[Finiteness of exceptional ratios]\label{theorem:finiteness-of-exceptional-ratios}
For fixed \(E,J\), there is a finite set \(\mathcal B_{E,J}\subset E\) such that at most two positions are exceptional whenever \(t/W\notin\mathcal B_{E,J}\).
\end{theorem}
\begin{proof}
Three distinct exceptional positions \(a,b,c\) give
\[
 \frac{(b-c)w_a}{(b-a)w_c}+\frac{(c-a)w_b}{(b-a)w_c}=1.
\]
Both summands are \(\Sigma\)-units, so there are finitely many solutions~\cite{EG,ESS}. The first summand determines \(w_a/w_c\), hence \(t/W\), since \(x\mapsto(x+a)/(x+c)\) is injective away from its pole. Take the finite union over all triples of positions.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{theorem}[Rank of the relation lattice]\label{theorem:rank-of-the-relation-lattice}
In the power case suppose \(t/W\notin\mathcal B_{E,J}\). On the termwise relation lattice
\[
 \Lambda=\left\{\beta\in\Z^J:\prod_{j\in J}w_j^{\beta_j}\in\mu_\infty\right\}
\]
the map \(\beta\mapsto\sum_j \beta_j\) is injective. Thus \(\operatorname{rank}\Lambda\le1\). The relation lattice of the path products \(X_s\) modulo roots of unity also has rank at most one, and every nonzero relation \(b\) in it satisfies
\[
 \sum_{s\in K}|J_s|b_s\ne0.
\]
\end{theorem}
\begin{proof}
Suppose \(\beta\in\Lambda\) and \(\sum_j \beta_j=0\). For every prime ideal \(\mathfrak p\),
\[
 \sum_j \beta_jv_{\mathfrak p}(w_j)=0.
\]
For a nonexceptional position \(j\), a prime ideal outside \(\Sigma\) divides \(w_j\). By Lemma~\ref{lemma:restriction-on-common-prime-ideals} only the corresponding term can contribute to the sum, so \(\beta_j=0\).

By Theorem~\ref{theorem:finiteness-of-exceptional-ratios}, at most two positions can have nonzero exponents. A nontrivial relation of sum zero would have two opposite exponents of equal magnitude. A positive power of \(w_a/w_b\) would then be a root of unity, hence the ratio itself would be a root of unity. Multiplication by a root of unity in \(E\) acts on the basis by a signed permutation. Thus the rows of \(w_a^r,w_b^r\) would repeat a nonzero absolute coefficient, contrary to the coefficient condition. This proves injectivity.

Expanding the path products takes a path relation \(b\) to a termwise relation via
\begin{equation}
 \beta_j=m\sum_{s:\,j\in J_s} b_s,\qquad
 \sum_{j\in J}\beta_j=m\sum_{s\in K}|J_s|b_s.
 \label{eq:row-exponents}
\end{equation}
On each side of the origin order the endpoints by increasing distance and retain only the endpoint rows. The two diagonal blocks are triangular with diagonal entries \(m\ne0\), and the other blocks vanish. The map is injective, and the second identity proves the remaining claims.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[Eliminating relations by valuations]\label{corollary:eliminating-relations-by-valuations}
Under the hypotheses of Theorem~\ref{theorem:rank-of-the-relation-lattice}, let \(T\) denote the set of exceptional positions. If some prime ideal \(\mathfrak p\) and positive integer \(c\) satisfy \(v_{\mathfrak p}(w_j)=c\) for all \(j\in T\), then \(\Lambda=\{0\}\). Consequently, algebraic multiplicative separation holds.
\end{corollary}
\begin{proof}
The argument using valuations outside \(\Sigma\) in the proof of Theorem~\ref{theorem:rank-of-the-relation-lattice} does not require the exponent sum to vanish. Thus for any \(\beta\in\Lambda\), we have \(\beta_j=0\) for \(j\notin T\). Now
\[
 0=\sum_j \beta_jv_{\mathfrak p}(w_j)
   =c\sum_{j\in T}\beta_j=c\sum_{j\in J}\beta_j.
\]
Since \(c>0\), the exponent sum vanishes. Apply injectivity in Theorem~\ref{theorem:rank-of-the-relation-lattice} and Corollary~\ref{corollary:independence-of-path-products}.
\end{proof}

Theorem~\ref{theorem:finiteness-of-exceptional-ratios} gives finiteness of ratios. Several data sets can have the same ratio, and Theorem~\ref{theorem:rank-of-the-relation-lattice} alone does not exclude relations with nonzero exponent sum.

\lead{Tower case}
For an algebraic initial tower chain and \(|K|\ge2\), the \(w_j\) already have independent classes by Proposition~\ref{proposition:common-direction-in-the-tower-case}. The relation lattice is therefore zero. The triangular map for the paths has rows \(\alpha_j\sum_{s:\,j\in J_s} b_s\). Formula \eqref{eq:row-exponents} with the common \(m\) is specific to powers.

\section{Rigidity of coefficient supports}\label{sec:rigidity-of-coefficient-supports}
Through Corollary~\ref{corollary:minimal-admissible-exponents} we work in the power case with \(|K|\ge2\). Thus \(\ell\ge3\) and \(r=|m|\). Multiplication by a root of unity in $E$ permutes the basis up to signs, preserving the coefficient test. When evaluating expressions, we retain all phase factors in the path products.

Recall that a common direction has \(t=a\omega,\ W=b\omega\) for \(a,b\in\Z\) and \(\omega\in\langle\zeta\rangle\). A row $y_j=w_j^r$ is \emph{regular} if all its nonzero coefficients are odd. By coprimality at most one row is irregular, i.e., has a nonzero even coefficient. The unique prime ideal above $2$ is $\mathfrak d=(1-\zeta)$, with $R/\mathfrak d=\mathbb F_2$. Also
\[
 R/2R\simeq\mathbb F_2[X]/((X+1)^d).
\]
The $(X+1)$-adic order of a nonzero element is the largest $k$ for which $(X+1)^k$ divides it. This order is less than $d$.

\Needspace{4.5\baselineskip}
\begin{theorem}[Sufficient conditions for a common direction]\label{theorem:sufficient-conditions-for-a-common-direction}
The progression has a common direction if any of the following holds.
\begin{enumerate}
\item $r$ is even.
\item $r=1$ and $y_s$ is a monomial for some $s\in J$.
\item $r>1$ is odd and, for some $s\in J$ and $\epsilon\in\{1,-1\}$, $y_s$ is a monomial and $s+\epsilon,s+2\epsilon\in J$.
\end{enumerate}
If $\ell\ge4$, the position requirement in (3) holds for every $s\in J$.
\end{theorem}
\begin{proof}
\emph{Even exponents.} We first prove by induction on $n$ that if $0\ne w\in R$ and $w^r$ is regular, then $w$ is an odd integer times a root of unity. This is clear for $n=1$. For $n\ge2$, $w^r\bmod 2R$ is a square, so the coefficients at odd indices are even. Regularity forces them to vanish. Thus $w^r\in R_{n-1}$. For $n=2$, $w^r$ is an odd integer. In the two-coordinate case of Lemma~\ref{lemma:radicals-of-rational-numbers-in-the-cyclotomic-field}, $q$ is integral and $|w^r|=(2q^2)^{r/2}$ is even, leaving only the one-coordinate case.

For $n\ge3$, let $\sigma(\zeta)=-\zeta$. Since $\sigma(w^r)=w^r$, we have $\sigma(w)/w=\zeta^h$. Applying $\sigma$ twice gives $\zeta^{(d+2)h}=1$. As $\gcd(d+2,2d)=2$, the ratio is $\pm1$. Thus $w$ or $w/\zeta$ lies in $R_{n-1}$. Its $r$th power has the same nonzero absolute coefficients, so induction applies.

Among three consecutive terms, at least two have regular $r$th powers. If both outer rows are regular, the two outer terms are odd integers times roots of unity. Their sum is twice the middle term, so they agree modulo $2R$. They therefore lie in the same basis direction, as does the middle term.

Otherwise, write the adjacent terms with regular rows as $x=a\zeta^i$ and $y=b\zeta^j$, ordered so that the third term is $z=2x-y$. We have $|a|>1$ and
\[
 z^r\equiv(-y)^r\pmod{|a|R}.
\]
Outside the position occupied by $y^r$, every coefficient of $z^r$ is divisible by $|a|$. A nonzero such coefficient would violate coprimality with the coefficient of $x^r$. Thus $z^r$ is a monomial, so $z\in\mathcal R$. If $i$ and $j$ represent distinct positions, the two nonzero coordinates of $z$ have absolute values $2|a|$ and $|b|$, which differ since $b$ is odd. This contradicts Lemma~\ref{lemma:radicals-of-rational-numbers-in-the-cyclotomic-field}. Two adjacent terms in the same direction determine the direction of the entire progression.

\lead{Exponent one}
If a column vanishes at $s$, its entries have the form $(j-s)c$. An adjacent entry rules out $|c|=1$. If $|c|>1$, at least two indices other than $s$ give nonzero coefficients divisible by $|c|$, a contradiction. Thus a column vanishing anywhere vanishes everywhere. If one row is a monomial, all rows occupy the same single column.

\lead{Odd exponents greater than one}
If $w_s^r$ is a monomial, then $w_s\in\mathcal R$. The two-coordinate forms of Lemma~\ref{lemma:radicals-of-rational-numbers-in-the-cyclotomic-field} still have two coordinates after an odd power. Hence $w_s$ itself is a monomial. Rotate the three terms together to write them as $a,a+B,a+2B$, where $a\in\Z$ and $|a|>1$. If $a$ were even, both outer rows would have nonzero even coefficients. Thus $a$ is odd. Set $U=(a+B)^r$ and $V=(a+2B)^r$. Then
\[
 V\equiv1\pmod{2R},\qquad V\equiv2^rU\pmod{|a|R}.
\]
All nonzero coordinates of these two rows are coprime to $|a|$. The second congruence gives equal supports. By the first, $V$ has a constant term and at most one other term. If the latter occurs at $h$, its coefficient is even, so both nonzero coefficients of $U$ must be odd. Thus
\[
 U\bmod 2R=1+X^h,\qquad
 \operatorname{ord}_{X+1}(1+X^h)=2^{v_2(h)}<d.
\]
The equality follows because $1$ is a simple root when the exponent is the odd part of $h$. Yet the order of a nonzero $r$th power is divisible by $r$, impossible for odd $r>1$.

Thus $U\in\Z$. For every $\sigma\in\operatorname{Gal}(E/\Q)$, the ratio $\sigma(a+B)/(a+B)$ is an $r$th root of unity in $E$. Since $r$ is odd, this ratio equals $1$. Hence $a+B\in\Q\cap R=\Z$, proving that the original progression has a common direction.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[Private prime ideals in a common direction]\label{corollary:private-prime-ideals-in-a-common-direction}
Under the hypotheses of Theorem~\ref{theorem:sufficient-conditions-for-a-common-direction}, algebraic multiplicative separation holds.
\end{corollary}
\begin{proof}
The unique nonzero coefficient in each row has absolute value $|a+jb|^r$. Thus the integers $|a+jb|$ exceed $1$ and are pairwise coprime. A prime ideal above any prime factor of $a+sb$ divides only $w_s$. Apply Theorem~\ref{theorem:private-prime-ideals-and-multiplicative-separation}.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{theorem}[Transfer along divisibility]\label{theorem:transfer-along-divisibility}
Fix $n,t,W,K$ with $|K|\ge2$. Define the set of admissible exponents by
\[
 \mathcal D=\{m\in\Z\setminus\{0\}:(n,P_m,t,W,K)\text{ is a primitive admissible system}\}.
\]
Write $V^\circ_{\star,m}(S)$ for the values under the basic rule at exponent $m$. If $L,m\in\mathcal D$ and $L\mid m$, then for every nonempty $S\subseteq K$,
\[
 V^\circ_{\star,m}(S)\subseteq V^\circ_{\star,L}(S).
\]
Consequently, separation at $L$ implies separation at every admissible multiple of $L$.
\end{theorem}
\begin{proof}
Write $m=kL$. At each leaf,
\[
 X_s(m)=\prod_{j\in J_s}w_j^{kL}
 =\left(\prod_{j\in J_s}w_j^L\right)^k=X_s(L)^k.
\]
To transfer a computation at $m$ to one at $L$, prepend $P_k$ to the chain at every leaf. The path products are nonzero, so negative $k$ is allowed. All subsequent operations receive the same inputs as before. This preserves the endpoint support, the binary operation and the final value.
\end{proof}

The transfer assumes that both exponents are admissible. To reduce the number of exponents to check, we must also determine how admissibility varies with the exponent.

\Needspace{4.5\baselineskip}
\begin{corollary}[Minimal admissible exponents]\label{corollary:minimal-admissible-exponents}
Let $\mathcal D_{\min}$ consist of the positive elements of $\mathcal D$ that are minimal under divisibility. Then
\[
 \mathcal D_{\min}\subseteq2\Z+1.
\]
Separation throughout $\mathcal D$ is equivalent to separation throughout $\mathcal D_{\min}$. If $1\in\mathcal D$, it suffices to check exponent $1$. In particular, odd exponents suffice for the power case of the universal statement.
\end{corollary}
\begin{proof}
Fix $m\in\mathcal D$. By Lemma~\ref{lemma:nonunits-and-the-coefficient-test} every $w_j$ is a nonunit. Thus the test rows for both $m$ and $-m$ are $w_j^{|m|}$. Inversion preserves distinctness, so $\mathcal D=-\mathcal D$. Primitivity is independent of the exponent.

If any even exponent is admissible, Theorem~\ref{theorem:sufficient-conditions-for-a-common-direction} gives $w_j=(a+jb)\omega$. The integers $|a+jb|$ exceed $1$ and are pairwise coprime. Thus every nonzero integer exponent is admissible and $\mathcal D_{\min}=\{1\}$. If no even exponent is admissible, all admissible exponents are odd.

For each $m\in\mathcal D$, the positive admissible divisors of $|m|$ form a finite set containing $|m|$. A minimal element $L$ of this set under divisibility belongs to $\mathcal D_{\min}$. Theorem~\ref{theorem:transfer-along-divisibility} gives the conclusion. If $|K|=1$, there are no two disjoint nonempty supports to compare.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{proposition}[Common terminal powers]\label{proposition:common-terminal-powers}
In either initial case, for any two admissible initial chains \(\pre\) and \(P_b\circ\pre\) on the same rows, \(b\ne0\), all values obtainable with the second chain are obtainable with the first, on the same support. Separation with the first therefore implies separation with the second.
\end{proposition}
\begin{proof}
Each new path input is \(X_s^b\). Prepend \(P_b\) to its node chain. Section~\ref{sec:nodebounds} treats the converse and the different question of changing an operation before a tower.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Row independence on short intervals}

\begin{proposition}[Short intervals]\label{proposition:short-intervals}
In any admissible system with \(|K|\ge2\) the row classes \([w_j]\), and hence the path classes \([X_s]\), are independent over \(\Q\) for \(\ell\le5\). With an algebraic initial chain the same holds for \(\ell\le7\). In these ranges multiplicative separation holds under \(\rr\).
\end{proposition}
\begin{proof}
By Corollary~\ref{corollary:path-classes-and-short-intervals} we may take \(n\ge2\) and \(\ell\ge4\). Row independence implies path independence by triangularity and the nonzero row multipliers of Lemma~\ref{lemma:nonunits-and-the-coefficient-test}. In a relation modulo torsion, each prime ideal of a participating row divides another participating row and hence an index difference. Only \(2,3,5\) can occur. Call a row regular if all its nonzero test coefficients are odd. At most one row is irregular.

\lead{A restriction at odd primes}
Suppose a regular participating row has test value \(y\) that is a unit at \(\mathfrak d=(1-\zeta)\) and has at least two nonzero coordinates. We claim it must involve both \(3\) and \(5\). Otherwise its prime divisors lie over just one odd prime \(p\), by Lemma~\ref{lemma:nonunits-and-the-coefficient-test}. They cannot include all primes over \(p\), since then \(p\mid y\) would divide every coefficient. At \(n=2\) this already excludes \(3\), which is inert. For \(n\ge3\) the primes above \(3\) and \(5\) are generated respectively by
\[
 1\pm\sqrt{-2},\qquad 2\pm i .
\]
Indeed both residue degrees are \(d/2\), since \(v_2(p^2-1)=3\) and each further squaring raises that valuation by one. Each displayed element has absolute norm \(p^{d/2}\) and divides \(p\). The assertion for \(5\) also holds at \(n=2\).

Thus \(y=\pi^a\varepsilon\) with \(a>0\) and \(\varepsilon\) a unit. The quotient \(\varepsilon/\bar\varepsilon\) is a root of unity congruent to \(1\bmod\mathfrak d^2\), since \(\zeta-\bar\zeta\in\mathfrak d^2\). An odd power of \(\zeta\) differs from \(1\) by a generator of \(\mathfrak d\). Thus the quotient is an even power of \(\zeta\), so rotate to write \(y=\pi^a u\) with \(u\) a real unit. The constant coefficient \(C\) of \(u\) is odd, as all other terms cancel in pairs modulo \(\mathfrak d\). Over \(5\), write \(\pi^a=U+Vi\). Both integers are nonzero since \(\pi,\bar\pi\) generate distinct ideals, and one is even. The coordinates of \(y\) in directions \(1,i\) are \(CU,CV\), contradicting regularity. Over \(3\), write \(\pi^a=U+V\sqrt{-2}\), with \(V\ne0\). The projection of \(u\) onto the four positions divisible by \(d/4\) has the form \(C+D\sqrt2\). The coefficient of \(i\) in the product is \(2VD\), so \(D=0\). Now the two positions of \(CV\sqrt{-2}\) have equal nonzero absolute coefficients, again impossible.

\lead{At most five rows}
Some prime over \(3\) must occur by Proposition~\ref{proposition:independence-of-rows}. Rows involving \(3\) come in disjoint pairs at distance three. If a test value in a pair were a monomial, all prime ideals above \(3\) would divide it and hence its unique partner by the valuation equations. Then both test rows would have coefficients divisible by \(3\), contradicting coprimality. Any other participating row has only the prime over \(2\), so conjugation invariance forces a monomial with even coefficient. If \(W\in\mathfrak d\), all rows are units there and a regular member of a pair contradicts the claim. Otherwise every pair has one unit there, which must be the unique irregular row. Only one pair can occur, with no other participating rows. Its valuations at \(\mathfrak d\) are zero and positive, which precludes a relation.

\lead{Six or seven rows with an algebraic initial chain}
Proposition~\ref{proposition:common-direction-in-the-tower-case} handles the tower case. Consider an ordinary power.
In a common direction the row classes are independent by pairwise coprimality. Otherwise Theorem~\ref{theorem:sufficient-conditions-for-a-common-direction} rules out monomials. All rows are units at \(\mathfrak d\). Indeed the two tables of nonzero positions modulo \(2\) and modulo \(3\) differ in at most two places. The first has period two and the second period three, so among three disjoint pairs at distance three at least one has no discrepancy. Both parities thus have identical supports modulo \(2\), and primitivity forces both to be units at \(\mathfrak d\).

Every regular participating row therefore involves both primes. Shift the indices into \(0,\ldots,6\). Rows in the relation involving \(5\) form one or both pairs \(\{0,5\},\{1,6\}\). If only one pair occurs, each regular member needs a partner congruent modulo \(3\) outside the pair. A partner outside the pair must be irregular, since it cannot involve \(5\). If both members are regular they need distinct irregular partners, and if one is irregular the other still needs a second irregular row. If both pairs occur, each of the disjoint sets \(\{1,4\},\{5,2\}\) must contain an irregular row, since a regular \(1\) or \(5\) needs its respective partner, which cannot involve \(5\). This too is impossible. Theorem~\ref{theorem:criterion-for-a-multiplicative-collision} gives the separation assertion.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Exact transfer at the integer level}

\begin{proposition}[Real outputs from an integer power]\label{proposition:real-integer-power}
Let \(b,m\) be integers with \(|b|>1,\ m\ne0\). Put \(a=b^m\), \(\mathcal L_b=\Z[1/|b|]\) and \(d_a=1\) for \(a>0\), \(d_a=2\) for \(a<0\).
The positive real outputs of a single chain under \(\al\) on \(a\) are exactly
\[
                 \{\,|b|^{d_a m q}:q\in \mathcal L_b\setminus\{0\}\,\}.
\]
The negative real outputs are the odd integer powers of \(a\) if \(a<0\), and there are none if \(a>0\).
\end{proposition}
\begin{proof}
For a nonzero real output every height is positive. Delete identity tetrations and group each remaining tower with the ordinary powers following it up to the next tower. Keep any initial powers together. Every tower base is rational by Lemma~\ref{lemma:forms-of-algebraic-tetration}, so all block boundaries are real. At a negative base \(x\), a tower block gives \(\exp(kv\Log x)\), where \(k\) is the product of the following exponents and \(v\) is the rational level preceding the tower output. Reality forces \(kv\in\Z\). It is odd for a negative result and even for a positive one. The same parity rule holds for an initial block of powers at a negative input. A positive input stays positive.

For every prime \(p\nmid b\), the \(p\)-adic valuation of each intermediate value is zero by Lemma~\ref{lemma:action-of-a-chain}, applied also to tower levels. Thus every rational level used as a multiplier belongs to \(\mathcal L_b\). This proves the necessity of both descriptions, since a change from a negative to a positive block boundary contributes an even integer factor.

Ordinary powers give all the stated negative outputs. For \(r=d_a m q\) put \(M=d_a|m|\,|b|^N\). For large integers \(N\), \(r|b|^M/M\) is integral, since it equals \(\operatorname{sgn}(m)q|b|^{M-N}\). Use the chain
\[
 b^m\xrightarrow{P_{-M/m}}|b|^{-M}
    \xrightarrow{T(2)} (|b|^{-M})^{|b|^{-M}}
    \xrightarrow{P_{-r|b|^M/M}} |b|^r ,
\]
where \(T(2)\) denotes the map \(x\mapsto T_x(2)\).
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[Exact transfer at the integer level]\label{corollary:exact-integer-transfer}
Fix \(n=1\), an admissible power progression, a binary operation \(\star\) and \(\varnothing\ne S\subseteq K\). Write \(V^{\al}_{\star,m}(U)\) for the value set on \(U\) at exponent \(m\) under \(\al\). For nonzero integers \(m,m'\), the inclusions
\[
  V^{\al}_{\star,m'}(U)\subseteq V^{\al}_{\star,m}(U)
  \qquad(\varnothing\ne U\subseteq S)
\]
hold if and only if for each \(s\in S\),
\[
 \frac{m'}{m}\in
   \begin{cases}
    \Z[1/|B_s|]& B_s^{m'}>0,\\
    \Z& B_s^{m'}<0 .
   \end{cases}
\]
The criterion is sufficient under \(\un\) as well, and necessary there under (SC).
\end{corollary}
\begin{proof}
All nonzero exponents are admissible since the \(|w_j|>1\) are pairwise coprime. Testing singleton supports with \(P_1\) requires a chain sending \(B_s^m\) to \(B_s^{m'}\). The preceding proposition gives exactly the displayed criterion. Indeed if \(B_s^m<0<B_s^{m'}\), then \(m\) is odd and \(m'\) is even, so the extra factor two is automatic. Conversely prepend these chains at the leaves of any expression. For the necessity under \(\un\) use Lemma~\ref{lemma:no-return-in-a-unary-chain} at each singleton.
\end{proof}

Thus for even \(m\) the value sets at \(m\) and \(cm\) coincide under both rules whenever \(c\) is a nonzero integer supported on the primes of \(t\), since \(t\) occurs in every path.

\section{Simultaneous constraints on sums of radicals}\label{sec:simultaneous-constraints-on-sums-of-radicals}
The following statements apply to both initial cases. For \(u=\xi\prod_p p^{a_p}\in\mathcal R\), set \(\nu_p(u)=a_p\). If an algebraic chain sends \(u\) to \(v\ne0\), Lemma~\ref{lemma:action-of-a-chain} and Lemma~\ref{lemma:stability-under-chains} give a common multiplier \(\lambda\in\Q^\times\) such that
\[
 \nu_p(v)=\lambda\nu_p(u)\qquad\text{for every prime }p.
\]
For a given evaluation take \(\lambda\) to be the product of its step multipliers. It is unique when \(u\) is not a root of unity. For fixed \(u\), the formula does not guarantee that a chain realizes any prescribed nonzero rational multiplier.

\Needspace{4.5\baselineskip}
\begin{theorem}[A sum of two terms and the maximal abelian extension]\label{theorem:a-sum-of-two-terms-and-the-maximal-abelian-extension}
Suppose \(u,v\in\Qa^\times\) each have a positive integer power in \(F=\Q^{\mathrm{ab}}\), and \(u+v\ne0\). Then
\[
 (u+v)^k\in F\text{ for some integer }k\ge1
 \quad\Longleftrightarrow\quad u/v\in F.
\]
For \(u,v\in\mathcal R\), this is equivalent to \(2(\nu_p(u)-\nu_p(v))\in\Z\) at every prime \(p\).
\end{theorem}
\begin{proof}
For \(\sigma\in\operatorname{Gal}(\Qa/F)\), write \(\sigma u=\xi u,\ \sigma v=\eta v\) for roots of unity \(\xi,\eta\in F\). If some positive power of the sum is in \(F\), there is also a root of unity \(\omega\) with \(\sigma(u+v)=\omega(u+v)\). Thus
\[
 (\xi-\omega)u=(\omega-\eta)v.
\]
If \(u/v\notin F\), both coefficients vanish. Then every \(\sigma\) fixes \(u/v\), a contradiction. Conversely, if \(u/v\in F\), raise \(u+v=v(1+u/v)\) to a power that sends \(v\) into \(F\). The last assertion follows from Theorem~\ref{theorem:radicals-of-rational-numbers-and-their-classes}.
\end{proof}

If this condition fails, \(u+v\notin\mathcal R\). By Lemma~\ref{lemma:stability-under-chains}, no subsequent algebraic chain can produce a nonzero value in \(F\), since it acts as a nonzero integer power on this input.

\Needspace{4.5\baselineskip}
\begin{lemma}[Odd rational radicals]\label{lemma:odd-rational-radicals}
Suppose \(x+y=1\) and each of \(x,y\) has a positive integer power in \(\Q^\times\) of \(2\)-adic valuation zero. Then at least one of \(x,y,x/y\) is a root of unity.
\end{lemma}
\begin{proof}
All conjugates of \(x\) have the same distances to \(0\) and \(1\), so there are at most two. In the real case both terms would be rational \(2\)-adic units, impossible. Otherwise \(A=|x|^2\) and \(B=|y|^2\) are rational \(2\)-adic units. The triangle with sides \(1,|x|,|y|\) has angles in \(\pi\Q\), since both phases are roots of unity. For each angle \(\theta\), the cosine law makes \(4\cos^2\theta\) a rational \(2\)-adic unit. It is also the algebraic integer \(2+e^{2i\theta}+e^{-2i\theta}\), hence \(1\) or \(3\). The three angles must include a repeated one, since the only possibilities in degrees are \(30,60,120,150\). Thus two sides are equal. The corresponding quotient has modulus one and some positive integer power in \(\Q^\times\), so it is torsion.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{theorem}[Positive real radicals and rationality of a power of their sum]\label{theorem:positive-real-radicals-and-rationality-of-a-power-of-their-sum}
Let \(l\ge1\), let \(u_1,\ldots,u_l\in\mathcal R\) be positive real numbers, and put \(S=\sum_i u_i\). The following are equivalent.
\begin{enumerate}
\item \(S^k\in\Q\) for some positive integer \(k\).
\item All ratios \(u_i/u_j\) are rational.
\item For each prime \(p\), all \(\nu_p(u_i)\) are congruent modulo \(\Z\).
\end{enumerate}

In particular, if an algebraic chain with multiplier \(\lambda_i\) takes a positive rational input \(A_i\) to a positive \(u_i\) for each \(i\), it suffices to compare the classes of \(\lambda_i v_p(A_i)\) modulo \(\Z\) at each \(p\).
\end{theorem}
\begin{proof}
Every \(\Q\)-automorphism of \(\Qa\) sends each \(u_i\) to \(\xi_i u_i\) for some root of unity \(\xi_i\). If \(S^k\in\Q\), then
\[
 \left|\sum_i\xi_i u_i\right|=S=\sum_i|\xi_i u_i|.
\]
Equality in the triangle inequality and positivity of the \(u_i\) imply that all \(\xi_i\) coincide for that automorphism. Each ratio is therefore fixed by all automorphisms and is rational. Conversely, factor out \(u_1\) and take a power that makes \(u_1\) rational. The equivalence of (2) and (3) follows from positivity and unique prime factorization. For rational inputs the formula follows from Lemma~\ref{lemma:action-of-a-chain}.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[Propagation from one term to the whole sum]\label{corollary:propagation-from-one-term-to-the-whole-sum}
Under the rational-input hypotheses of Theorem~\ref{theorem:positive-real-radicals-and-rationality-of-a-power-of-their-sum}, suppose that \(S^k\in\Q\) for some positive integer \(k\). For each \(i\) for which the defining set is nonempty, put
\[
 D_i=\gcd\big\{|v_p(A_i)|:v_p(A_i)\ne0,\ v_p(A_j)=0
                  \text{ for some }j\ne i\big\}.
\]
The reduced denominator of \(\lambda_i\) divides \(D_i\). If any \(D_i=1\), then every \(u_j\) is rational.
\end{corollary}
\begin{proof}
At each such prime one term has residue class zero, so all terms do. Hence the reduced denominator of \(\lambda_i\) divides \(D_i\). If \(D_i=1\), then \(\lambda_i\) is an integer and positivity gives \(u_i\in\Q\). Theorem~\ref{theorem:positive-real-radicals-and-rationality-of-a-power-of-their-sum}\,(2) then gives \(u_j\in\Q\) for all \(j\).
\end{proof}

For a sum of complex radicals in \(\mathcal R\), group the terms by their classes \(h\) in the group \(G\) of Section~\ref{sec:galois-constraints-on-algebraic-addition}, and write \(U_h\) for each partial sum. If the total sum is nonzero, some positive power of it lies in \(F\) exactly when a single \(U_h\) is nonzero. Indeed, by Theorem~\ref{theorem:field-generated-by-a-power} the difference subgroup must be trivial. Conversely, each individual class has finite order. Since terms in the same class may cancel, count only the classes that survive.

\Needspace{4.5\baselineskip}
\begin{corollary}[Path products in a common direction]\label{corollary:path-products-in-a-common-direction}
Suppose \(w_j=(a+jb)\omega\) as in Section~\ref{sec:rigidity-of-coefficient-supports}, in either case of the initial chain. Use \(\alpha_j\) from Lemma~\ref{lemma:nonunits-and-the-coefficient-test}. For each \(s\) in a nonempty set \(I\subseteq K\), let an algebraic chain of multiplier \(\lambda_s\) take \(X_s\) to \(u_s>0\). Put
\(\gamma_j=\gcd_{p\mid(a+jb)}v_p(|a+jb|)\).
Some positive integer power of \(\sum_{s\in I}u_s\) is rational if and only if, for all \(j\in J\) and \(s,t'\in I\),
\[
 \alpha_j\gamma_j\big(\lambda_s\mathbf 1_{j\in J_s}
                   -\lambda_{t'}\mathbf 1_{j\in J_{t'}}\big)\in\Z.
\]
\end{corollary}
\begin{proof}
Each test row is a monomial with absolute coefficient \(|a+jb|^{|p_j|}\). Thus each prime divides at most one row magnitude. The exponent of such a prime in \(u_s\) is \(\alpha_j\lambda_s v_p(|a+jb|)\mathbf 1_{j\in J_s}\). Applying Bézout's identity to the congruences in Theorem~\ref{theorem:positive-real-radicals-and-rationality-of-a-power-of-their-sum}\,(3) gives the criterion.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{proposition}[Three surviving leaves]\label{proposition:three-surviving-leaves}
In a common direction with an algebraic initial chain, no collision under \(\rr\) uses at most three leaves in total. This includes the integer level and the algebraic tower case.
\end{proposition}
\begin{proof}
The path classes are independent by the prime argument of Proposition~\ref{proposition:common-direction-in-the-tower-case}. Thus two leaves cannot collide. With three leaves, \(\ell\ge4\), so all integer magnitudes in the progression are odd. Otherwise two rows would be even. A product collision is impossible, and an additive one would put the sum \(U+V\) of two leaf outputs on the rational line of a third path class.

Write \(x=-U/V,\ y=1+U/V\). Both are radicals of odd rational numbers, with \(x+y=1\). Lemma~\ref{lemma:odd-rational-radicals} shows that \(x,y\) or \(x/y\) is a root of unity. The first case makes the first two leaf classes dependent. In the other cases the sum has the class of one summand, contradicting independence from the third path.
\end{proof}

\section[Multiplicative relations and exponents]{Finiteness of multiplicative relations and exponents}\label{sec:finiteness-of-multiplicative-relations-and-exponents}

Return to the power case. Fix \(n\) and the visited interval \(J\) containing \(0\). Allow \(K\) to vary subject to \(|K|\ge2\) and \(\bigcup_{s\in K}J_s=J\). Put \(G=\operatorname{Gal}(E/\Q)\) and use \(\Lambda\) and \(\Sigma\) from Section~\ref{sec:common-divisors-and-multiplicative-relations}. In particular \(\Lambda\) records relations of the rows before powering, with exponents in \(\Z^J\).

\Needspace{4.5\baselineskip}
\begin{theorem}[Finiteness of exceptional data]\label{theorem:finiteness-of-exceptional-data}
For fixed $n,J$, only finitely many triples $(t,W,m)$ occur in primitive admissible systems with $\Lambda\ne\{0\}$. In particular, only finitely many triples can admit an algebraic multiplicative collision.
\end{theorem}
\begin{proof}
By Lemma~\ref{lemma:nonunits-and-the-coefficient-test} all $w_j$ are nonunits and the test rows are $w_j^r$. The absolute values of the nonzero coefficients across the entire table exceed $1$ and are pairwise coprime. A row is regular if all its nonzero coefficients are odd. At most one row is irregular. The unique prime ideal above $2$ is $\mathfrak d=(1-\zeta)$.

\lead{Indices in a relation}
Take $0\ne\beta\in\Lambda$ and set $I=\{j:\beta_j\ne0\}$. For every $i\in I$, each prime ideal dividing $w_i$ must divide some other term in the relation. Otherwise, taking that valuation of the relation would leave just one nonzero summand. If $\mathfrak p$ divides $w_i,w_j$, primitivity gives $\mathfrak p\nmid W$. Since $\mathfrak p\mid(j-i)W$, we get $\mathfrak p\mid(j-i)$. Hence all participating terms are $\Sigma$-units and $|I|\ge2$.

By Proposition~\ref{proposition:short-intervals}, \(\ell\ge8\). A common direction has independent rows by pairwise coprimality. Thus Theorem~\ref{theorem:sufficient-conditions-for-a-common-direction} forces \(r\) to be odd and excludes all monomial rows.

\lead{Positions of odd coefficients}
Compare the two tables recording nonzero positions modulo \(2\) and modulo \(3\). At most two entries differ. Among three disjoint pairs of rows at distance three, at least one pair has no discrepancy. Its rows agree modulo \(3\) and hence have the same support modulo \(2\). By periodicity this support \(S\) is common to all rows modulo \(2\). Primitivity ensures that one row is a unit at \(\mathfrak d\), so \(|S|\) is odd and every term is a unit there. Since \(|I|\ge2\), choose a participating term \(x=w_i\) with a regular test row. Its support is exactly \(S\), of size at least three.

\lead{Traces at missing coordinates}
Put \(z=x^r\). Since \(d\) is a power of two and \(d\ge |S|\ge3\), it is even and at least four. Writing $z=\sum_h c_h\zeta^h$, we have at every missing position $h$,
\[
 0=dc_h=\operatorname{Tr}_{E/\Q}(\zeta^{-h}z)=\sum_{\sigma\in G}\sigma(\zeta^{-h}z).
\]
At each missing position partition this sum into inclusion-minimal vanishing subsums. Let $H$ be generated by all $\sigma^{-1}\tau$ for which $\sigma,\tau$ occur in the same subsum in any of these partitions. For $v\in E^H$, $\sigma(v)$ is constant on each subsum, so the support of $vz$ lies in $S$.

If $H\ne G$, the abelian $2$-group $G/H$ has a quotient of order $2$, so $E^H$ contains a quadratic subfield. The only possibilities are $\Q(i)$ and $\Q(\sqrt{\pm2})$, since $(\Z/2^n\Z)^\times\simeq C_2\times C_{2^{n-2}}$ has three subgroups of index $2$. Multiplication by $i$ would make $S$ invariant under translation by $d/2$ modulo $d$. For $\sqrt{\pm2}=\zeta^{d/4}\mp\zeta^{3d/4}$, the two contributions to a missing coordinate could cancel only if their absolute values agreed, forcing both to vanish. Thus the missing positions would be invariant under translation by $d/4$. Both cases force $|S|$ to be even. Hence $H=G$.

Divide each minimal vanishing subsum by one of its terms to obtain a nondegenerate unit equation. The set $\Sigma$ is Galois invariant and its unit group is finitely generated. Indeed, the map recording the finite valuations in $\Sigma$ has the ordinary unit group as kernel and image in a free abelian group of finite rank. Dirichlet's unit theorem and the ESS theorem now give finitely many ratios of summands. For two summands the ratio is $-1$. Applying $\sigma^{-1}$ and removing the root-of-unity factor gives finitely many possibilities for $\gamma(z)/z$ for each generator $\gamma$.

The identity $(\gamma\tau)(z)/z=(\gamma(z)/z)\gamma(\tau(z)/z)$ extends this conclusion to every $\gamma\in G$. As there are only finitely many partitions,
\[
 \frac{c_h}{z}=\frac1d\sum_{\sigma\in G}\sigma(\zeta^{-h})\frac{\sigma(z)}{z}
\]
also takes only finitely many values. The ratio of any two nonzero coordinates is already in lowest terms, so each integer coordinate has only finitely many possibilities. This proves finiteness for $z$. Since $2^r\le |N_{E/\Q}(z)|$, only finitely many $r$ and $x$ are possible as well.

\lead{At least three participating terms}
For distinct participating indices $a,b,c$, use the identity from Theorem~\ref{theorem:finiteness-of-exceptional-ratios},
\[
 \frac{(b-c)w_a}{(b-a)w_c}+\frac{(c-a)w_b}{(b-a)w_c}=1.
\]
Both summands are $\Sigma$-units, so the ESS theorem gives finitely many values for $w_a/w_c$. Since $w_a/w_c=(t/W+a)/(t/W+c)$, there are only finitely many possibilities for $t/W$. Once $x=w_i$ is fixed, $W=x/(t/W+i)$ determines $W$ and hence $t$.

\lead{Two participating terms}
Suppose $I=\{i,j\}$ and let $y=w_j$. If $y^r$ is regular, apply the preceding finiteness argument to each of $x,y$. We may therefore assume that $y^r$ is the unique irregular row. Comparing absolute norms shows that the two exponents in the relation have opposite signs. After dividing out their common factor we obtain
\[
 y^v=\varepsilon x^u,\qquad u,v>0,\qquad \gcd(u,v)=1,\qquad \varepsilon\in E\cap\mu_\infty .
\]
For a prime ideal $\mathfrak p$ dividing $x$, we have $v\mid v_{\mathfrak p}(x)$. Write $u=kv+b$ with $0\le b<v$. Then
\[
 y=\beta x^k,\qquad \beta^v=\varepsilon x^b,\qquad k\ge0.
\]
Thus all parameters in this representation except $k$ have finitely many choices.

\lead{A common coordinate}
The sets of odd coefficient positions of the two rows intersect. Choose a common position $h$. Since $r$ is odd, we can multiply every term by the same root of unity $\zeta^a$ with $ar\equiv-h\bmod 2d$ to move that position to the constant term of both rows. This only permutes and changes the signs of coefficients. In $y=\beta x^k$ the new factor is $\zeta^{a(1-k)}\beta$, so even before fixing $k$ there are only finitely many possible factors. Again denote the rotated terms by $x,y$ and the factor by $\beta$.

Let $L=\Q(x^r)$. If $\sigma\in G$ and $\sigma(x)/x$ is a root of unity, then $\sigma(x^r)$ is a root of unity times $x^r$. The constant coefficient is unchanged by $\sigma$ and its absolute value is unique. Hence this multiplier equals $1$. Moreover, if $\sigma$ fixes $x^r$, the distinct absolute values of the nonzero coefficients force it to fix every occupied basis element. Thus $L$ is generated by the roots of unity at the occupied positions. It is the cyclotomic field generated by any one of them of largest order.

For $\sigma\in\operatorname{Gal}(E/L)$, we have $(\sigma(x)/x)^r=1$. The roots of unity in $E$ form a $2$-group, so $\sigma(x)=x$. The relation shows that $\sigma(y)/y$ is also a root of unity. Since $y^r$ has nonzero constant term, the same argument gives $\sigma(y)=y$. Thus $x,y,\beta\in L$. The images of $x$ under two distinct embeddings of $L$ cannot have a root of unity as their ratio. Otherwise, extending the embeddings to $\sigma,\tau$ of $E$, we find that $\tau^{-1}\sigma$ fixes $x^r$, making them equal on $L$.

\lead{The remaining integer parameter}
Write $L=\Q(\xi)$ with $\xi$ the standard root of unity of the maximal order chosen above. Its degree $D=[L:\Q]$ is even since $x^r$ has at least three occupied positions. For $l\in J\setminus\{i,j\}$ set
\[
 w_l=Ax+By,\qquad A=\frac{j-l}{j-i},\qquad B=\frac{l-i}{j-i}.
\]
Both $A,B$ are nonzero rationals. The row $w_l^r$ is regular and a unit at $\mathfrak d$. Passing to the basis of $L$ merely removes inserted zeros, so its support still has odd size. Choose a missing position $h$ and expand $\operatorname{Tr}_{L/\Q}(\xi^{-h}w_l^r)=0$ to get
\[
 \sum_{\sigma\in\operatorname{Gal}(L/\Q)}\sum_{s=0}^r
 \binom rs \sigma\!\left(\xi^{-h}(Ax)^{r-s}(B\beta)^s\right)
 \big((\sigma x)^s\big)^k=0.
\]
The ratio of the base $x^r$ at $(\mathrm{id},r)$ to any other base is not a root of unity. For $s<r$ the absolute norms differ, and for $s=r$ we use the result on embeddings. Choose a minimal vanishing subsum containing this distinguished term and divide by that term. The vectors of $k$th powers of base ratios lie in a cyclic group. A two-term subsum determines $k$ directly. For each larger subsum the ESS theorem yields only finitely many solution vectors to the resulting nondegenerate equation. Each vector determines $k$ uniquely since the ratios have infinite order. There are finitely many choices of subsum and missing position, hence finitely many $y$.

Recover $W=(y-x)/(j-i)$ and $t=x-iW$, then undo the rotation. We have $m=\pm r$ and finitely many choices of $I,K$. Restricting the matrix in \eqref{eq:row-exponents} of Theorem~\ref{theorem:rank-of-the-relation-lattice} to the endpoint rows gives a block diagonal matrix with triangular blocks and diagonal entries $m\ne0$. Thus the map is injective for every $t/W$. Corollary~\ref{corollary:independence-of-path-products} proves the assertion on algebraic multiplication.
\end{proof}

\Needspace{7\baselineskip}
\subsection{An interval bound independent of the progression}

\begin{proposition}[Uniformity in the visited interval]\label{proposition:uniformity-in-the-visited-interval}
In the power case with \(d\ge2,\ |K|\ge2,\ r\ge d-1\), an admissible progression without a common direction satisfies
\[
                                  \ell<4d .
\]
Consequently for fixed \(n\) the exceptional triples of Theorem~\ref{theorem:finiteness-of-exceptional-data} with \(r\ge d-1\) form a finite set over \emph{all} visited intervals.
\end{proposition}
\begin{proof}
Suppose \(\ell\ge4d\). By Theorem~\ref{theorem:sufficient-conditions-for-a-common-direction} none of the powered rows is a monomial. The two tables in the proof of Theorem~\ref{theorem:finiteness-of-exceptional-data}, recording supports modulo \(2\) and \(3\), have at most two discrepancies. Three disjoint pairs of rows at distance three show that the two parity classes have the same support \(S\) modulo \(2\). If \(W\) were a unit at \(\mathfrak d=(1-\zeta)\), the cardinalities of these supports would have opposite parity. Thus \(W\in\mathfrak d\) and \(t\notin\mathfrak d\). Every row is a unit there and \(|S|\) is odd.

For \(h\notin S\) the \(h\)-th coefficient \(f_h(j)\) of \((t+jW)^r\) vanishes at all but at most one visited integer. We show that it is the zero polynomial. Use \(v(2)=1\) in the completion at \(\mathfrak d\). For either \(b=0,1\), put \(x=t+bW\) and write
\[
 d f_h(b+2Z)=\sum_{k=0}^r2^k\binom rk M_k Z^k,\qquad
 M_k=\sum_{\sigma\in G}\sigma(\zeta^{-h}x^r)\sigma(W/x)^k .
\]
The \(M_k\) satisfy the order-\(d\) recurrence with characteristic polynomial
\(\prod_\sigma (U-\sigma(W/x))\), integral at \(\mathfrak d\). If \(f_h\) is not the zero polynomial, a minimum valuation of all \(M_k\) is attained at some \(a<d\). This index is available since \(r\ge d-1\). For \(k\ge d\), \(k\le r\),
\[
 v_2\binom rk-v_2\binom ra\ge -v_2\binom ka\ge-\lfloor\log_2 k\rfloor,
\]
by counting nested subsets and using the factorial valuation formula. For \(k\ge2d\), \(k-\lfloor\log_2 k\rfloor>a\), so the last coefficient of minimum valuation has index at most \(2d-1\). Scale to minimum valuation zero and reduce. Removing each integral root by monic division reduces the degree of the nonzero reduction by one. Thus there are at most \(2d-1\) integer roots in each parity class. This contradicts the \(\ell-1\ge4d-1\) roots.

Set \(F=\Q(W/t)\). Expanding in \(j\), the coordinate space supported on \(S\) contains \(t^rF\), since \(1,W/t,\ldots,(W/t)^r\) span \(F\). For a regular row \(z=w_j^r\) this space therefore contains \(zF\), and \(z\) has exact support \(S\). If \(F\ne\Q\), the quadratic subfield argument in the proof of Theorem~\ref{theorem:finiteness-of-exceptional-data} forces \(|S|\) even. If \(F=\Q\), write \(t=a\theta,W=b\theta\) with coprime integers \(a,b\). Primitivity gives \(\theta R=R\). Each \(|a+jb|>1\) by Lemma~\ref{lemma:nonunits-and-the-coefficient-test}, so coprimality forces \(w_j^r\) to be a monomial. Both cases are impossible. In a common direction every visited row has a private prime ideal, giving independence of all the rows. Theorem~\ref{theorem:finiteness-of-exceptional-data} now applies to finitely many intervals.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[Relations at the first three levels]\label{corollary:low-level-relations}
In the power case with \(n\le3\) and \(|K|\ge2\), a nonzero row relation is possible only at \(n=3\) and \(r=1\). It must then use at least four rows, with \(\ell\ge18\). There is a nonempty set of primes \(p\equiv1\pmod8\), each in \((\ell/2,\ell)\) and dividing a difference of participating indices, whose product is \(A^2+B^2\) with \(A\ne0,\ 24\mid A\) and \(B\) odd.
\end{corollary}
\begin{proof}
The proof of Theorem~\ref{theorem:finiteness-of-exceptional-data} supplies a participating term whose test row is regular with odd support size at least three. This forces \(n=3\). Rotate its test row by a power of \(\zeta\) to write
\[
        z=a+b\zeta+c\zeta^2,\qquad a,b,c\text{ odd},\quad |a|\ne|c|.
\]
Every prime ideal dividing \(z\) also divides another participating term. Its rational prime \(p\) is odd and divides the index difference. Write \(\sigma_j(\zeta)=\zeta^j\). The ideal is fixed by \(\sigma_p\), since reduction of \(\sigma_p\) acts by the \(p\)-th power.

If \(p\equiv5\pmod8\), the ideal divides \(z-\sigma_5z=2b\zeta\), so \(p\mid b\). All rows have the same support modulo \(2\). The other test row, rotated the same way, therefore also has an odd coefficient at \(\zeta\). It is congruent to \(b\) modulo \(p\), contradicting coprimality.

If no \(p\equiv1\pmod8\) occurs, each prime ideal of \(z\) is fixed by \(\sigma_3\) or \(\sigma_7\). Since \(\sigma_5=\sigma_3\sigma_7\) and \(\sigma_7\) is conjugation, the Gaussian integer
\[
             u=z\sigma_5(z)=(a^2-c^2)+(2ac-b^2)i
\]
generates the same ideal as \(\bar u\) in \(R\). Thus \(u/\bar u\in\Z[i]^\times\), impossible since \(\Re u\) is nonzero and even while \(\Im u\) is odd. Consequently \(\ell>p\ge17\), so Proposition~\ref{proposition:uniformity-in-the-visited-interval} excludes \(r\ge3\). Even exponents give a common direction. Hence \(r=1\).

\lead{The number of participating rows}
All rows now have the same three occupied positions by the vanishing-column argument for exponent one. For every prime \(p\le\ell/2\), any nonconstant linear coefficient modulo \(p\) would vanish twice. Thus \(W\in pR\), and none of the three coefficients is divisible by \(p\). In particular all participating terms have the form above after the same rotation, with \(|a|,|b|,|c|>\ell/2\). Their norms satisfy
\[
              |N_{E/\Q}(z)|=|u|^2\ge(a^2-c^2)^2>\ell^2 .
\]

Join two participating rows when they share a prime ideal. Each edge has length a prime \(p>\ell/2\), by primitivity and the preceding divisibilities. Indeed a common prime ideal must lie over a divisor of the index difference, and any such divisor exceeding \(\ell/2\) is the full absolute difference. Thus a prime ideal of any participating term occurs in exactly two such terms. The smaller of its two valuations equals one, since the difference of the terms is \(\pm pW\) and \(p\) is unramified. Choose a vertex with maximal absolute relation coefficient. Its ideal is squarefree by the valuation equations. At each \(p\) its prime divisors have total residue degree at most two, since \(a+bX+cX^2\) is nonzero modulo \(p\) and \(R/pR=\F_p[X]/(X^4+1)\). The norm bound therefore forces at least two neighbors.

\lead{A Gaussian norm restriction}
At the chosen vertex write \(u=z\sigma_5(z)=c_0(A+Bi)\) with \(c_0=\gcd(|\Re u|,|\Im u|)>0\). Then \(A\ne0\) and \(24\mid A\). Indeed, \(a,c\) are odd and prime to \(3\), so \(24\mid a^2-c^2\), and no prime at most \(\ell/2\) divides the norm of \(z\).

Each prime \(p\equiv3,7\bmod 8\) contributes only a rational integer factor to \(u\), by conjugation invariance as above. For a completely split prime \(p\), at most one prime ideal above each Gaussian prime can divide \(z\). Otherwise both ideals exchanged by \(\sigma_5\) would divide \(z\), forcing \(p\mid b\), contrary to coprimality with the row at distance \(p\). By squarefreeness at this vertex, the relative norm \(u\) uses each Gaussian prime over \(p\) at most once. If both occur, their product divides \(c_0\). Hence
\[
 A^2+B^2=\prod_{p\in S_0}p,\qquad
 \varnothing\ne S_0\subseteq\{p\text{ prime}:\ell/2<p<\ell,\ p\equiv1\bmod 8\}.
\]
The set is nonempty because \(A\ne0\) and \(B\) is odd.

\lead{Excluding three vertices}
If only three vertices occur, the two neighbors of the chosen vertex cannot be adjacent since all edges have length greater than \(\ell/2\). Each neighbor is supported over a single prime \(p\equiv1\bmod 8\) by the first part of the proof. Write \(h\) for the chosen vertex and \(j\) for this neighbor. Each prime ideal above \(p\) dividing either row divides both. Its valuations on \(w_h,w_j\) are \(1,|\beta_h|/|\beta_j|\), respectively. Two such ideals must lie over distinct Gaussian primes by the preceding argument. In that case the neighbor's Gaussian norm is a unit times a power of \(p\), impossible. Thus each edge contributes one prime ideal of degree one to the chosen vertex, whose norm would then be less than \(\ell^2\), a contradiction.
\end{proof}

\subsection{Quadratic residues at the third level}
Set \(n=3\). For a nonzero row relation use the rotation and graph of Corollary~\ref{corollary:low-level-relations}. Thus \(r=1\), the vertices are the participating indices \(I\), and a shared prime ideal gives an edge. Put
\[
 \mathcal P=\{p\text{ prime}:\ell/2<p<\ell,\ p\not\equiv5\bmod 8\},\qquad
 \mathcal Q=\{q\text{ odd prime}:q\le\ell/2\}.
\]
All prime ideals of participating rows lie over \(\mathcal P\). For \(q\in\mathcal Q\), the rows have the same invertible residue modulo \(qR\), since \(W\in qR\) and the progression is primitive. For \(q\nmid a\) let \(\chi_q(a)\in\F_2\) be zero on squares modulo \(q\) and one on nonsquares.

\lead{Two tests depending only on the length}
The first test asks whether the following columns are independent over \(\F_2\).
\[
 \big(\chi_q(p)\big)_{q\in\mathcal Q},\qquad p\in\mathcal P,\quad p\equiv1\bmod 8 .
\]
For the second test introduce three bits \(e_{s,p}\) for each \(p\in\mathcal P\), indexed by \(s=5,3,7\), subject to
\[
 \sum_s e_{s,p}=0,\qquad e_{s,p}=0\quad\text{if }p\equiv s\bmod 8.
\]
Introduce two further bits \(a,b\). The second test asks whether the preceding constraints together with the equations below have only the zero solution.
\[
 \chi_q(D_s)=0\quad(q\in\mathcal Q,\ q\equiv1\text{ or }s\bmod 8),\qquad
 D_s=c_s\prod_{p\in\mathcal P}p^{e_{s,p}},\qquad
 (c_5,c_3,c_7)=(2^a,(-1)^b,1).
\]
These are linear equations over \(\F_2\) by multiplicativity of the Legendre symbol.

\Needspace{4.5\baselineskip}
\begin{proposition}[A test for row independence]\label{prop:rowtest}
At level three, passing the first test excludes row relations if \(\ell\le577\). Passing both tests suffices at every length. In particular, the row classes are independent for \(\ell\le10^5\).
\end{proposition}
\begin{proof}
Suppose a nonzero relation exists. If \(p\) divides the norm of every participating row, it pairs every vertex with one at distance \(p\). There is at most one such partner since \(2p>\ell\). Translating the visited interval to \(0,\ldots,\ell-1\), the pairs join the lower half to the upper half. Translation by \(p\) takes the lower participating set onto the upper one. The difference of their least elements determines \(p\), so at most one rational prime can divide all these norms.

Let \(x\) be a row of maximum absolute relation coefficient. At \(p\equiv3,7\bmod 8\) the residue degree in \(E\) is two. Thus the rational square classes of the positive norms are supported on \(p\equiv1\bmod 8\). Their residues at the small primes agree. Passing the first test forces the square classes to coincide. In Corollary~\ref{corollary:low-level-relations} the squarefree part of \(N_{E/\Q}(x)\) is \(A^2+B^2\), with \(A\ne0,\ 24\mid A\) and \(B\) odd. Each of its prime divisors divides every participating norm. Hence it is a single prime, at least \(24^2+1\) and strictly less than \(\ell\).

\lead{The three subfields}
Write \(F_s=E^{\langle\sigma_s\rangle}\). For \(s=5,3,7\) they are \(\Q(i)\), \(\Q(\sqrt{-2})\) and \(\Q(\sqrt2)\), respectively. For a quotient \(y\) of two participating rows the first test gives \(N_{E/\Q}(y)=c^2\) with \(c\in\Q^\times\). Put \(u_s=y\sigma_s(y)\). Since \(N_{F_s/\Q}(u_s)=c^2\), write
\[
 u_s=D_sv_s^2,\qquad D_s\in\Q^\times,\quad v_s\in F_s^\times .
\]
Indeed \((u_s+c)^2=u_s(\operatorname{Tr}_{F_s/\Q}(u_s)+2c)\). If \(u_s=-c\), it is already rational. Choose squarefree integer representatives. Multiplication by the radicand of \(F_s\) changes no square class in that field. We can therefore take \(D_5>0\), \(D_3\) odd, and \(D_7\) positive and odd, using total positivity of \(u_7\).

All odd primes are unramified. Consequently the odd primes in \(D_s\) belong to \(\mathcal P\). If \(p\equiv s\bmod 8\), primes over \(p\) in \(F_s\) are inert in \(E/F_s\), so \(u_s\) has even valuations there. Also \(u_5u_3u_7=y^2N_{E/\Q}(y)\), giving the even-sum constraint at each odd \(p\). For \(q\in\mathcal Q\) splitting in \(F_s\), equivalently \(q\equiv1,s\bmod 8\), the residue of \(u_s\) is one at either prime over \(q\), in \(\F_q\). This gives the displayed equations for \(D_s\).

Passing the second test makes the valuations of \(y\sigma_5(y)\) even at every odd Gaussian prime. But \(x\sigma_5(x)\) has squarefree ideal in \(\Z[i]\). At completely split primes this was proved in Corollary~\ref{corollary:low-level-relations}. At \(p\equiv3,7\bmod 8\) the Gaussian prime is inert over \(\Q\) and splits in \(E/\Q(i)\), and the bound of two on total residue degree allows only one of the two primes of \(E\) to divide \(x\). The norm of \(x\) has at least two distinct rational prime divisors. Taking \(y=x/w_j\) for every \(j\in I\) shows that both divide every participating norm, contradicting uniqueness.

\lead{Verification of the two tests}
Test the first matrix on \([18,10^5]\) and the second on \([578,10^5]\). For a block \([A,B]\) use only \(q\le A/2\) and allow \(A/2<p<B\), keeping the residue restrictions. A solution at any individual length extends by zeros to a solution for the block. In the second matrix take a basis of the allowed triples at each \(p\) and the two extra bits. For \(q\equiv1\bmod 8\) any two equations imply the third.

Compute the column rank over \(\F_2\). Accept a block at full rank. Otherwise bisect at the integer midpoint and repeat on each half, reporting failure for a deficient singleton. This gives respectively 12 and 33 accepted blocks, with no failures. A second implementation uses quadratic reciprocity and extends blocks one prime at a time. It confirms both ranges. Shorter lengths are covered by Corollary~\ref{corollary:low-level-relations}.
\end{proof}

\subsection{A uniform rank bound and paired endpoints}
We return to arbitrary \(n\). For this subsection let
\[
 P=\prod_{p\le\ell/2}p,\qquad Q=\prod_{\substack{\ell/2<p<\ell\\p\not\equiv5\bmod 8}}p,\qquad N_j=|N_{E/\Q}(w_j)|.
\]
We compare the determinant of two rows with the contributions from their shared prime ideals.

\Needspace{4.5\baselineskip}
\begin{theorem}[Rank and paired endpoints]\label{thm:ranklong}
Suppose \(P>2Q\) and either \(r=1\) or \(W\in PR\). At every level \(n\), the row lattice \(\Lambda\) has rank at most one. Every nonzero \(\beta\in\Lambda\) has a unique largest absolute entry \(M\). The second largest absolute entry \(D\) satisfies
\[
 M/D\ge 1+\frac{\log(P/(2Q))}{\log\ell}.
\]
The support \(I\) of \(\beta\) contains no consecutive integers. A nonzero path relation exists precisely when there is a nonzero row relation with
\[
 |j|\ge2,\qquad \{j,j-\operatorname{sgn}j\}\subseteq K\quad (j\in I).
\]
The corresponding path vector \(b\) has entries \(\beta_j,-\beta_j\) on each indicated pair and zero elsewhere. The pairs are disjoint. Here \(\beta_j=\sum_{s:j\in J_s}b_s\), with the factor \(m\) in \eqref{eq:row-exponents} removed.
\end{theorem}
\begin{proof}
Assume a nonzero relation exists. We have \(n\ge3\) and \(\ell\ge8\). At \(r=1\) every nonzero column is nonzero throughout the interval by Theorem~\ref{theorem:sufficient-conditions-for-a-common-direction}. A slope nonzero modulo \(p\le\ell/2\) would give two entries divisible by \(p\). Thus \(W\in PR\) in both cases. By the proof of Theorem~\ref{theorem:finiteness-of-exceptional-data}, the positions of odd coefficients in the test rows form a common set of odd size at least three. At most one row is irregular. Every prime ideal of a participating row divides exactly two participating rows, at distance its rational prime \(p>\ell/2\).

\lead{Excluding a residue class at every level}
If \(p\equiv5\bmod 8\), then \(\ord_{2^n}(p)=d/2\), since \(v_2(p-1)=2\) and each squaring increases this valuation by one. In the residue field at a shared prime ideal the image of \(\zeta\) has degree \(d/2\) over \(\F_p\), while \(\zeta^{d/2}\) maps to a square root of \(-1\) in \(\F_p\). At least one of the two rows has regular test row \(w_j^r\). Write its coefficients as \(c_a\). Its residue vanishes, so
\[
 c_a+\zeta^{d/2}c_{a+d/2}=0\quad\text{in the residue field}\quad(0\le a<d/2).
\]
Each occupied coefficient is nonzero modulo \(p\), since the other test row has an odd entry at that position, congruent to it modulo \(p\) and coprime to it. The support would have even size. Thus all participating prime ideals lie over primes dividing \(Q\).

\lead{The determinant}
Put \(\Delta=t\overline W-\bar t W\). If \(\Delta=0\), the ratios \(t/\bar t\) and \(W/\overline W\) coincide. Their common value takes the ideal \((\bar t,\overline W)=R\) to \((t,W)=R\). It is a unit of absolute value one at every embedding and hence a root of unity. The signed permutation argument of Lemma~\ref{lemma:nonunits-and-the-coefficient-test} makes each test row a monomial, a contradiction. Thus \(0\ne\Delta\in PR\). From \(w_i\overline{w_j}-\overline{w_i}w_j=(j-i)\Delta\), taking absolute values at every embedding gives
\[
 (|i-j|P/2)^d\le N_iN_j\qquad(i\ne j).
\]
If both ideals were squarefree and supported above \(Q\), their least common multiple would divide \(QR\). The greatest common divisor of the two ideals divides \((i-j)R\) by primitivity. Consequently \(N_iN_j\le(|i-j|Q)^d\), impossible. This argument allows the two rows to occur in different relations.

\lead{The graph}
Join participating rows that share a prime ideal. On each edge the smaller valuation is one because the difference of the rows is \(\pm pW\) and \(p\) is unramified. The two valuations multiplied by the corresponding absolute relation coefficients are equal. Every local maximum of \(|\beta_j|\), ties allowed, therefore has squarefree ideal. Every component has a local maximum. The determinant gives a single such index \(h\) across all relations. Hence the graph is connected, the maximum is unique and projection to \(\beta_h\) is injective on \(\Lambda\).

A vertex \(j\) attaining \(D\) has a neighbor of greater weight, necessarily \(h\). Write \(p=|j-h|\). Its valuations away from \(p\) are at most one. At \(p\) they are at most \(M/D\). Applying the same ideal bound to \(w_j,w_h\), with the possible excess over one at \(p\), gives
\[
 (pP/2)^d\le N_jN_h\le (pQ)^dp^{d(M/D-1)}.
\]
Taking logarithms gives the stated bound.

\lead{Recovering the endpoints}
Every edge crosses the midpoint and has odd length. By connectedness the indices in each half have a single parity. Measured from the leftmost visited row, the lower vertices are strictly below \(\ell/2-1\), and the upper ones strictly above \(\ell/2\). Thus \(I\) contains no consecutive indices. The signs are opposite along each edge, so \(\operatorname{sgn}\beta_j=\epsilon(-1)^j\) on \(I\) for one sign \(\epsilon\).

Extend both vectors by zero. The normalized row vector lies in \(\Lambda\) since a number whose \(m\)-th power is torsion is torsion. Summation and differencing give
\[
 \beta_0=\beta_{-1}+\beta_1,\qquad b_j=\beta_j-\beta_{j+\operatorname{sgn}j}\quad(j\ne0).
\]
The sign rule forces all three central entries of \(\beta\) to vanish. Taking differences now gives precisely the stated pairs. Conversely these pairs recover \(\beta\) by summation, and raising the resulting product to \(m\) preserves torsion.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[Uniformity in the length and the level]\label{cor:paired}
If \(r=1\) or \(W\in PR\), Theorem~\ref{thm:ranklong} holds on all sufficiently long intervals uniformly in \(n\), with \(M/D\gg\ell/\log\ell\) and an absolute implied constant. In this family both ranks are bounded by an absolute constant over all levels and lengths. For fixed \(n\) in this family, bounding the absolute entries of a nonzero integral path relation leaves only finitely many admissible tuples \((t,W,m,K)\).

For \(n\le3\) and arbitrary admissible powers the rank is at most one at every length. Every nonzero row relation satisfies \(|\beta_h|>\sum_{j\ne h}|\beta_j|\) for some \(h\). Every multiplicative collision under \(\al\) at these levels requires at least four disjoint pairs of consecutive endpoints. Whenever the pairing holds, the set of used endpoints cannot be an arithmetic progression. The same support restrictions hold under \(\rr\) on the trees for an algebraic initial chain.
\end{corollary}
\begin{proof}
The prime number theorem in arithmetic progressions (or \cite[Corollary 1.7]{BMOR}) gives \(\log(P/Q)\sim\ell/8\). On bounded intervals the dimension bound \(\ell\) suffices. In the paired case \(M=\max_s|b_s|\) and \(D\ge1\) for a nonzero integral path relation. Thus a bound on \(\max_s|b_s|\) bounds \(\ell\), and Theorem~\ref{theorem:finiteness-of-exceptional-data} gives finiteness at fixed \(n\).

For the assertion without a condition on \(W\) at the first three levels, Corollary~\ref{corollary:low-level-relations} and Proposition~\ref{prop:rowtest} reduce us to \(n=3,\ r=1,\ \ell>10^5\). Put \(\theta(x)=\sum_{p\le x}\log p\) and let \(\theta_5\) restrict the sum to \(p\equiv5\bmod 8\). For \(x\ge5\cdot10^4\) the errors in approximating \(\theta(x),\theta_5(x)\) by \(x,x/4\) are both less than \(x/50\). Use Bennett et al.~\cite[Theorem 1.9 and Corollary 1.7]{BMOR} below and above \(10^6\), respectively, with moduli \(1\) and \(8\). Hence
\[
 \log(P/Q)\ge2\theta(\ell/2)-\theta(\ell)+\theta_5(\ell)-\theta_5(\ell/2)>\ell/20.
\]
In particular \(D/M<1/200\).

Here \(N_h\le Q^2\) by the bound of two on total residue degree in Corollary~\ref{corollary:low-level-relations}. The determinant then gives \(N_j\ge(P/2)^4/Q^2\) for \(j\ne h\). Each prime ideal on an edge contributes the larger endpoint weight times its log norm to each endpoint's weighted log norm. Edges away from \(h\) count each shared prime ideal twice with weight at most \(D\), and the log norms of the distinct ideals sum to at most \(4\log Q\). Thus
\[
 (4\log(P/2)-2\log Q)\sum_{j\ne h}|\beta_j|\le M\log N_h+8D\log Q\le(2M+8D)\log Q.
\]
Since \(\log Q<\ell\) and \(\log(P/Q)>\ell/20\), this proves strict dominance.

Initial algebraic towers give separation by Proposition~\ref{proposition:common-direction-in-the-tower-case}. For powers use the paired description and \(|I|\ge4\) from Corollary~\ref{corollary:low-level-relations}. Clearing denominators preserves all used endpoints since the supports are disjoint and all multipliers are nonzero. A progression of step greater than one has no adjacent pair. A progression of step one avoiding zero lies on one side and has a unique partition into adjacent pairs if any. Their outer indices would all have the same parity, impossible since the graph has an odd edge.
\end{proof}

\subsection{Height conjectures and variable intervals}
We now allow arbitrary powers without imposing a divisibility condition on the step. Let \(I\) be the support of a nonzero row relation, \(v=|I|\ge2\), and put
\[
 \rho_i=\sum_{p\mid N_{E/\Q}(w_i)}\log p,\qquad L=\min(v,\ell/v)\log\ell.
\]
Here \(p\) runs over rational primes. The estimates are uniform in \(J,K,t,W,m\) for fixed \(n\), with \(F_0\) and \(U\) fixed where they occur.

\Needspace{4.5\baselineskip}
\begin{lemma}[Prime divisors on the participating rows]\label{lem:partprimes}
We have \(\rho_i\le(v-1)\log\ell\) for \(i\in I\) and \(\sum_{i\in I}\rho_i\le2d\log(\ell!)\). In particular the smallest \(\min(3,v)\) of the \(\rho_i\) are \(O_n(L)\).
\end{lemma}
\begin{proof}
Each prime ideal of \(w_i\) divides another participating row. Its rational prime therefore divides \(\prod_{j\in I\setminus\{i\}}|i-j|\), giving the first bound. Each prime ideal above \(p\) occurs in at most one residue class of indices modulo \(p\) by primitivity. Thus
\[
 \sum_{i\in I}\rho_i\le d\sum_{p<\ell}\lceil\ell/p\rceil\log p
 \le2d\sum_{p\le\ell}\lfloor\ell/p\rfloor\log p\le2d\log(\ell!).
\]
For \(v\ge3\) the third smallest entry is at most the sum divided by \(v-2\).
\end{proof}

Write \(h\) for absolute logarithmic Weil height. For projective coordinates \(x_j\in E^\times\) write
\[
 \mathcal R_E(x)=\frac1d\sum_{\mathfrak p}\log N\mathfrak p,
\]
summing only where the coordinate valuations are not all equal. Write \((\mathrm{abc}_E)\) for the weak height bound
\[
 h(x_1:x_2:x_3)\ll_E1+\mathcal R_E(x)\qquad(x_1+x_2+x_3=0).
\]
The usual number field \(abc\) conjecture suffices. Theorem~B of~\cite{OABC}, applied to \(XY(X+Y)\) with \(0<\eta<1\), would give this estimate, since including the coordinate \(x_3=-x_1-x_2\) changes the height by at most \(\log 2\).

\Needspace{4.5\baselineskip}
\begin{theorem}[Three or more participating rows]\label{thm:threepartrows}
Fix \(n\) and assume \((\mathrm{abc}_E)\). Over all visited intervals, only finitely many admissible \((t,W,m,K)\) with \(r=1\) have a row relation involving at least three rows. For \(n\le3\) the finiteness holds for all powers and all nonzero row relations.
\end{theorem}
\begin{proof}
Choose distinct \(a,b,c\in I\) minimizing \(\rho_a+\rho_b+\rho_c\). The triple
\[
 ((b-c)w_a,(c-a)w_b,(a-b)w_c)
\]
has sum zero and radical at most \(\rho_a+\rho_b+\rho_c+3\log\ell\). Recover \((t:W)\) from the first two entries using the adjugate of the two-by-two coefficient matrix, whose entries have size \(O(\ell^2)\). This costs \(O(\log\ell)\) in height. Hence \(h(t:W)\ll_n L\) by \((\mathrm{abc}_E)\) and Lemma~\ref{lem:partprimes}.

For \(r=1\) any nonzero column is linear or constant. A nonzero slope modulo \(p\le\ell/2\) would give two multiples of \(p\) in that column. All its entries are nonzero by the vanishing-column argument in Theorem~\ref{theorem:a-bound-simultaneous-in-the-exponent}. Hence \(\prod_{p\le\ell/2}p\) divides \(W\) in \(R\). Primitivity makes the finite part of \(h(t:W)\) zero, so Chebyshev's estimate gives
\[
 h(t:W)\ge d^{-1}\log|N_{E/\Q}(W)|\ge\sum_{p\le\ell/2}\log p\gg\ell.
\]
This contradicts \(L\le\sqrt\ell\log\ell\) for large \(\ell\). A bound on the length leaves finitely many \(J,K\), since \(0\in J\). Apply Theorem~\ref{theorem:finiteness-of-exceptional-data} and, at the first three levels, Corollary~\ref{corollary:low-level-relations}.
\end{proof}

\lead{Controlling a single row}
To include relations supported on two rows, we estimate each term, including its unit factor. Use the following fixed-field form (V) of the truncated Vojta inequality. For a smooth geometrically integral projective variety \(Y/E\), a reduced simple normal crossings divisor \(D\), a big line bundle \(A\) and rational \(\eta>0\), assume
\[
 h_{K_Y+D}(P)\le N^{(1)}(D,P)+\eta h_A(P)+O(1)
\]
on \(Y(E)\) off a proper closed set containing \(D\). The count sums \(d^{-1}\log N\mathfrak p\) once for each prime of contact with \(D\) on a fixed model away from finitely many primes. This is the degree-one case over \(E\) of Vojta's Conjecture~2.3~\cite{Vojta}. Theorem~A of~\cite{OVojta} proposes an effective version. We use only (V).

\Needspace{4.5\baselineskip}
\begin{lemma}[Height from a missing coordinate]\label{lem:missingheight}
Assume (V). If \(i\in I\) has a regular test row, then
\[
 rh(w_i)\ll_n1+\rho_i.
\]
\end{lemma}
\begin{proof}
First we justify the bound \(h(x_1:\cdots:x_b)\ll_{E,b}1+\mathcal R_E(x)\) for a zero sum of nonzero elements of \(E\) with no proper nonempty vanishing subsum. The two-term case is immediate. We adapt the proof of Zhang and Yang~\cite[Theorem 3.2]{ZY}, whose arithmetic statement concerns rational integers.

On the sum-zero hyperplane restrict to the open set where no proper nonempty subsum vanishes. Argue by induction on the dimension of closed subvarieties \(X\) meeting this open set. Take irreducible components over \(E\). If the relevant \(E\)-points are not dense, pass to their closure. Otherwise the variety is geometrically integral, since a smooth \(E\)-point lies on a unique geometric component and the components are conjugate. Dimension zero is immediate.

Take a projective resolution \(\pi:Y\to X\) with the reduced inverse image \(D\) of the coordinate boundary a simple normal crossings divisor. Put \(A=\pi^*\mathcal O_X(1)\). This bundle is big. The coordinate sections generate \(A\), define a generically finite map and have no identically vanishing proper subsum. Zhang and Yang's geometric Lemma~2.1 over \(\overline E\) gives a nonzero section of \(j(K_Y+D)-A\) for some \(j>0\). Global sections commute with field extension, so one exists over \(E\). Off its zero divisor \(h_A\le jh_{K_Y+D}+O(1)\). Take \(\eta<1/j\) in (V). Outside the two exceptional sets this bounds \(h_A\) by \(O(1+N^{(1)}(D,P))\).

After excluding finitely many primes the morphism extends to the models and the support of \(D\) is the inverse image of the coordinate boundary. Thus \(N^{(1)}(D,P)=\mathcal R_E(\pi(P))+O(1)\), using locally primitive coordinates at each prime. On the isomorphism locus the points lift over \(E\). Its complement and the images of the exceptional sets lie in proper closed subsets, covered by induction.

Now let \(z=w_i^r\). In the trace partitions of Theorem~\ref{theorem:finiteness-of-exceptional-data}, each minimal block has radical at most \(\rho_i\), since its entries are conjugates of \(z\) times roots of unity. Ratios in each block have height \(O_n(1+\rho_i)\). The generators found there give the same bound for \(\sigma(z)/z\) for every \(\sigma\in G\), by Galois invariance of height and bounded word length in \(G\). The trace formula gives the same bound for every \(c_a/z\) with \(c_a\ne0\). For distinct occupied positions, \(h(c_a/c_b)=\log\max(|c_a|,|c_b|)\) by coprimality. There are at least three such positions. This bounds \(h(z)=rh(w_i)\) as asserted.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{theorem}[Variable intervals and relation size]\label{thm:variableintervals}
Fix \(n\) and a number field \(F_0\). Assume (V). For systems with a nonzero row relation, let \(f_a(X)\) be the coefficient of \(\zeta^a\) in \((t+XW)^r\).
\begin{enumerate}
\item Only finitely many \((t,W,m,K)\) over all intervals have a nonzero \(f_a\) with a root in \(F_0\). This includes every such system with \(m=\pm1\).
\item Assume also GRH for Dedekind zeta functions. For sufficiently large \(\ell\) every nonzero relation satisfies
\[
 \frac{\sqrt\ell}{\log\ell}\ll_n v\ll_n\sqrt\ell\log\log\ell.
\]
In particular, bounding the number of participating rows gives finiteness over all intervals and all exponents.
\end{enumerate}
\end{theorem}
\begin{proof}
We may take \(\ell\ge4d\), so \(r<d-1\) by Proposition~\ref{proposition:uniformity-in-the-visited-interval}. Each column outside the common support modulo two in Theorem~\ref{theorem:finiteness-of-exceptional-data} has at most one nonzero entry, so its polynomial vanishes identically. All rows are therefore regular. Every nonzero \(f_a\) has no root modulo any \(p\le\ell/2\), since a root would give at least two nonzero multiples of \(p\).

Let \(H\) be the logarithm of the maximum of \(2\) and the absolute values of all integer coefficients of all \(f_a\). Two rows determine \(t,W\) by linear equations with coefficients of size \(O(\ell)\). Standard height inequalities and expansion in the fixed integral basis using traces give
\[
 H\ll_n\log\ell+\rho_i+\rho_j\quad(i,j\in I,\ i\ne j),\qquad H\ll_n L
\]
by Lemmas~\ref{lem:missingheight} and~\ref{lem:partprimes}. Suppose a nonzero column polynomial has a root in \(F_0\). At every prime splitting completely in the normal closure of \(F_0\) and avoiding the leading coefficient, the root is locally integral and reduces to a root over \(\F_p\). Thus the leading coefficient is divisible by all completely split primes up to \(\ell/2\). Their logarithms sum to \(\gg_{F_0}\ell\) by Chebotarev's theorem in natural density form~\cite[Theorem 28.9 and Remark 28.12]{Sutherland} and the prime number theorem. This contradicts \(H=o(\ell)\). At \(r=1\), some column is linear with nonzero slope since \(W\ne0\), hence has a rational root. This proves (1) by Theorem~\ref{theorem:finiteness-of-exceptional-data}.

For (2) choose a nonconstant \(f_a\), available since \(W^r\ne0\), and write \(b\) for its leading coefficient. Its splitting field \(F\) has degree bounded in terms of \(n\) and \(\log|\operatorname{Disc} F|\ll_n H\). Indeed, the roots multiplied by \(b\) are integral with conjugates of size \(\exp(O_n(H))\). Monomials of bounded degree in them span \(F\). The discriminant of a basis selected from these integral elements gives the bound, even for a polynomial with repeated roots.

Let \(k\) count the distinct prime divisors of \(b\), so \(k\ll H\). Apply Greni\'e and Molteni~\cite[Theorem, p.~2]{GM} over \(\Q\) with the identity class of \(F/\Q\). Under GRH at least \(k+1\) unramified primes split completely below \(O_n((1+\log|\operatorname{Disc} F|+\sqrt{k\log(2+k)})^2)\). One avoids \(b\), so reduction of a root gives a root modulo a prime \(p\ll_n H^2\). Consequently \(H\gg_n\sqrt\ell\). The individual bound on \(\rho_i\) gives the lower bound on \(v\).

For the upper bound, let \(b_{\mathfrak p}\) count the participating rows divisible by a prime ideal \(\mathfrak p\) above \(p\). This number is never one. Counting ordered pairs at each prime gives
\[
 \sum_{\mathfrak p}b_{\mathfrak p}(b_{\mathfrak p}-1)\log p
 \le d\sum_{\substack{i,j\in I\\i\ne j}}\log|i-j|\le dv^2\log\ell.
\]
For \(2\le y<\ell\), Cauchy's inequality and \(\sum_{p\le y}\log p\ll y\) bound the contribution of \(p\le y\) to \(\sum_{i\in I}\rho_i\) by \(O_n(v\sqrt{y\log\ell})\), since \(b_{\mathfrak p}^2\le2b_{\mathfrak p}(b_{\mathfrak p}-1)\). Above \(y\) use \(b_{\mathfrak p}\le\lceil\ell/p\rceil\) and partial summation. Averaging the estimate for \(H\) over pairs gives
\[
 v\sqrt\ell\ll_n v\log\ell+v\sqrt{y\log\ell}+\ell(1+\log(\ell/y)).
\]
Take \(y=c\ell/\log\ell\) with \(c>0\) sufficiently small in terms of \(n\), and absorb the first two terms. This proves (2).
\end{proof}

The bounds leave open relations with \(v\) near \(\sqrt\ell\) for the remaining odd powers. The finiteness conclusions concern input data. They do not show that the exceptional sets are empty.

\Needspace{4.5\baselineskip}
\begin{proposition}[Progressions in a fixed plane]\label{prop:fixedplane}
Fix \(n\) and a two-dimensional \(\Q\)-subspace \(U\subset E\). Assume \((\mathrm{abc}_E)\). Only finitely many admissible \((t,W,m,K)\) with \(\Q t+\Q W=U\) have a nonzero row relation. Both \(m\) and the visited interval may vary.
\end{proposition}
\begin{proof}
As above we need only treat \(\ell\ge4d\), with \(r<d-1\). Take a \(\Z\)-basis \(a,b\) of \(U\cap R\). The field \(\Q(a/b)=\Q(t/W)\) has degree at least three. Indeed, if it were quadratic, the common coordinate space would contain \(t^r\) and \(t^{r-1}W\) by polynomial expansion. It would therefore contain \(w_i^r\Q(t/W)\), contrary to the quadratic subfield argument in Theorem~\ref{theorem:finiteness-of-exceptional-data}.

For \(i\in I\), write \(w_i=ax_i+by_i\) with \(x_i,y_i\in\Z\). They are coprime, since a common prime would divide every occupied coordinate of \(w_i^r\). Take three conjugates of \(aX+bY\) with distinct slopes. Their fixed linear dependence has three nonzero coefficients. Evaluating it at \((x_i,y_i)\) gives a triple of radical at most \(\rho_i+O_U(1)\), since conjugation preserves the absolute norm. Two of these forms recover \((x_i:y_i)\). Thus \((\mathrm{abc}_E)\) gives
\[
 \log\max(|x_i|,|y_i|)\ll_{n,U}1+\rho_i.
\]
The same two-row estimate for \(H\) as above follows, now with a constant depending on \(U\).

For each possible \(r\), the binary forms given by the coordinates of \((aX+bY)^r\) are fixed. An element of \(\operatorname{PGL}_2(\Q)\) transports their projective roots, including any root at infinity, to those for the basis \(t,W\). Thus all roots of the nonconstant coordinate polynomials lie in one fixed number field. The same splitting-prime argument as in the proof of Theorem~\ref{thm:variableintervals}\,(1) now bounds \(\ell\), and Theorem~\ref{theorem:finiteness-of-exceptional-data} finishes the proof.
\end{proof}

\subsection{Arbitrary powers with bounded relation coefficients}
\begin{lemma}[Height in terms of the norm]\label{lem:heightnorm}
In the power case with a nonzero row relation, let \(w_i^r\) be a regular participating test row. Then
\[
 h(w_i)\ll_n\log|N_{E/\Q}(w_i)|.
\]
\end{lemma}
\begin{proof}
For a minimal zero sum of nonzero algebraic integers \(x_1,\ldots,x_b\) in \(E\), put \(T=d^{-1}\sum_i\log|N_{E/\Q}(x_i)|\). We show by induction on \(b\) that \(h(x_1:\cdots:x_b)\ll_{E,b}1+T\). The two-term case is immediate. Write \(h_x\) for the height on the left. Suppose \(h_x>2T\). In the variables \(x_1,\ldots,x_{b-1}\) use the \(b\) forms given by the coordinates and their negative sum. At each infinite place omit the form of greatest absolute value. The others are independent. With absolute values normalized for the product formula, the product of the remaining values over these places is at most
\[
 \exp(T-h_x)\le\exp(-h_x/2)\le\exp\big(-h(x_1:\cdots:x_{b-1})/2\big).
\]
Indeed integrality makes the finite contributions to \(h_x\) nonpositive. There are finitely many choices of omissions. The number field Subspace Theorem~\cite[Theorem 2.5]{Bilu} gives one of finitely many additional relations \(\sum_i\lambda_ix_i=0\) with \(\lambda_i\) integral and not all equal.

Choose two distinct values \(c\) among the \(\lambda_i\). For each choice, partition the nonzero terms of \(\sum_i(\lambda_i-c)x_i=0\) into minimal zero sums. All have fewer than \(b\) terms. Within each block all ratios \(x_i/x_j\) have height \(O_{E,b}(1+T)\) by induction, since there are only finitely many coefficients. Join indices in a common block of either partition. On every connected component both modified sums vanish, so subtraction gives a zero sum of the original terms there. Minimality forces connectedness. Chaining the ratio bounds and taking one coordinate as denominator proves the height estimate.

Apply this to each minimal trace block at every missing coordinate of \(z=w_i^r\) as in Theorem~\ref{theorem:finiteness-of-exceptional-data}. Each summand has absolute norm \(|N_{E/\Q}(z)|\). The generators found there and the identity for \((\gamma\tau)(z)/z\) bound the heights of all conjugate ratios by \(O_n(1+\log|N_{E/\Q}(z)|)\). The trace formula gives the same bound for \(c_a/z\) at every occupied coordinate. Ratios of distinct nonzero coefficients are in lowest terms, bounding their individual logarithms and hence \(h(z)\). Divide by \(r\) and use that \(w_i\) is a nonunit.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{theorem}[Bounded exponents in a relation]\label{thm:boundedrelation}
Fix \(n\) and a number field \(F_0\). Allow the initial power, the visited interval and the endpoints to vary. Suppose a nonzero coefficient polynomial of \((t+XW)^r\) has a root in \(F_0\). For \(0\ne\beta\in\Lambda\) with support \(I\) and \(M=\max_i|\beta_i|\) we have unconditionally
\[
 \sum_i|\beta_i|\ll_{n,F_0}M\log\ell,\qquad
 \frac{M}{\min_{i\in I}|\beta_i|}\gg_{n,F_0}\frac{\ell}{(\log\ell)^2}.
\]
Every nonzero integral path relation \(b\) satisfies \(\max_s|b_s|\gg_{n,F_0}\ell/(\log\ell)^3\). Bounding these exponents therefore leaves only finitely many tuples \((t,W,m,K)\). This also holds when \(\Q t+\Q W\) is a fixed two-dimensional rational subspace.
\end{theorem}
\begin{proof}
Write \(a_i=|\beta_i|,\ L_i=\log|N_{E/\Q}(w_i)|\), and \(v=|I|\). We can assume \(\ell\ge4d\), so \(r<d-1\) and all test rows are regular as in Theorem~\ref{thm:variableintervals}. In that proof the lower bound \(H\gg_{F_0}\ell\) from completely split primes uses no height conjecture. Two participating rows determine \(t,W\). Using Lemma~\ref{lem:heightnorm} instead of Lemma~\ref{lem:missingheight} gives
\[
 \ell\ll_{n,F_0}H\ll_n L_i+L_j+\log\ell\qquad(i\ne j\text{ in }I).
\]
For sufficiently large \(\ell\) all but at most one of the \(L_i\) are therefore \(\gg_{n,F_0}\ell\).

For \(i\in I\) and a prime ideal \(\mathfrak p\), write \(u_i=v_{\mathfrak p}(w_i)\) and choose \(k\in I\) of greatest \(u_k\). From the relation and primitivity,
\[
 \sum_{i\in I}a_iu_i\le2M\sum_{i\ne k}u_i\le2M\sum_{i\ne k}v_{\mathfrak p}(i-k)
 \le2M v_{\mathfrak p}((\ell-1)!).
\]
The last step uses the two factorials for the distances on either side of \(k\). Their product divides \((\ell-1)!\). Summing with log norm weights gives \(\sum_i a_iL_i\le2dM\log((\ell-1)!)\), proving the first assertion.

Set \(R_0=M/\min_{i\in I}a_i\), so \(v\ll_{n,F_0}R_0\log\ell\). Omit an index of smallest \(L_i\), and take \(j\) of greatest weight among the others. At each prime ideal
\[
 a_ju_j\le\sum_{i\in I\setminus\{j\}}\max(a_i,a_j)\min(u_i,u_j).
\]
Indeed a single term suffices if some \(u_i\ge u_j\) with \(i\ne j\). Otherwise use the relation. Since \(\min(u_i,u_j)\le v_{\mathfrak p}(i-j)\), summation yields
\[
 \ell\ll_{n,F_0} L_j\le d(v+M/a_j)\log\ell\ll_{n,F_0}R_0(\log\ell)^2.
\]
For a path relation take the vector \(\beta\) in \eqref{eq:row-exponents}, retaining the factor \(m\). Put \(B=\max_s|b_s|\). Extending by zeros, \(\beta_0=\beta_{-1}+\beta_1\), so some \(j\ne0\) has \(a_j\ge M/2\). On that side successive weights differ by at most \(rB\). Telescoping differences of squares outwards gives \(M^2/4\le a_j^2\le2rB\sum_i a_i\). Each nonzero \(a_i\) is a multiple of \(r\), so \(M\ge rR_0\). Combining the two row estimates gives the bound for \(B\). Apply Theorem~\ref{theorem:finiteness-of-exceptional-data} for finiteness. For a fixed plane use the change of basis in the proof of Proposition~\ref{prop:fixedplane} to obtain a fixed field of roots, again without a height conjecture.
\end{proof}

\subsection{Minimal exponents and endpoint sets}

In the power case fix the cyclotomic level $n$ of Definition~\ref{definition:primitive-admissible-system} and $t,W\in R_n$ with $W\ne0$ and $tR_n+WR_n=R_n$. Let $K\subset\Z\setminus\{0\}$ be finite with at least two elements. Write $\mathcal D_{\min}(K)$ for its positive admissible exponents minimal under divisibility, as in Corollary~\ref{corollary:minimal-admissible-exponents}. Put $\zeta=\zeta_{2^n}$, $d=2^{n-1}$ and $E=\Q(\zeta)$.

\Needspace{4.5\baselineskip}
\begin{theorem}[Finiteness for a fixed arithmetic progression]\label{theorem:finiteness-for-a-fixed-arithmetic-progression}
The following set is finite.
\[
 \left\{(K,r): |K|\ge2,\quad r\in\mathcal D_{\min}(K)\right\}.
\]
If the progression has no common direction, the same holds for all positive admissible exponents. The number of distinct minimal exponents across all \(K\) is bounded in terms of \(n\) alone. Outside the common directions this bound holds for \emph{all} distinct positive admissible exponents.
\end{theorem}
\begin{proof}
In a common direction $w_j=(a+jb)\omega$, an exponent can be admissible only if the $|a+jb|$ exceed $1$ and are pairwise coprime. Then $1$ is also admissible and is the only minimal exponent. Without a common direction, every positive admissible exponent $r$ is odd by Theorem~\ref{theorem:sufficient-conditions-for-a-common-direction}. Suppose $r\ge d$.

Choose three consecutive indices in the visited interval $J$ with $0$ among them. By Theorem~\ref{theorem:sufficient-conditions-for-a-common-direction} neither outer row is a monomial. At one or both outer indices $j$, all nonzero coefficients of $(t+jW)^r$ are odd. We have $-2\le j\le2$. If $t+jW\in(1-\zeta)$ then $(1-\zeta)^d R_n=2R_n$ makes every coefficient in that row even. Thus $t+jW$ is a unit at this prime ideal. Since $\zeta\equiv1\bmod (1-\zeta)$, the support has odd size.

As $r$ is odd, choose a rotation $x=\zeta^a(t+jW)$ such that $x^r$ has nonzero constant term. Its support $S\subseteq\Z/d\Z$ has odd size at least three, and the absolute values of its occupied coordinates are distinct. Let $G=\operatorname{Gal}(E/\Q)$. If $\sigma(x)/x$ is a root of unity, then $\sigma(x^r)$ is a root of unity times $x^r$. The Galois action preserves the constant term. Its unique absolute value forces the multiplier to be $1$. Since the roots of unity in $E$ form a $2$-group and $r$ is odd, $\sigma(x)=x$.

Put $H=\{\sigma\in G:\sigma(x)=x\}$. As $H$ acts by signed permutations and the nonzero coefficients have distinct absolute values, $H$ fixes $\zeta^s$ for every $s\in S$, using representatives $0\le s<d$. The subgroup generated by $S$ is a nontrivial $2$-group, so its even order ensures it contains some $h\notin S$. Since $H$ fixes $\zeta^d=-1$, it also fixes $\zeta^h$. The trace formula at this missing position yields
\[
 0=\frac1{|H|}\operatorname{Tr}_{E/\Q}(\zeta^{-h}x^r)
   =\sum_{\sigma\in G/H}\sigma(\zeta^{-h})\,\sigma(x)^r.
\]
The ratio of two distinct bases is never a root of unity. We can thus apply the ESS theorem to minimal vanishing subsums as in Theorem~\ref{theorem:uniform-bound-on-the-number-of-zeros}, independently of UUHC. There are $[G:H]\le d$ terms, so for fixed $x,h$ (hence fixed $H$), the number of possible $r$ is at most $M_d$ of Theorem~\ref{theorem:uniform-bound-on-the-number-of-zeros}. There are at most $5,2d,d$ choices for $j,a,h$, respectively. Including $r<d$ gives a bound of $d+10d^2 M_d$ for the number of positive admissible exponents without a common direction, and for the number of minimal exponents in general. If \(d=1\), only a common direction is possible and $M_1=0$.

Now fix $r$, including the common-direction case. By Lemma~\ref{lemma:nonunits-and-the-coefficient-test} the test rows are $(t+jW)^r$. Choose a column with coefficient polynomial $f(j)\in\Z[j]$ satisfying $f(0)\ne0$. Since $|f(0)|>1$, choose a prime divisor $p$. At every nonzero multiple $j$ of $p$ in $J$, we have $p\mid f(j)$, so coprimality forces $f(j)=0$. An endpoint $|s|\ge(r+1)p$ would give at least $r+1$ distinct roots, contradicting $\deg f\le r$. Thus only finitely many $K$ are possible.
\end{proof}

\lead{Consequence}
In the power case, Theorem~\ref{theorem:transfer-along-divisibility} and Corollary~\ref{corollary:minimal-admissible-exponents} reduce both operations to the finitely many pairs \((K,r)\) of Theorem~\ref{theorem:finiteness-for-a-fixed-arithmetic-progression}. Expression length is unrestricted. Proposition~\ref{proposition:computing-candidate-lists} addresses effectivity for Theorems~\ref{theorem:finiteness-of-exceptional-data} and~\ref{theorem:finiteness-for-a-fixed-arithmetic-progression}.

\section[Optimal subvarieties and fixed inputs]{Optimal subvarieties and fixed algebraic inputs}\label{sec:optimal-subvarieties-and-fixed-algebraic-inputs}

\subsection{Defect and the torus hypotheses}\label{sub:tori}

Work over \(\C\). A special subvariety of \(\GG^h\) is a subtorus translated by a torsion point. Write \(\langle Y\rangle\) for the smallest special subvariety containing an irreducible closed \(Y\).

For a closed irreducible \(Y\subseteq\GG^h\), let \(V_Y\) be the rational span of the coordinate classes in
\((\C(Y)^\times/\mu_\infty)\otimes_\Z\Q\). Put \(r_Y=\dim V_Y,\ d_Y=\dim Y,\ \delta_Y=r_Y-d_Y\). Thus \(\delta_Y=\dim\langle Y\rangle-\dim Y\), since relations of the coordinates modulo torsion give exactly the characters cutting out the smallest torsion coset, up to their torsion values. For \(P\in Y\) write
\[
 e_Y(P)=r_Y-r_P,\qquad D_Y(P)=d_Y-e_Y(P)=r_P-\delta_Y .
\]
Here \(e_Y(P)\) is the dimension of the specialization kernel. Only regular, invertible coordinate monomials need to be evaluated at \(P\).

An irreducible closed \(H\subseteq X\) is \emph{optimal} in \(X\) if \(\delta_H<\delta_{H'}\) for every irreducible closed \(H'\) with \(H\subsetneq H'\subseteq X\). We distinguish three hypotheses.

\begin{itemize}
\item \textbf{(Z)} Each irreducible closed subvariety of a torus has finitely many optimal subvarieties.
\item \textbf{(ZU)} For a fixed torus and a bound on the degree of the irreducible ambient set, the sum of degrees of its optimal subvarieties is uniformly bounded. Use the projective closure under \(x\mapsto[1:x_1:\cdots:x_h]\).
\item \textbf{(ZE)} A single terminating algorithm takes the torus dimension and equations of an irreducible closed variety over a number field and returns the complete finite list of its optimal subvarieties and their special closures by equations with exactly represented algebraic coefficients. Cardinality or degree bounds alone do not supply this list.
\end{itemize}
We assume these statements only where specified. For a reducible ambient set one may work inside each irreducible component.

The toric finiteness statement is given in \cite[Theorem~1.1, p.~1]{Ge}. For the relation with mixed Shimura varieties, take the datum with \(\GG\) acting by scalars on the vector group \(\Q(1)^h\), of weight \(-2\). On the connected quotient \(\C^h/\Z^h\) the maps \(z_i\mapsto e^{2\pi iz_i}\) send rational affine subspaces to torsion translates of subtori. See \cite[Proposition~2.17 and \S3.14, pp.~35 and 49]{Pink}.

The degree and listing assertions in \cite[Theorems~1.1 and 1.2, pp.~1--2]{EZP} concern a fixed projectively embedded complex mixed Shimura variety. The listing theorem requires a connected variety at congruence level, a locally closed embedding of the canonical model over algebraic numbers and equations over a number field. The fixed auxiliary data are discussed in \cite[\S6.3 and Proposition~6.8]{EZP}. We assume the algorithm in (ZE) uniformly in the torus dimension. A statement for each fixed embedded variety would not by itself give this uniform procedure. The works \cite{Ge,SC,EZP} are cited as public manuscripts. The labels (Z), (ZU), (ZE) and (SC) record the precise mathematical inputs used here. No claim is made that their full proofs have been independently verified in this work.

\Needspace{7\baselineskip}
\subsection{Effective enumeration in the power case}

\begin{proposition}[Computing candidate lists]\label{proposition:computing-candidate-lists}
Under (ZE) one can compute the exact finite list of triples with a nonzero row relation in Theorem~\ref{theorem:finiteness-of-exceptional-data} and decide which of them allow a multiplicative collision under \(\al\). For the data of Theorem~\ref{theorem:finiteness-for-a-fixed-arithmetic-progression} one can compute the pairs \((K,r)\) in that theorem.
\end{proposition}
\begin{proof}
Let $\Gamma\subset\Qa^\times$ have generators $g_1,\ldots,g_b$ and rank $\rho$ modulo roots of unity. For $a_i\in\Qa^\times$ define $Y$ in a torus by $G_j=g_j$ and $\sum_{i=1}^s a_i Z_i=1$. A nondegenerate solution $P$ with $Z_i(P)\in\Gamma$ has defect $\rho$. Let $X\subseteq Y$ be an irreducible closed subvariety of dimension $e$ containing $P$. The rank of the constants $g_j$ and the transcendence degree imply that the multiplicative rank of the coordinates is at least $\rho+e$.

In case of equality, extend a basis of the constant classes by $e$ coordinates, working over $\Q$ modulo torsion. Those $e$ coordinates form a transcendence basis, and each $Z_i$ is a constant times a monomial in them with rational exponents. Taking common-denominator roots as independent variables, the terms of $\sum_i a_iZ_i-1=0$ sum to zero separately for each exponent vector. If $e>0$, a basis coordinate gives a nonzero vector. Its vanishing subsum also vanishes at $P$, contradicting nondegeneracy. Every $X$ strictly containing $P$ therefore has defect greater than $\rho$, precisely the optimality of $P$ in $Y$.

The zero-dimensional optimal subvarieties supply candidates for the nondegenerate solutions. Standard unit group and ideal class group computations give generators of the $\Sigma$-unit group. In the final equation $\alpha^k=c$, a nontorsion $\alpha$ satisfies $|\alpha|\ne1$ at some place. Effective approximation at this place bounds \(k\), followed by an exact equality test. The proof of Theorem~\ref{theorem:finiteness-of-exceptional-data} thus gives a finite candidate list for \((t,W,m)\).

Enumerate the finitely many \(K\) visiting \(J\) and check admissibility exactly. Compute relations by taking the kernel of the finite valuation matrix of the terms, followed by the kernel in the free part of the unit group. Retain the triples with a nonzero row relation. For each retained system, apply the same calculation to the path products and use Theorem~\ref{theorem:criterion-for-a-multiplicative-collision}. The row test alone would not decide whether the paths collide.

For Theorem~\ref{theorem:finiteness-for-a-fixed-arithmetic-progression} the list is empty if \(t=0\). A zero row \(t+jW\) excludes only intervals visiting \(j\). Use the trace sums for the remaining rows \(|j|\le2\), enumerating rotations and missing positions with pairwise nontorsion base ratios. Include \(r<d\) and treat common directions separately. For each \(r\) check the central row first. A prime divisor of a nonzero central coefficient gives the endpoint bound in Theorem~\ref{theorem:finiteness-for-a-fixed-arithmetic-progression}. Test admissibility and minimality on the resulting finite lists.
\end{proof}

\subsection{Ratios and leaf multipliers}\label{sub:fixed}

Fix an integer \(k\ge2\) and nonzero algebraic numbers \(A_1,\ldots,A_k\). Form two additive expressions on disjoint nonempty index sets, using each selected index exactly once in total. Prune zero branches and concatenate chains as in Theorem~\ref{theorem:pruning-zero-branches}. We require all inputs, intermediate values and final outputs in the pruned expressions to be nonzero. At a node \(v\), let \(b_v\) and \(u_v\) denote the input and output of its chain. Thus
\[
 b_i=A_i\quad\text{at a leaf},\qquad b_v=u_l+u_r\quad\text{at a node with children }l,r.
\]

Use the rules \(\ir\subseteq\al\subseteq\rr\) of Section~\ref{sec:algebraic-evaluations-and-multiplicative-independence}. For all three we may write \([u_v]=\lambda_v[b_v]\), where \(\lambda_v\in\Q^\times\).

A collision occurs when the two outputs have the same nonzero value. It is minimal if the total number of leaves is least among all collisions for the given rule and input list. For any of the three rules, the final outputs at roots \(a,b\) can be made equal exactly when \(b_a^p/b_b^q\in\mu_\infty\) for some nonzero integers \(p,q\). Indeed, multiplying both exponents by the order of this root of unity gives equality by integer powers.

\Needspace{4.5\baselineskip}
\begin{theorem}[Finiteness for fixed inputs]\label{theorem:finiteness-for-fixed-inputs}
Assume (Z). We impose no bound on exponents or chain lengths at the nodes.
\begin{enumerate}
\item For each of \(\ir\) and \(\rr\), the ratios \(u_l/u_r\) at all additions in minimal collisions lie in a fixed finite set. Thus there are finitely many records of the leaf labels, the two binary tree shapes and the ratios at all additions, omitting the chains.
\item If \([A_1],\ldots,[A_k]\) are linearly independent, there is a finite set \(E(A)\subset\Q^\times\) such that every collision under \(\al\) or \(\rr\) has an addition for which all leaves \(i\) in one child branch satisfy \(\lambda_i\in E(A)\).
\end{enumerate}
Under (ZE) as well, finite candidate sets for both conclusions are computable. Some candidates may yield no collision.
\end{theorem}

\lead{Dimension calculation for both assertions}
For the fixed trees take as coordinates all inputs \(b_v\) and all nonroot outputs \(u_v\). Impose only the leaf inputs and the addition equations. The resulting subvariety \(Y\) of the torus is open in an affine linear space. Among irreducible closed \(X\subseteq Y\) through the point representing an actual evaluation \(P\), minimize the defect and then maximize the dimension. Thus \(X\) is optimal and \(\delta_X\le\delta_P\).

Let \(V_X\) be the \(\Q\)-span of the coordinate classes in
\((\C(X)^\times/\mu_\infty)\otimes_{\Z}\Q\).
Integral exponent relations are exactly the monomials with root-of-unity values, so \(\dim V_X=\dim\langle X\rangle\). Every coordinate monomial is regular and nonzero at \(P\), and its torsion relations persist there. Hence specialization gives a surjection \(V_X\to V_P\). With kernel \(L\) and \(d=\dim X\), we have
\[
 \dim L\le d,\qquad M_v=[u_v]-\lambda_v[b_v]\in L\quad(v\text{ a nonroot}).
\]
Write \(\lambda_v=p_v/q_v\), taking \(q_v=1\) under \(\ir\). Choose a basis of the span of the \(M_v\) from among them. Clear denominators to obtain representative monomials \(z_j\). Each \(u_v^{q_v}/b_v^{p_v}\) is algebraic over \(\C(z_j:j)\). Starting at the leaves and using the addition and power equations, we see that all coordinates are algebraic over this field. Indeed, once \(b_v\) is known, the monomial and \(b_v\) determine a nonzero integer power of \(u_v\), and addition determines the next input. Thus
\[
 d\le\dim\operatorname{span}_{\Q}\{M_v\}\le\dim L\le d.
\]
In particular, the \(M_v\) span \(L\), and the basis monomials form a transcendence basis.
\begin{proof}[Proof of Theorem~\ref{theorem:finiteness-for-fixed-inputs}\,(1)]
The group of coordinate monomials modulo its roots of unity is finitely generated and free abelian. Classes specializing to roots of unity at \(P\) form a subgroup of rank \(d\). Choose monomials \(z_1,\ldots,z_d\) representing an integral basis. The preceding calculation shows that these too form a transcendence basis. Set \(T_i=z_i/z_i(P)\). Every coordinate monomial \(M\) satisfies
\[
 M(P)\in\mu_\infty\quad\Longrightarrow\quad M=M(P)T^\alpha
       \quad\text{for some }\alpha\in\Z^d.
\]

Give \(\C(T)\) the monomial valuation \(\nu\) defined by lexicographic order on exponent vectors and extend it to an algebraic closure. Its value group lies in \(\Q^d\) and its residue field is \(\C\). Indeed, at least two terms of an algebraic relation attain the minimum valuation, so a positive multiple of each value lies in \(\Z^d\). The residue field is algebraic over the algebraically closed field \(\C\). Choose compatible rational powers of the \(T_i\). Let \(\operatorname{lc}(f)\) be the residue of \(fT^{-\nu(f)}\). This is multiplicative and \(\operatorname{lc}(M)=M(P)\) for \(M\) as above. If \(d=0\), all coordinates are already constant.

Take leading coefficients, starting at the leaves. The monomial \(M=u_v^{q_v}/b_v^{p_v}\) gives \(\operatorname{lc}(u_v)^{q_v}=M(P)\operatorname{lc}(b_v)^{p_v}\), with \(M(P)=1\) under \(\ir\). The root-of-unity factor in \(b_a^p/b_b^q\) is preserved as well. At each addition keep the term of lower valuation, or add the leading coefficients if the valuations agree. At the first cancellation, the two leading coefficients are opposite. Squaring them gives a smaller collision using only leaves of these two branches. If there is no cancellation but a term is discarded, concatenating the surviving chains also gives a smaller collision. Both contradict minimality.

Thus the two valuations agree and the leading coefficients never cancel. The leaves have constant inputs. Power steps preserve the form of a constant times a monomial with rational exponents. At additions, equal valuations mean equal exponent vectors, so the form persists and \(u_l/u_r\) is constant on \(X\). There are finitely many trees and optimal \(X\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem:finiteness-for-fixed-inputs}\,(2)]
A collision gives a multiplicative relation modulo roots of unity between the two root inputs. Whenever deleting a root leaves the remaining input classes \([b_v(P)]\) dependent, delete it and make its children, if any, new roots. Repeat until no such deletion is possible. If only leaves remained, this would contradict the independence of the inputs. Choose a root \(r\) with children. The remaining input classes are dependent, but omitting \(r\) makes them independent. Since every nonroot output class is a rational multiple of its input class, this independent set spans \(V_P\) for the remaining forest.

Apply the dimension calculation to this forest. With \(B=\operatorname{span}_{\Q}\{[b_w]:w\ne r\}\), we have \(V_X=B\oplus L\). Call a leaf \(i\) below \(r\) constrained if there is a relation
\begin{equation}
 \sum_{v\ \mathrm{nonroot}}c_v[u_v]=\sum_{w\ne r}d_w[b_w]\quad\text{in }V_X
 \label{eq:forest-relation}
\end{equation}
with \(c_i\ne0\). We claim that all leaves in at least one child branch of \(r\) are constrained.

Suppose otherwise. Pick unconstrained leaves \(i,j\) in the left and right branches of \(r\), respectively. Then \(M_i,M_j\) are independent modulo the span of the other \(M_v\), since the image of \([u_v]\) in \(V_X/B\) corresponds to \(M_v\). Extend the pair to a basis of \(L\) using the other \(M_v\), and denote the two corresponding monomials by \(x,y\). The monomials for all other \(M_v\) are algebraic over the field generated by the remaining basis variables over \(\C\).

Extend the derivations \(\partial_x,\partial_y\) on the transcendence basis to the function field. Write \(b_r=f+g\) with \(f,g\) the left and right child outputs. Then \(\partial_y f=\partial_x g=0\) and both \(\partial_x f,\partial_y g\) are nonzero. Indeed, at leaf \(i\), \(x\) is a constant times a nonzero integer power of \(u_i\). At every addition on the path to \(r\), only one summand depends on \(x\). At subsequent power steps the monomial representing \(M_v\) is independent of \(x\), so \(\partial_x u_v/u_v=\lambda_v\partial_x b_v/b_v\). The same argument applies on the right.

The \(\Q\)-linear map \([h]\mapsto\partial_y(\partial_x h/h)\) on multiplicative classes vanishes on \(B\) and on all \(M_v\). Each input other than \(b_r\) depends on at most one variable, and the mixed logarithmic derivatives of \(x,y\) vanish. Yet
\[
 \partial_y\left(\frac{\partial_x b_r}{b_r}\right)
   =-\frac{(\partial_x f)(\partial_y g)}{(f+g)^2}\ne0.
\]
This contradicts \(V_X=B\oplus L\). For each constrained leaf choose a relation \eqref{eq:forest-relation} with \(c_i\ne0\). At \(P\) it gives \(\lambda_i=d_i/c_i\) by independence of the input classes other than that of \(r\). Collect the nonzero ratios for every such leaf and each labeled forest, root \(r\) and optimal \(X\). This gives the required finite set.
\end{proof}

\lead{Effectivity}
For (1), test whether each child-output ratio is constant on each listed \(X\) and collect the constants. For (2), solve \eqref{eq:forest-relation} using the integral exponent relations of \(\langle X\rangle\). Given equations for \(X\) and its special closure, enumerate monomial relations until their rank reaches the codimension of the closure in the torus. No collision point \(P\) is needed.

\lead{Degree bounds}
Under the embedding \((x_1,\ldots,x_N)\mapsto[1:x_1:\cdots:x_N]\), \(Y\) has degree one. Under (ZU), write \(F_N(1)\) for a uniform bound on the sum of degrees of its optimal subvarieties in an \(N\)-dimensional torus. The two trees have \(2h-2\) nodes and \(2h-4\) nonroot outputs for \(h\) leaves in total. Joining the roots under a new root and counting ordered binary trees bounds the number of records in (1) by
\[
 \sum_{h=2}^k \frac{k!}{(k-h)!}\,\frac1h\binom{2h-2}{h-1}F_{4h-6}(1).
\]
The number of forest shapes and choices of \(r\) in (2) is also bounded in terms of \(k\). The bound uses (ZU), whereas the construction of candidate lists uses (ZE).

\subsection{Common powers and the primes of the input}

Fix \(n,t,W,K\) from a primitive admissible system in the power case with \(|K|\ge2\). Write the path products before taking the common power \(m\) as
\[
 B_s=\prod_{j\in J_s}(t+jW),\qquad X_s=B_s^m.
\]
Assume that the \(B_s\) are multiplicatively independent modulo roots of unity. By Corollary~\ref{corollary:independence-of-path-products}, this follows from algebraic multiplicative separation at any one admissible exponent. To apply Theorem~\ref{theorem:finiteness-for-fixed-inputs}\,(2) with fixed inputs, put \(A_s=B_s\) and incorporate the exponent \(m\) into the first operation at each leaf.

\Needspace{4.5\baselineskip}
\begin{corollary}[Restriction on the common exponent]\label{corollary:restriction-on-the-common-exponent}
Let \(S\) be the set of rational primes dividing \(\prod_{s\in K}|N_{E_n/\Q}(B_s)|\). For a positive integer \(a\), write \(a_{S'}=\prod_{p\notin S}p^{v_p(a)}\). Under the hypotheses of Theorem~\ref{theorem:finiteness-for-fixed-inputs} there is a finite set \(\mathcal N\) of positive integers such that every admissible exponent giving an algebraic additive collision satisfies
\[
 |m|_{S'}\mid N\qquad\text{for some }N\in\mathcal N.
\]
If the leaf chains after pruning use only integer powers, or if \(B_s^a\notin\Q\) for all \(s\in K\) and integers \(a\ge1\), then \(|m|\mid N\). In these restricted cases only finitely many \(m\) can give a collision.
\end{corollary}
\begin{proof}
First prune zero branches and concatenate the surviving chains as in Theorem~\ref{theorem:pruning-zero-branches}. All valuations at prime ideals outside \(S\) vanish from the leaf input through the end of its chain. The initial value \(B_s^m\) has this property, and integer powers and rational scaling modulo roots of unity preserve it. Extend the valuations to a number field containing the computed values as necessary.

For a tetration with base \(a\ne0,1\), let \(b,\exp(b\Log a)\) be consecutive levels. The Gelfond--Schneider theorem gives \(b\in\Q^\times\). Only primes in \(S\) can divide its denominator. Viewing each level as a power of the base and composing the chain gives a total leaf multiplier \(\lambda_s\in m\Z[S^{-1}]\setminus\{0\}\). For base \(1\) use the identity.

Take \(\mathcal N\) to consist of the absolute numerators of the reduced fractions in \(E(B)\) from Theorem~\ref{theorem:finiteness-for-fixed-inputs}\,(2). Some leaf has \(\lambda_s\in E(B)\), so comparing valuations at all primes outside \(S\) proves the first claim. With integer powers alone, \(\lambda_s\in m\Z\). If no positive power of any \(B_s\) is rational, the rational base required for a first tetration of height at least two is impossible. The same conclusion follows.
\end{proof}

\lead{Scope}
In general this argument does not bound the exponents of primes in \(S\). A minimal collision for \(\rr\) can differ from one for \(\al\). Deleting a branch may change the base, and the original tetration multiplier may become impossible to realize. A collision under \(\al\) implies that a minimal collision under \(\rr\) exists for the same input list. To reverse the implication one must check whether actual chains can produce the required radicals.

\section[Counting integer inputs]{Counting integer inputs by projection}\label{sec:counting-integer-pairs-by-projection}

A single input can have many witnesses with different exponents. We count the input once by projecting to the integer coordinates. The other coordinates of a witness have no height bound. We use two parameters for the integer and tower cases, and several coefficient coordinates for the cyclotomic case.

\Needspace{4.5\baselineskip}
\begin{lemma}[Lifting tangent directions]\label{lemma:lifting-tangent-directions}
In a polynomial system \(F(z,q)=0\) over \(\C\) of bounded size and degree, the \(z\)-projections of points at which some \(z\)-direction has no lift to the linearized equations lie on a nonzero polynomial of uniformly bounded degree.
\end{lemma}
\begin{proof}
Failure to lift is \(\rk J_{z,q}F>\rk J_qF\), a constructible condition. If a locally closed irreducible piece dominated \(z\)-space, at its generic point the \(z_i\) would be algebraically independent. Extend each \(\partial/\partial z_i\) to its function field and apply it to \(F=0\). This lifts all directions, contradicting the rank condition. To see uniformity, regard all coefficients as parameters. Over the function field of an irreducible parameter locus, the same proof shows that the closure of the bad projection in the product with \(z\)-space is proper. A polynomial vanishing there is nonzero in \(z\) outside a proper closed parameter subset, after clearing denominators. Noetherian induction on the remaining parameters gives finitely many bounds.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{theorem}[Projection to integer coordinates]\label{theorem:projection-to-two-integer-coordinates}
Fix a closed \(X\subseteq\GG^h\) and \(2\le k\le h\). Let \(S_B\) consist of the integer tuples in \([-B,B]^k\) occurring as the first \(k\) coordinates of a point \(P\in X\) with
\begin{equation}
       D_Y(P)\le k-1\quad\text{for every irreducible closed }Y
                   \text{ with } P\in Y\subseteq X .
 \label{eq:exceptional-fibres}
\end{equation}
Under (Z), \(|S_B|=o_X(B^k)\). Under (ZU), for any integer \(\nu\ge\max\{k,\dim X\}\),
\[
 |S_B|\ll_{h,\deg X,\nu} B^{k-\epsilon_{k,\nu}},\qquad
 \epsilon_{k,\nu}=\frac{1}{(\nu-k+1)(\nu+1)+2}.
\]
Here the degree bound includes the sum over components. For \(k=2\) we write \(\epsilon_\nu=\epsilon_{2,\nu}=1/(\nu^2+1)\).
\end{theorem}

\begin{proof}
We first record a dimension inequality.
For a point \(c\) in a chosen ambient variety, minimize \(\delta_H\) over irreducible closed \(H\) through \(c\), maximizing \(d_H\) among minimizers. Then \(H\) is optimal and \(D_H(c)\ge0\), by comparison with the point itself. If \(I\) is the closure of a monomial image of \(H\) and \(c_I\) is the image, then
\begin{equation}
                       e_I(c_I)\le d_I .
 \label{eq:image-rank}
\end{equation}
A component \(F\) of the fiber through \(c\) has \(d_F\ge d_H-d_I\), by pulling back a system of parameters at \(c_I\). The \(e_I\) independent new relations hold on \(F\), so \(r_F\le r_H-e_I\). By minimality \(\delta_H\le\delta_F\le\delta_H+d_I-e_I\), proving \eqref{eq:image-rank}.

\lead{A grid of parameter values}
Take \(B\) to be a positive integer. Let \(N=\nu-k+1\) and \(1\le M\le B/(2N)\) be integers. Draw independent uniform integers
\[
 b_1,\ldots,b_k\in[-2B,2B],\qquad y_1,\ldots,y_N\in[1,B/(NM)].
\]
Write \(T=(b,y)\). A direction is a matrix \(a\in\{1,\ldots,M\}^{k\times N}\). Put
\[
 x_i=b_i+\sum_{j=1}^N a_{ij}y_j,\qquad
 x(a)=(x_1,\ldots,x_k),\qquad \theta(T)=M^{-kN}\#\{a:x(a)\in S_B\}.
\]
For fixed \(y,a\), each point of \(S_B\) comes from a unique allowed \(b\). Hence
\begin{equation}
                   \mathbb E_T\theta(T)=|S_B|/(4B+1)^k.
 \label{eq:sampling}
\end{equation}
Choose one witness satisfying \eqref{eq:exceptional-fibres} per tuple. The proportion of \(T\) with a zero coordinate is \(O_k(1/B)\). Set these aside. Start with \(c=T\) and choose \(H\) by the same defect minimization in the torus of \(T\). At each stage write \(C\) for the list of coordinates on \(H\). The first \(k+N\) coordinates always record \(T\).

Given a direction \(a\) hitting \(S_B\), take its witness \(P\). In \(H\times X\) impose the \(k\) linear equations identifying the first \(k\) coordinates of the new point with \(x(a)\). In this incidence set choose a defect minimizer \(Z\) through \((c,P)\), with maximal dimension. Denote the closures of its two projections by \(H'\subseteq H\) and \(Y\subseteq X\). Make one of the following changes when possible.

\begin{enumerate}
\item If \(H'\subsetneq H\), choose a new minimizer through \(c\) in \(H'\). The dimension decreases, and \(D_H(c)\) cannot increase since the defect of the new minimizer is at least \(\delta_H\).
\item If \(H'=H\) and \(D_Z(c,P)<D_H(c)\), adjoin \(P\) to \(c\), replacing \(H\) by \(Z\). Here \(D\) decreases by at least one.
\end{enumerate}
Stop as soon as the projection to \(T\)-space ceases to be dominant. Under dominance the \(x_i\) are algebraically independent. In a change of the second kind both projection fields in \(\C(Z)\) contain \(\C(x_1,\ldots,x_k)\), so \(d_Z-d_H\le d_Y-k\le N-1\).

Thus \(d_H+N D_H(c)\) drops by at least one at each change preserving dominance. It starts at most \((N+1)(\nu+1)\) and stays at least \(\nu+1=k+N\) under dominance, since \(D_H(c)\ge0\). At most \(N(\nu+1)\) changes can preserve dominance. In particular all ambient dimensions in this procedure are bounded in terms of \(h,\nu\).

\lead{A direction with no change}
Assume that \(H\) still dominates \(T\)-space. If neither change applies, then
\(H'=H,\ D_Z\ge D_H,\ D_Y\le k-1\), with each quantity evaluated at the corresponding point.

In \(\C(Z)\) take a basis of \(V_H\cap V_Y\) and clear denominators. The resulting monomials in either coordinate list differ only by roots of unity. Write \(I\) for the closure of their image using the \(H\) list. The intersection of the two specialization kernels in \(V_Z\) has dimension \(e_I\), so \(e_Z\ge e_H+e_Y-e_I\).
The two subfields from the projections generate \(\C(Z)\) and both contain \(K_0=\C(I,x_1,\ldots,x_k)\). Consequently
\begin{equation}
 \trd_{\C}K_0\le d_H+d_Y-d_Z
 \le D_Y+e_I\le k-1+d_I.
 \label{eq:dimension}
\end{equation}
The last inequality uses \eqref{eq:image-rank} for the current \(H\). In particular \(d_I\le h\).

Let \(K_1=\C(H)\). Choose \(s=d_I\) coordinates of \(I\) forming a transcendence basis and write their logarithmic differentials as \(\omega_j=\sum_l q_{jl}\dl C_l\), where \(\dl f=\dd f/f\). These forms are independent. Extend them to a basis of \(\Omega_{K_0/\C}\) using \(\dd x_i\) for \(i\) in a subset \(U\) of the \(k\) indices. The other coordinates of \(I\) are algebraic over the chosen ones. By \eqref{eq:dimension} some index \(v\) is omitted, so
\begin{equation}
 \dd x_v=\sum_{i\in U} b'_i\,\dd x_i+\sum_{j=1}^s c_j\omega_j,\qquad b'_i,c_j\in K_0 .
 \label{eq:differentials}
\end{equation}
The forms on the right stay independent over \(K_1\) by separability.

Wedge \(\dd x_v\) with all the forms on the right and set the result equal to zero. Treat \(a,q\) as variables and expand the coefficient forms in a basis of their finite-dimensional \(\C\)-span. The number of coefficient forms is at most the number of monomials in the parameters of degree at most \(1+|U|+s\). This gives a polynomial system of size and degree bounded in terms of \(h,\nu\), independently of the monomial exponents.

Suppose every \(a\)-direction lifts to the linearization. Vary just \(a_{vi}\) at unit speed and denote the lifted variations by \(\dot q_{jl}\in\C\). Differentiating the wedge and using \eqref{eq:differentials} shows that \(\dd y_i-\sum_{j,l}c_j\dot q_{jl}\dl C_l\) lies in the span of the forms on the right. In \(\Omega_{K_1/K_0}\) this gives
\[
 \dd_{K_1/K_0} y_i=\sum_{j,l}c_j\dot q_{jl}\dl_{K_1/K_0} C_l.
\]

Thus \(y_i\) is algebraic over \(K_0\). Otherwise include \(y_i\) in a transcendence basis, keep the other basis elements constant, and take the trace down to the rational function field. Differentiating in \(y_i\) gives the extension degree on the left. On the right we have a linear combination of logarithmic derivatives of rational norms, tending to zero at infinity. This is impossible.

If every direction lifted, all \(y_i\) would be algebraic over \(K_0\). Yet \(x_1,\ldots,x_k,y_1,\ldots,y_N\) are algebraically independent by dominance and the invertible change from \(b,y\). This would give
\[
 \nu+1=N+k\le\trd_{\C}K_0\le d_Y\le\nu ,
\]
a contradiction. Apply Lemma~\ref{lemma:lifting-tangent-directions}, including the finitely many choices in \eqref{eq:differentials}. The number of directions with no change is \(O_{h,\nu}(M^{kN-1})\) by the elementary grid bound for a nonzero polynomial.

\lead{Averaging over directions}
Draw \(R=N(\nu+1)+1\) directions independently and uniformly, making each choice of variety using only the past and the current direction. As long as the projection to \(T\) remains dominant, the conditional probability of a change is at least
\[
                   u=(\theta(T)-C_{h,\nu}/M)_+,\qquad x_+=\max(x,0).
\]
Induction shows that with probability at least \(u^R\) the projection becomes nondominant at some stage, including possibly the first. Indeed a change at every step while dominance persists would exceed the deterministic limit.

Fix the sequence of directions instead. By (Z) the choices of the successive varieties form a finite list, independent of \(B\). Nondominance puts \(T\) in one of finitely many proper algebraic sets. For fixed \(M\) their proportion is \(o(1)\) by the grid bound, since every side grows with \(B\). With \(\nu\) and \(M\) fixed, this estimate is uniform over the finitely many direction sequences. Interchanging averages and using Jensen's inequality gives
\(\limsup_{B\to\infty}\mathbb E_T\theta(T)\le C_{h,\nu}/M\). Letting \(M\) tend to infinity proves Theorem~\ref{theorem:projection-to-two-integer-coordinates} by \eqref{eq:sampling}.

Under (ZU) the number and degrees of the candidate varieties for a fixed sequence are bounded independently of its entries. The operations are products, linear sections, irreducible components, projections and optimal subvarieties. For products use the two cylinders and B\'ezout. A linear projection does not increase the degree of the image closure. A proper projection is contained in a hypersurface of bounded degree, by a further generic projection to dimension one above its own. On a rectangular grid the fraction of zeros is at most degree divided by the shortest side length, by induction. Thus the exceptional fraction is \(O_{h,\nu}(M/B)\), with dependence also on the degree bound. We obtain
\[
 \mathbb E_T\theta(T)\ll M^{-1}+(M/B)^{1/R} .
\]
Choose \(M=\lfloor B^{1/(R+1)}\rfloor\). This proves the quantitative assertion.
\end{proof}

\subsection{Application to a pair of additive trees}\label{sub:trees}
Here \(k=2\) and the first two coordinates \(A,D\) are the parameters. In the tower case take \(b_j^0=A+jD\) and row outputs \(z_j\) as additional coordinates. The factor \(\omega\) of Proposition~\ref{proposition:common-direction-in-the-tower-case} is torsion. Use nonzero chain inputs and outputs \(b_v,u_v\) at all nodes. Impose \(b_j^0=A+jD\), leaving the \(z_j\) free at this stage. Impose the path products at the leaves, \(b_v=u_l+u_r\) at each sum and equality of root outputs. In the integer power case use the unpowered \(B_s(A,D)\) as inputs, omitting row coordinates and absorbing \(m\) into leaf multipliers. These are fixed varieties. At an actual point we have further relations
\begin{equation}
             [z_j]=\alpha_j[b_j^0],\qquad [u_v]=\lambda_v[b_v],
           \qquad \alpha_j,\lambda_v\in\Q^\times .
 \label{eq:collision-relations}
\end{equation}
For \(q\) leaves in total the coordinate count including \(A,D\) is \(4q-2+2\ell\) in the tower case and \(4q-2\) for powers.

If \eqref{eq:exceptional-fibres} fails, take \(Y\) through the point with \(D_Y(P)\ge2\). Then choose a maximal independent set of the monomials in \eqref{eq:collision-relations}, clearing denominators. Their classes lie in the specialization kernel. Fix their values at the point. A component through it has dimension at least \(d_Y-e_Y\ge2\). Every remaining monomial has a power constant there, so has its actual value. Given \(A,D\), all other coordinates have finitely many choices by recursion. Thus \(A,D\) are independent on this component. We have an identity over \(\overline{\C(A,D)}\) with the same rational multipliers and torsion constants. Theorem~\ref{theorem:projection-to-two-integer-coordinates} therefore applies whenever such identities are excluded, summing only over finitely many shapes and labels.

\lead{Removing free torus factors}
For the quantitative estimate one can take \(\nu=q\) in Theorem~\ref{theorem:projection-to-two-integer-coordinates}. First, \eqref{eq:exceptional-fibres} descends from \(X_0\times\GG^f\) to \(X_0\) under projection retaining the two parameters. Indeed for any \(Y_0\) through the projected point \(P_0\), its product \(Y\) with the free torus has \(\delta_Y=\delta_{Y_0}\), while \(r_P\ge r_{P_0}\). Thus \(D_{Y_0}(P_0)\le D_Y(P)\). Invertible monomial changes of coordinates and the deletion of redundant monomial coordinates preserve all these ranks and dimensions.

At each addition replace \((u_l,u_r,b_v)\) by
\[
    (x_v,y_v,c_v)=(u_l/u_r,b_v/u_r,u_r),\qquad y_v=1+x_v .
\]
In the defining variety, before imposing \eqref{eq:collision-relations}, the \(c_v\) are free. The common root output is also free. In the tower case the leaf inputs are monomials in the \(z_j\), so after deleting the former the \(z_j\) are free as well. What remains is the graph over \(A,D\) of the unpowered path products or the linear rows, together with \(q-2\) copies of \(y=1+x\) in the two-dimensional torus. Its dimension is \(2+(q-2)=q\). The same reduction works for forests obtained by deleting roots, with one copy for each remaining addition and no increase of dimension.

\section[Density for initial tetration]{Density for a common initial tetration}\label{sec:density-for-a-common-initial-tetration}

Fix \(n\) and a finite \(K\) with \(|K|\ge2\). In the coefficient box \(\|t\|_\infty,\|W\|_\infty\le B\), count an input pair once if some admissible chain of the specified kind works. A witness may use either binary operation and any two disjoint nonempty supports. Throughout the density results an algebraic evaluation includes every level of the initial chain.

\Needspace{4.5\baselineskip}
\begin{proposition}[The input count]\label{proposition:the-input-count}
Let \(H_{n,K}(B)\) count pairs that admit an algebraic initial tower chain. Put
\[
 c_p=\min\{p,\max\{0,\ell-p\}\},\qquad
 \delta_\ell=\prod_p\left(1-\frac{1+(p-1)c_p}{p^2}\right).
\]
Equivalently, \(\delta_\ell=(6/\pi^2)\prod_{p<\ell}(1-c_p/(p+1))>0\). Then
\[
 H_{n,K}(B)=2^{n-1}\delta_\ell(2B+1)^2+O_{n,K}(B\log B).
\]
At \(n=1\) the same count holds for every fixed nonzero power and for the union over all such powers.
\end{proposition}
\begin{proof}
By Proposition~\ref{proposition:common-direction-in-the-tower-case} it suffices to count pairs \((A,D)\) on a fixed cyclotomic line, with \(D\ne0\) and the \(|A+jD|>1\) pairwise coprime. The \(2^{n-1}\) roots of unity modulo sign give distinct lines, disjoint for \(D\ne0\). The coefficient box on each line is exactly \(|A|,|D|\le B\).

Modulo \(p\), two rows vanish together if \(A=D=0\), or if \(D\ne0\) and \(-A/D\) is a residue represented at least twice in \(J\). As \(J\) is an interval, the latter residues number \(c_p\). This gives the local factor. Each factor is positive, and for \(p\ge\ell\) it equals \(1-p^{-2}\).

Impose the conditions for \(p<\ell\) modulo \(M=\prod_{p<\ell}p\) by the Chinese remainder theorem. Use M\"obius inversion on common divisors of \(A,D\) coprime to \(M\). For a divisor \(b\le B\) the permitted residue classes after division by \(b\) are unchanged, and counting in the smaller box has error \(O_\ell(B/b+1)\). Summing these errors costs \(O_\ell(B\log B)\). The main series has tail \(O_\ell(B)\) after multiplication by the box size, since \(\sum_{b>B}b^{-2}=O(1/B)\). Removing \(D=0\) and the rows of value \(0,\pm1\) costs \(O_K(B)\). At the integer level the same coprimalities characterize every nonzero common power.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[Frequency of transfer between powers]\label{corollary:transfer-frequency}
Fix \(n=1,\ K\) and nonzero integers \(m,m'\) with \(m'\) even. Let \(e\) be the positive reduced denominator of \(m'/m\), and set
\[
 J_*=\bigcap_{s\in K}J_s,\qquad
 h_p=\#\{j\in J_*:\#\{i\in J:i\equiv j\bmod p\}=1\}.
\]
Among admissible pairs, the limiting proportion for which all the inclusions of Corollary~\ref{corollary:exact-integer-transfer} hold with \(S=K\) under \(\al\) is
\[
                        \prod_{p\mid e}\frac{h_p}{p+1-c_p}.
\]
For two even exponents, equality of the value sets on all supports has the same formula with the primes dividing either the numerator or the denominator of \(m'/m\). Under (SC) both conclusions also hold under \(\un\).
\end{corollary}
\begin{proof}
The transfer requires each prime \(p\mid e\) to divide every \(B_s\). A prime can divide at most one row, so that row must belong to \(J_*\). In the notation of Proposition~\ref{proposition:the-input-count} there are \((p-1)(p+1-c_p)\) admissible residue pairs modulo \(p\). Of these, \((p-1)h_p\) have \(D\ne0\bmod p\) and a zero row in \(J_*\). Adjoin the primes dividing \(e\) to the finite congruence conditions in that proof and divide the two densities. For equality impose the reverse transfer too.
\end{proof}

These proportions measure inclusion of value sets. They do not assert the existence of equal outputs on disjoint supports.

\Needspace{4.5\baselineskip}
\begin{theorem}[All initial tower chains]\label{theorem:all-initial-tower-chains}
The number of pairs admitting an algebraic initial tower chain is \(\asymp_{n,K}B^2\). Among these pairs the number admitting a collision for some such chain under \(\al\) is \(o_{n,K}(B^2)\) under (Z). Under (ZU) it is
\[
 O_{n,K}(B^{2-\epsilon_{|K|}}),\qquad
 \epsilon_{|K|}=\frac1{|K|^2+1}.
\]
Assuming (SC) as well, the same conclusions hold under \(\un\).
\end{theorem}

\subsection{Arithmetic of the row multipliers}\label{sub:scale}

By Proposition~\ref{proposition:common-direction-in-the-tower-case} take \(w_j=\omega(A+jD)\) and \(q_j=|A+jD|>1\) pairwise coprime. By Corollary~\ref{corollary:path-classes-and-short-intervals}, only \(\ell\ge4\) matters for the collision count. We retain \(\ell=3\) for the comparison of single leaves below. No prime \(p\le\ell/2\) can divide any row. Otherwise \(p\nmid D\), and the residue class \(-A/D\bmod p\) would occur at least twice in the interval. Write
\[
 g_i=\gcd_{p\mid q_i}v_p(q_i),\qquad u_i=q_i^{1/g_i}\in\Z_{>1},\qquad Q=\min_i u_i .
\]
The \(u_i\) are pairwise coprime. For \(\ell\ge4\), all are odd, \(Q\ge3\) and \(Q^2>\ell\).

\Needspace{4.5\baselineskip}
\begin{lemma}[Distinct magnitudes and nonvanishing interval sums]\label{lemma:distinct-magnitudes-and-nonvanishing-interval-sums}
The absolute multipliers of any admissible algebraic initial tower chain are distinct for \(\ell\ge3\). For \(\ell\ge4\) the interval sums are nonzero as well. Thus, in the respective ranges,
\begin{equation}
 |\alpha_i|\ne|\alpha_j|\ (i\ne j),\qquad
 \sum_{j=a}^b\alpha_j\ne0\quad([a,b]\cap\Z\subseteq J,\ a,b\in J,\ a\le b).
 \label{eq:interval-sums}
\end{equation}
\end{lemma}
\begin{proof}
At any stage use \(\alpha_i\) also for the current multiplier, starting at \(1\). Let \(M\) be the running product of the absolute values of ordinary power exponents. Then
\[
 |\alpha_i|=M u_i^{E_i},\qquad E_i\in\Z,\qquad E_i=0\ \text{initially}.
\]
Immediately before a tower of height \(h\ge2\) the base \(b_i\) is rational by Lemma~\ref{lemma:forms-of-algebraic-tetration}. It has magnitude \(u_i^{\pm N_i}\), with \(N_i=g_i M u_i^{E_i}\) a positive integer since the prime valuations of \(u_i\) have gcd one. Its preceding level \(T_{b_i}(h-1)\) is rational. It multiplies \(\alpha_i\), and \(E_i\) changes by an integer \(\Delta_i\) with \(|\Delta_i|\ge N_i\). More explicitly,
\[
 \Delta_i=\begin{cases}
      \pm N_i& h=2,\quad |b_i|=u_i^{\pm N_i},\\
      -N_i u_i^{N_i}&h=3,\quad b_i=-u_i^{N_i},\\
      N_i T_{b_i}(h-2)&h\ge3,\quad b_i=u_i^{N_i}.
 \end{cases}
\]
These exhaust the possibilities. The base cannot have magnitude one.

Let \(d_i=\max(-E_i,0)\), \(b'_i=u_i^{d_i}/\gcd(u_i^{d_i},g_i)\). Since \(b'_i\mid M\), \(N_i\ge M/b'_i\) and the \(b'_i\) are pairwise coprime,
\begin{equation}
                            N_iN_j\ge M \qquad(i\ne j).
 \label{eq:scale}
\end{equation}
When \(E_i\) first becomes negative, \(d_i\ge g_i\), since \(g_iMu_i^E-E\ge g_i\) for \(E\ge0\). The next tower therefore requires \(M\ge u_i^{g_i}/g_i\). As \(M\) never decreases, at every subsequent tower with \(E_i<0\) we have \(g_i\le\sqrt M\) for \(u_i\ge3\), and \(g_i\le2\sqrt M\) for \(u_i=2\). Here \(3^r\ge r^3\) and \(4\cdot2^r\ge r^3\) for integers \(r\ge1\), by checking \(r\le4\) and taking successive ratios.

Suppose \(E_i+\Delta_i=E_j+\Delta_j=0\) at the last tower. Then \(E_i,E_j<0\), since a nonnegative \(E\) gives \(|\Delta|\ge gMu^E>E\). Thus \(N_i\le d_i,\ N_j\le d_j\). Order the rows so that \(u_i\ge2,\ u_j\ge3\). By \eqref{eq:scale},
\[
  2^{d_i}3^{d_j}\le u_i^{d_i}u_j^{d_j}=\frac{g_ig_jM^2}{N_iN_j}\le2M^2\le2d_i^2d_j^2 .
\]
Yet the minima of \(2^r/r^2\) and \(3^r/r^2\) for positive integer \(r\) are \(8/9\) and \(9/4\), attained only at \(3\) and \(2\), respectively. Equality throughout forces \(M=6\) and \(g_j=\sqrt6\), impossible. Thus at most one final \(E_i\) vanishes. The coprimalities and the common scale \(M\) give distinct absolute multipliers.

For the interval assertion take \(\ell\ge4\). For later use, at every tower input with \(E_i<0\) we have
\[
 3^{d_i}\le u_i^{d_i}\le g_i M\le M^{3/2},\qquad d_i\le\sqrt M .
\]

\lead{Two sign classes}
Partition the rows by the sign of the first rational tower base \(\omega^k(A+jD)^k\). Within each class the multiplier signs always agree, and the signs of rational bases at the next tower agree as well. To see the latter assertion, write the rational preceding level in lowest terms. Both numerator and denominator are odd. At a negative base the principal logarithm contributes the phase \(e^{i\pi c/q}\) with \(c,q\) odd. If an intervening power \(a\) restores rationality, \(q\mid a\) and \(ac/q\) has the parity of \(a\). Positive bases stay positive until another signed base is required, and the sign of the preceding level follows from Lemma~\ref{lemma:forms-of-algebraic-tetration}. This proves the assertions by induction, allowing inversions.

Before a tower put \(x_i=|\alpha_i|\log q_i=N_i\log u_i\), \(\tau_i=x_i/\log Q\ge N_i\). A tower transforms
\[
 x_i'=x_i\exp(\pm F_h(x_i)),\qquad F_2(x)=x,\qquad
 F_{h+1}(x)=x\exp(F_h(x)).
\]
At height two the sign is positive for integer bases and negative for reciprocal magnitudes. Higher positive integer towers use the plus sign. A negative odd integer at height three uses the minus sign. Thus each class uses the same sign, and \(F_h(x)\ge x,\ F_h'(x)\ge1\) for \(x>0\).

\lead{When the two classes use different signs}
For any row \(i\) using the plus sign and \(j\) using the minus sign, we claim
\begin{equation}
 \frac{x_i'}{x_j'}\ \ge\ \frac{x_i}{x_j}e^{x_i+x_j}
               \ \ge\ Q^2\frac{\log q_i}{\log Q}.
 \label{eq:dominance}
\end{equation}
If \(E_i\ge0\) then \(g_i\le N_i\). Otherwise \(g_i\le\sqrt M\). Thus \(g_i\le N_i\sqrt{N_j}\) in either case by \eqref{eq:scale}. The function \(3^{z-1}/z\) increases for \(z\ge1\), and \(3^{N-1}\ge N^{3/2}\) for integers \(N\ge1\), by taking successive ratios. Thus \(Q^{\tau_j-1}/\tau_j\ge3^{N_j-1}/N_j\ge\sqrt{N_j}\), while \(Q^{\tau_i-1}\ge1\). Consequently
\[
 Q^{\tau_i+\tau_j-2} N_i\ \ge\ g_i \tau_j,
\]
which is exactly the second inequality in \eqref{eq:dominance} after substituting \(\log q_i=x_i g_i/N_i\).

We show that after the first split in \eqref{eq:dominance}, one of the two classes dominates the other at every subsequent stage. If \(i\) is in the larger class and \(j\) in the other, the invariant is
\[
 R=x_i/x_j\ge Q^2\log q_i/\log Q.
\]
An ordinary power preserves this ratio. Two plus signs preserve the inequality by monotonicity of \(F_h\). A fresh split gives \eqref{eq:dominance} again, possibly in the other direction.

With two minus signs, put \(z=\tau_j\). The two classes exchange roles, for
\[
 \frac{x'_j}{x'_i}\ge \frac{Q^{(R-1)z}}{R}
                    \ge Q^2\frac{\log q_j}{\log Q}.
\]
In fact \(g_j\le N_j\sqrt{N_i}\) gives
\(\log q_j/\log Q\le z\sqrt{N_i}\le\sqrt R\, z^{3/2}\).
For \(R\ge9,z\ge1\), one has \(3^{(R-1)z-2}\ge(Rz)^2\), by checking \((9,1)\) and differentiating the logarithm of the quotient in each variable. This proves the assertion. At the last step the larger class satisfies
\[
              |\alpha_i|/|\alpha_j|\ge Q^2\log q_j/\log Q>\ell .
\]
All rows in a class have the same multiplier sign. A single term of the larger class therefore dominates the sum of the absolute values in the other class. Every nonempty interval sum is nonzero.

\lead{If the classes never split}
One class alone gives the claim immediately. Otherwise the exponent \(k\) before the first tower is odd. A height of at least three either separates the classes or violates algebraicity. At height two the first tower makes the two signs of \(\alpha\) opposite. The opposite multiplier signs persist through common powers. The row values in exactly one class have modulus below one, since \(\log|b_i|=\alpha_i\log q_i\). Another tower would have to be of height two and would split the classes. There was consequently just one tower, of height two, and
\[
                  \alpha_j=c(A+jD)^k,\qquad c\in\Q^\times.
\]
For \(k<0\), a prime of one denominator occurs in no other denominator after removing \(c\). For \(k>0\), pair the opposite ends of the interval successively. The sum of each pair of odd powers has the sign of the midpoint of the progression on that interval. A lone middle term has the same sign. A zero midpoint would give a zero row or two equal absolute values. This proves \eqref{eq:interval-sums}.
\end{proof}

\subsection{Valuations on the function field}\label{sub:val}

The valuations below are taken in order, each subsequent one on the residue field of its predecessors. We extend to algebraic closures, using the valuation extension and composition facts in the Stacks Project, \href{https://stacks.math.columbia.edu/tag/00IA}{Tag 00IA} and \href{https://stacks.math.columbia.edu/tag/088Z}{Tag 088Z}. On an algebraic extension each new value has a positive multiple in the original value group, by comparing terms of least value in a polynomial relation. We may therefore use rational coordinates with lexicographic order. A prime valuation on the constants can first be extended by a Gauss valuation on a transcendence basis. All roots of unity have value zero.

Fix a valuation with two ordered coordinates and allow refinements by one more coordinate on the residue field.

\Needspace{4.5\baselineskip}
\begin{lemma}[Separation by successive valuations]\label{lemma:separation-by-successive-valuations}
For each group \(G\) fix \(v_G\in\Q^2\setminus\{0\}\) on a line distinct from those of the other groups. Suppose the first two valuation coordinates of the path input at \(s\in G\), before its node chain, form the pair \(\kappa_s v_G\), \(\kappa_s\in\Q^\times\). Suppose a refinement for \(G\) separates the third coordinates divided by \(\kappa_s\) within \(G\). One may choose this refinement separately for each group. Then disjoint additive trees with nonzero rational multipliers and arbitrary torsion factors cannot agree identically.
\end{lemma}
\begin{proof}
Each output has first two coordinates given by a nonzero multiple of one leaf vector below it. At the refinement for that leaf's group its third coordinate follows the same multiple. Prove these statements together. Unary steps multiply all coordinates by a common rational number. At a sum, unequal first pairs force the smaller pair to survive in every refinement. Equal pairs mean the two selected leaves are in the same group with equal normalized multipliers. They are different leaves by disjointness. The refinement for that group now selects a unique smaller value. This also excludes a vanishing sum. The same comparison separates the two final outputs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem:all-initial-tower-chains}]
Write \(A=Tz,\ D=T\). The \(\alpha_j\) from an actual point are fixed rational numbers in the identity of Section~\ref{sub:trees}. They do not vary with \(T,z\). Up to torsion the row functions are \((T(z+j))^{\alpha_j}\). First take the order at \(z=0\), then the order at \(T=0\) of the leading coefficient. The leaf pairs are
\[
                 (\alpha_0,H_s),\qquad H_s=\sum_{j\in J_s}\alpha_j .
\]
By \eqref{eq:interval-sums}, along either direction all the \(H_s\) are distinct, since differences are signed interval sums. A tie has exactly two endpoints \(r,-s\) with \(r,s>0\). For \(L=\max(r,s)=1\) there is no tie by \eqref{eq:interval-sums}. Otherwise choose \(L/2<p\le L\) prime, by Bertrand's postulate~\cite[pp.~180--181]{Nagura}, checking the smallest intervals directly. For \(a\in\{r,-s\}\) the residual leading coefficient is, up to torsion,
\[
                  \prod_{j\in J_a\setminus\{0\}} |j|^{\alpha_j}.
\]
Its \(p\)-adic value for the endpoint of larger absolute index (either one in a tie) is \(\alpha_p\) or \(\alpha_{-p}\). On the other side the value is zero or the opposite index's multiplier. These are different by \eqref{eq:interval-sums}. Lemma~\ref{lemma:separation-by-successive-valuations} thus excludes an identity over \(\overline{\C(T,z)}\) for every finite \(K\).

Proposition~\ref{proposition:the-input-count} supplies the denominator.

Section~\ref{sub:trees} and Theorem~\ref{theorem:projection-to-two-integer-coordinates} give the asserted bounds for addition, with only finitely many choices of labels, shapes and \(\omega\). The dimension after the reduction in Section~\ref{sub:trees} is at most \(|K|\). Proposition~\ref{proposition:common-direction-in-the-tower-case} excludes multiplication, and Theorem~\ref{theorem:reduction-to-algebraic-evaluations} yields the last assertion.
\end{proof}

\Needspace{10\baselineskip}
\section[Finiteness for a fixed progression]{Finiteness and decision for a fixed progression}\label{sec:finiteness-and-decision-for-a-fixed-progression}

\Needspace{4.5\baselineskip}
\begin{theorem}[Fixed progression]\label{theorem:fixed-progression}
Fix \(n,t,W\) as in Section~\ref{sec:cyclotomic-integers-and-admissibility}, with \(tR+WR=R\), and allow \(K\) to vary with \(|K|\ge2\). Under (Z), only finitely many endpoint sets and normalized algebraic tower chains can give an additive \(\rr\)-collision. Delete identity operations, combine consecutive powers and omit the terminal power. Under (Z) and (ZE) one can decide, separately for \(\ir\) and \(\rr\), the existence of a collision for either binary operation, allowing both types of algebraic initial chain.
\end{theorem}

\subsection{Uniformity in the row multipliers}

We first treat the tower case of Theorem~\ref{theorem:fixed-progression}. By Proposition~\ref{proposition:common-direction-in-the-tower-case} and Corollary~\ref{corollary:path-classes-and-short-intervals} we may assume \(\ell\ge4\), so we fix pairwise coprime odd integers \(q_j=|A+jD|>1\). The vectors \(x_j=[q_j]\) are independent. Put \(X_0=\operatorname{span}_{\Q}\{x_j\}\). First allow arbitrary \(\alpha_j\in\Q^\times\) and give each leaf the input class
\[
                         P_s=\sum_{j\in J_s}\alpha_j x_j .
\]
For each fixed vector \(\alpha\) admitting an additive \(\rr\)-collision take one with the fewest leaves over all disjoint supports in \(K\).

\Needspace{4.5\baselineskip}
\begin{lemma}[Uniform child ratios]\label{lemma:uniform-child-ratios}
Under (Z), all ratios \(\rho=u_l/u_r\) in all these minimal collisions belong to a single finite set \(\Omega\), independent of \(\alpha\). Under (ZE) a finite superset is computable.
\end{lemma}
\begin{proof}
For a pair of trees with \(b\) leaves in total take the \(\ell+3b-4\) torus coordinates \(Q_j\) fixed to \(q_j\), the output \(u_v\) at each node, and the input \(b_v\) at each internal node. Impose the sums and final equality. This variety is independent of \(\alpha\). Including the constant coordinates makes their classes available in the specialization calculation.

At the point of evaluation choose an optimal subvariety \(Y\) by minimizing defect and maximizing dimension. The specialization kernel has dimension at most \(d_Y\), by comparison with the point. It contains
\[
 M_s=[u_s]-\lambda_s\sum_{j\in J_s}\alpha_j[Q_j],
 \qquad M_v=[u_v]-\lambda_v[b_v]\quad(v\text{ internal}).
\]
Represent a maximal independent selection of these by monomials, clearing denominators. By recursion every coordinate is algebraic over the field they generate. There are therefore exactly \(d_Y\) of them, forming a transcendence basis.

Use the lexicographic valuation of Theorem~\ref{theorem:finiteness-for-fixed-inputs}\,(1), normalizing the basis monomials by their values at the point. Every monomial representing an \(M_v\) is a torsion factor times a rational monomial in the basis. Leading coefficients retain all required \(\rr\)-relations, including the given \(\alpha\). A first cancellation or a discarded branch gives a smaller \(\rr\)-collision, by changing a phase or composing multipliers. Neither is possible. At each sum the exponents of the two monomials agree, so the sum remains a constant times a rational monomial. The child ratio is constant on \(Y\). There are finitely many \(Y\) and labeled trees. Under (ZE) test constancy by elimination and collect the constants and their inverses.
\end{proof}

\lead{Minimality at each addition}
Put \(R=[\rho]\). Then \(R\ne0\), since otherwise the two children already give a collision. Also \([1+\rho]\notin\{0,R\}\), because one child could replace the sum and the output chain could be adjusted to preserve its value. For two leaf children \(R\in X_0\), but \([1+\rho]\notin X_0\) by Lemma~\ref{lemma:odd-rational-radicals} applied to \(-\rho,1+\rho\). All these reductions use the phases allowed by \(\rr\).

\Needspace{4.5\baselineskip}
\hyphenation{Lemma}
\begin{lemma}[Homogeneous conditions on the multipliers]\label{lemma:homogeneous-conditions-on-the-multipliers}
Under the hypotheses of Lemma~\ref{lemma:uniform-child-ratios}, every \(\alpha\) admitting a collision satisfies one of finitely many nonzero homogeneous rational equations of degree at most two.
\end{lemma}
\begin{proof}
At a sum of two leaves write \(R=rP_s+bP_t\), \(rb\ne0\). Express \(R\) in the basis \(x_j\). For endpoints on the same side take \(|s|>|t|\) and \(\epsilon=\operatorname{sgn}s\). If \(r+b\ne0\), the coefficients of \(x_0,x_\epsilon\) give a fixed ratio \(\alpha_0/\alpha_\epsilon\). If \(r+b=0\) and \(|s|-|t|\ge2\), two positions in the difference of the paths give a fixed ratio. On opposite sides, any side with radius at least two supplies two such positions. For the remaining opposite pair,
\[
       R_0/\alpha_0=R_1/\alpha_1+R_{-1}/\alpha_{-1},\qquad R_1R_{-1}\ne0 .
\]
Clearing denominators gives the assertion in these cases.

It remains to treat trees in which every sum of two leaves consists of consecutive endpoints on one side with \(r+b=0\). Orient the ratio as outer over inner, \(s=p+\operatorname{sgn}p\). Then \(R=d_s x_s,\ d_s=r\alpha_s\ne0\). Up to a nonzero rational scalar the sum has class
\[
         P_p+\alpha_s f_s,\qquad f_s=[1+\rho]/d_s\notin X_0 .
\]
Choose a lowest sum with at least three leaves beneath it, or the final comparison if neither tree has such a sum. The two child classes up to rescaling are \(A,B\), each a single \(P_p\) or a modified column as above. At least one column is modified, since the \(P_s\) are independent by endpoint elimination. At a sum \(R'=[\rho']\ne0\) is a linear combination of \(A,B\). At the final comparison \(A,B\) are proportional. Thus
\[
 R'\wedge A\wedge B=0\quad\text{or}\quad A\wedge B=0,
\]
respectively. Use coordinates in the finite rational span of the displayed vectors.

\lead{Nonzero coefficients}
For opposite sides the coefficients of \(\alpha_0\alpha_1,\alpha_0\alpha_{-1},\alpha_1\alpha_{-1}\) would force \(R'\) into all three pairwise planes of \(x_0,x_1,x_{-1}\), hence force \(R'=0\). At the final comparison just one of the three coefficients suffices.

For the same side put the nearer column first, with inner endpoint \(p\) and sign \(\epsilon\). Then \(D=B-A\) has no terms at \(0,\epsilon\). If \(A\) is modified, disjoint labels give two coefficients of \(D\) equal to \(x_s-f_s,x_{s+\epsilon}\). If \(A\) is single, \(B\) is modified with outer index \(t\), and two coefficients are \(x_{p+\epsilon},f_t\). In each case these two vectors are independent and each is independent of \(x_0,x_\epsilon\) together. For either coefficient \(D_j\), vanishing of the \(\alpha_0\alpha_j,\alpha_\epsilon\alpha_j\) terms in \(R'\wedge A\wedge D\) puts \(R'\) on its line. The two lines intersect only at zero. For \(A\wedge D\) one coefficient suffices. This proves the assertion. The rational coordinate calculations are effective by the ideal and unit group computations described below.
\end{proof}

\subsection{Bounding the initial chain}
\begin{proof}[Proof of Theorem~\ref{theorem:fixed-progression}]
Return to actual common tower chains. By the proof of Lemma~\ref{lemma:distinct-magnitudes-and-nonvanishing-interval-sums}, \(\alpha_i=\pm M u_i^{E_i}\). In one of the homogeneous equations of Lemma~\ref{lemma:homogeneous-conditions-on-the-multipliers} combine identical monomials, choose a minimal vanishing subsum and divide by a term in it. All variable ratios belong to the group of rational units supported on the primes dividing \(\prod_j q_j\), including both signs. The common \(M\) disappears by homogeneity. The nondegenerate unit equation theorem \cite[Theorem~1.1, p.~808]{ESS} leaves finitely many ratio vectors. Under (ZE) the argument of Proposition~\ref{proposition:computing-candidate-lists} enumerates candidates for them.

Two distinct monomials of the same degree differ in at least two exponent positions \(i,j\). Since the \(u_i\) are pairwise coprime, taking a prime divisor of each of \(u_i,u_j\) in the known ratio gives the two final integers \(E_i,E_j\). Indeed the valuation at \(p\mid u_i\) is \(E_i v_p(u_i)\) times the nonzero difference of the two monomial exponents at \(i\). Let \(H\ge1\) bound the absolute values of these two final integers.

\lead{Bounding the common scale}
Delete height-one operations, combine consecutive powers, and omit the final block of powers. In the notation of Lemma~\ref{lemma:distinct-magnitudes-and-nonvanishing-interval-sums} take \(M,E_i,N_i\) just before the last tower. Then \(N_i\le|\Delta_i|\le H+|E_i|\). For \(E_i\ge0\), \(N_i\ge2^{E_i}\ge2E_i\), hence \(N_i\le2H\). For \(E_i<0\), \(N_i\ge1\) gives \(|E_i|\le\log_2(g_iM)\). Apply both bounds also at \(j\). With \(g=\max(g_i,g_j)\), \eqref{eq:scale} gives
\[
 M\le (2H+\log_2(gM))^2 .
\]
Put \(A=2H+\lceil\log_2 g\rceil\) and take \(k_*\) least among the nonnegative integers with \(2^{k_*}>(A+k_*+1)^2\). Such an integer exists since \(2^k/(A+k+1)^2\) increases strictly to infinity for \(A\ge2\). If \(2^k\le M<2^{k+1}\), then \(2^k\le(A+k+1)^2\), so \(k<k_*\). Thus \(M_*=2^{k_*}\) bounds this scale and all earlier scales.

\lead{Bounding the number of operations}
Set \(L=\max\{H,\lceil\log_2(g M_*)\rceil\}\). At every tower input \(N_i\ge1\) implies \(E_i\ge-L\), and the same lower bound holds after the last tower. If \(E_i>L\), the next decrease gives \(E_i'\le E_i-2^{E_i}<-L\), while an increase leaves it above \(L\). Since the final value is bounded, \(|E_i|\le L\) throughout. Thus \(|\Delta_i|\le2L\), and the formulas in the proof of Lemma~\ref{lemma:distinct-magnitudes-and-nonvanishing-interval-sums} bound each height by \(2L+2\), since \(T_b(a)\ge a\) for integers \(b\ge2,\ a\ge1\).

During a run of constant \(M\), a decrease must end the run, since the next \(N_i\) would be at most \(N_i2^{-N_i}<1\). At most \(2L\) increases are possible per run. There are at most \(1+\lfloor\log_2 M_*\rfloor\) runs, since a change at least doubles \(M\). This gives at most \((2L+1)(1+\lfloor\log_2 M_*\rfloor)\) towers of height at least two. Each intervening power has magnitude at most \(M_*\), with both signs allowed. These bounds give a finite list of normalized initial chains.

\lead{Finiteness of the outer choices}
By Proposition~\ref{proposition:common-direction-in-the-tower-case}, any algebraic tower system with \(|K|\ge2\) admits the ordinary power \(1\) on the same rows. Theorem~\ref{theorem:finiteness-for-a-fixed-arithmetic-progression} leaves finitely many such \(K\). For each, Lemma~\ref{lemma:uniform-child-ratios}, Lemma~\ref{lemma:homogeneous-conditions-on-the-multipliers} and the bounds above under (Z) give finitely many normalized common chains necessary for any additive collision even under \(\rr\). On these progressions deleting a terminal power preserves admissibility. Indeed the outputs before it have classes \(\alpha_i[q_i]\) with nonzero multipliers, are distinct and have a positive power equal to a signed integer power of \(w_i\), by clearing the torsion. The test uses one monomial per row and exactly the original prime divisors. This proves finiteness in Theorem~\ref{theorem:fixed-progression}.

For the power case Theorem~\ref{theorem:finiteness-for-a-fixed-arithmetic-progression} and Corollary~\ref{corollary:minimal-admissible-exponents} give a finite list of minimal admissible powers and endpoint sets. Proposition~\ref{proposition:common-terminal-powers} absorbs a terminal power into the leaf chains under all three algebraic rules. Under (Z) and (ZE) the lists are effective by the preceding argument and Proposition~\ref{proposition:computing-candidate-lists}. To check a candidate initial chain exactly, use Lemma~\ref{lemma:forms-of-algebraic-tetration} at each tower, testing rationality and using the prescribed rational powers with their principal phases. On a common direction, choose a valuation \(v\) above any \(p\mid q_i\) in a field containing \(z_i\). Then \(\alpha_i=v(z_i)/v(q_i)\). Compute \(e_i\) by the least-exponent formula in Section~\ref{sec:algebraic-evaluations-and-multiplicative-independence}.

\lead{A finite procedure for the trees}
At each fixed algebraic input list Theorem~\ref{theorem:finiteness-for-fixed-inputs}\,(1) supplies a finite candidate set of child ratios for minimal collisions under either \(\ir\) or \(\rr\). Enumerate disjoint nonempty labeled supports, tree shapes and such ratios \(\rho_v\ne-1\). Write \(A_v=[b_v]\), beginning with the given leaves. At an addition solve
\[
          [\rho_v]=\lambda_l A_l-\lambda_r A_r,\qquad
          A_v=\lambda_r A_r+[1+\rho_v] .
\]
If the two classes are both zero or nonzero and proportional, the two children already give a smaller collision. Skip this choice. Otherwise the nonzero child classes are independent, and their multipliers are determined uniquely. Reject an inconsistent system or a forced zero multiplier.

For \(\rr\) a zero-class child may take any nonzero rational multiplier. The torsion phases realize exactly the proposed ratio, since the class equality leaves only a root of unity to adjust. For \(\ir\) require integral multipliers and check the actual ratio by exponentiation. A zero-class input is torsion, so enumerate its finitely many powers, using a nonzero representative for every residue. Keep the exact sum for the next step. In both rules the final test is that the two root inputs have nonzero proportional classes or both classes zero. This is necessary and sufficient by the root criterion in Section~\ref{sub:fixed}.

Class relations of finitely many algebraic numbers are computable by ideal factorizations and unit group calculations in a common number field. Multiplication uses ordinary linear dependence of leaf classes, splitting a relation into two nonempty supports when it has at least two terms. In the present systems leaf classes are nonzero by Lemma~\ref{lemma:nonunits-and-the-coefficient-test} in the power case and Proposition~\ref{proposition:common-direction-in-the-tower-case} in the tower case. The procedure decides each binary operation for \(\ir,\rr\). The two rules bound \(\al\) from below and above.
\end{proof}

\Needspace{7\baselineskip}
\subsection{A chain between two prescribed values}

\begin{proposition}[Deciding a prescribed unary transition]\label{proposition:prescribed-chain}
Given \(x,y\in\Qa^\times\), one can decide unconditionally whether a chain under \(\al\) sends \(x\) to \(y\). Under (SC) the same test decides this question for \(\un\).
\end{proposition}
\begin{proof}
Both target and source are nonzero, so all heights must be positive. Test integer powers first. For nontorsion \(x\) some absolute value has \(|x|_v\ne1\), by the argument of Lemma~\ref{lemma:nonunits-and-the-coefficient-test}. This bounds the possible exponent effectively by comparing absolute values, and one tests equality exactly. For torsion \(x\) the test is finite and exhaustive, since a rational tower base must then be \(1\) or \(-1\).

Some \(x^d\), \(d\ge1\) integral, is rational exactly when every conjugate divided by \(x\) is torsion. The least such exponent \(d\) is the lcm of the orders of these ratios. These tests are effective by cyclotomic polynomials. If no \(d\) exists, no tower of height at least two can occur. Otherwise every chain using such a tower factors through \(b=x^d\), since its first tower base is rational. Write
\[
 b=\pm u^g,\qquad u=C/D>1,\qquad C,D\in\Z_{>0},\quad
 \gcd(C,D)=1,\quad g\in\Z\setminus\{0\},
\]
with the prime valuations of \(u\) having gcd one. Require \(|y|=u^r\), \(r\in\Q^\times\). Apply the same rational-power test to \(|y|\) and compare prime valuations. In particular \(u^s\) is rational exactly when \(s\) is integral, for \(s\in\Q\).

For \(b<0\) use the block argument of Proposition~\ref{proposition:real-integer-power}. A negative output is an odd power of \(b\), and the positive outputs are exactly those obtainable from \(b^2\). For nonreal \(y\) require \(y/|y|=e^{i\pi c}\) with \(c\in\Q\), \(0<|c|<1\). The last tower must start at \(b^k\) with \(k\) odd. If \(v\) is its preceding level and \(h\) the following integer exponent, then
\[
          hv=r/(gk)\in c+2\Z,\qquad |k|\le |r/(gc)|.
\]
For each candidate \(k\), test height two and, for a negative integer base, height three. These suffice by Lemma~\ref{lemma:forms-of-algebraic-tetration}. Check the congruence and \(r/(gkv)\in\Z\) exactly.

It remains to treat \(b=u^g>0\), replacing \(g\) by \(2g\) in the positive-output case just reduced. Require \(y>0\). If \(D=1\), apply Proposition~\ref{proposition:real-integer-power}. If \(D>1\), no rational base \(u^s\), \(s\ne0\), is an integer. Hence the possible blocks on the exponent are
\[
                   s\longmapsto sh\quad\text{or}\quad
                   s\longmapsto sh\,u^s,\qquad h\in\Z\setminus\{0\}.
\]
Here \(s\) is integral at each boundary before the last output, and the second block uses height two. The absolute reduced numerator never decreases. In the second block it is at least \(\min(C,D)^{|s|}>|s|\). Thus if \(r=A/B\) in lowest terms, use the finite graph of integers \(0<|s|\le|A|\) with \(r\) added as a terminal vertex. Each edge is an integer-ratio test in the displayed formulas. Reachability from \(g\) is equivalent to the desired transition. The claim for \(\un\) follows from Lemma~\ref{lemma:no-return-in-a-unary-chain}.
\end{proof}

The remaining difficulty for trees is that the intermediate values are not prescribed. At the minimum leaf count for \(\rr\), the ratios suffice to control their phases.

\Needspace{7\baselineskip}
\subsection{Realizing a minimal record by algebraic chains}

\begin{proposition}[Realization at the minimum leaf count]\label{proposition:minimal-realization}
For a fixed list of nonzero algebraic inputs, assume (Z) and (ZE). If an additive collision under \(\rr\) exists, let \(h\) be its minimum number of leaves. One can decide whether an additive collision under \(\al\) uses \(h\) leaves.
\end{proposition}
\begin{proof}
The finite procedure at the end of the proof of Theorem~\ref{theorem:fixed-progression} applies to the fixed list and supplies \(h\) by searching in order of leaf count. Enumerate the finite candidate records in Theorem~\ref{theorem:finiteness-for-fixed-inputs}\,(1) with this many leaves. An \(\al\)-collision of size \(h\) is automatically minimal under \(\rr\). Thus the previous linear systems determine each node input class and the multiplier of each nonroot with nonzero input class. It remains to test the phases for each record. For positive real inputs all surviving intermediate values are positive. The forced rational powers give unique positive candidates, testable by Proposition~\ref{proposition:prescribed-chain}, and an input \(1\) stays \(1\).

\lead{Families of phases}
In general we keep finite unions of sets of the form
\[
       a\exp(i\pi c/N),\qquad a\in\Qa^\times,\quad c\in\Q,\qquad
       N=\prod_{p\in S}p^{e_p}.
\]
Here \(S\) is a finite set of primes. Such a set of values has a single class modulo roots of unity. Each \(e_p\) independently ranges over an effectively given ultimately periodic subset of \(\Z_{\ge0}\), a finite set together with finitely many arithmetic progressions. One can enlarge \(S\) by inserting zero exponents. A fixed value uses \(c=0\).

For later use, the order of
\[
       \xi_N=\exp\big(i\pi(A+B/N)/Q\big),\qquad
                  A,B\in\Z,\quad Q\in\Z_{>0},
\]
is \(2QN/\gcd(AN+B,2QN)\). If \(B=0\) this is constant. Otherwise the gcd divides \(2Q|B|\), so it is determined by \(N\bmod 2Q|B|\). Since powers of a fixed integer are eventually periodic modulo any fixed modulus, we can split into finitely many families with the gcd fixed. Include the primes dividing \(2Q|B|\) if \(B\ne0\), or the constant order otherwise, with parameter exponent zero where absent. Each valuation of the order is then constant or \(e_p\) plus a constant. Thus we can impose divisibility of one such order by another and project to either parameter. For each prime the condition is a constant bound or a comparison of two exponents up to a fixed shift. Existentially eliminating one exponent uses the minimum or supremum of its permitted set for an inequality, and a translation for equality. All resulting sets are effectively ultimately periodic. The same applies to \(\xi_N^k=1\) or \(-1\) with \(|k|\) a second parameter. For \(1\) require the order to divide \(k\). For \(-1\) require the odd part to divide \(k\) and the order's \(2\)-adic valuation to equal \(1+v_2(k)\).

\lead{A chain of prescribed multiplier}
Let the input run over one family of nonzero class and let its required multiplier be \(\lambda\in\Q^\times\). Include its ordinary power when \(\lambda\) is integral. For a tower of height at least two we need some positive integer power of the input to be rational, an effective condition on \(a\) alone. In this case write the input as \(x=u^g\xi_N\) with \(u=C/D>1\) a primitive rational as in Proposition~\ref{proposition:prescribed-chain}, \(g\in\Q^\times\), and \(\xi_N\) as above. The required modulus is \(u^{g\lambda}\).

By the block argument, a negative real output is already an integer power of \(x\). For a positive output beyond the ordinary powers, test whether a positive rational \(x^k=u^s\), \(s=gk\in\Z\setminus\{0\}\), can be sent to \(u^{g\lambda}\). Here \(k\) is a nonzero integer and \(\xi_N^k=1\). Indeed if no tower has a positive base then the negative-base blocks giving real outputs reduce to integer powers. Otherwise the first positive tower base is an integer power of \(x\) by the same argument. If \(D>1\), the numerator bound of Proposition~\ref{proposition:prescribed-chain} bounds \(|s|\) by the absolute reduced numerator of \(g\lambda\), so test the finitely many \(k\). For \(D=1\) the condition is \(\lambda/k\in\Z[1/u]\), by Proposition~\ref{proposition:real-integer-power}. Thus \(|k|\) is supported on primes of \(u\) and the numerator of \(\lambda\), with ordinary valuation bounds outside the primes of \(u\). The integrality of \(gk\) gives further valuation bounds.

For nonreal outputs using a tower the last tower starts at a negative rational \(x^k=-u^s\), \(s=gk\in\Z\setminus\{0\}\), so \(\xi_N^k=-1\). If \(v\) is the preceding level then the conditions and output are
\[
          \lambda/(kv)\in\Z,\qquad \lambda/k\notin\Z,\qquad
          u^{g\lambda}\exp(i\pi\lambda/k).
\]
Conversely these conditions suffice by applying \(P_k\), the tower and the indicated integer power. When \(D>1\), only height two is possible, and the same numerator bound applies by taking absolute values. For \(D=1\), height two with \(s<0\) and height three with \(s>0\) require, respectively,
\[
     \lambda u^{|s|}/k\in\Z,\qquad
     \lambda u^{s u^s}/k\in\Z .
\]
Height two with \(s>0\) gives a real output. Outside the primes of \(u\) the tests again impose just valuation bounds on \(k\). At primes of \(u\) both displayed integrality tests hold automatically for all sufficiently large \(|k|\), with an effective threshold since \(v_p(k)\le\log_2|k|\) and \(|s|=|g|\,|k|\). Treat the two signs separately and test the finitely many small values directly. Removing any finite set of exponent tuples preserves the finite-union form. The order test above eliminates \(N\), leaving a finite union of the required families indexed by \(|k|\).

\lead{Imposing ratios}
For two families the prescribed ratio reduces, after a torsion test on the constants, to
\[
                   c_1/N_1-c_2/N_2=w\pmod {2\Z},\qquad w\in\Q .
\]
Only finitely many lifts of the right side are possible. For a nonzero lift at least one nonzero summand has magnitude at least half its absolute value. Enumerate that denominator and solve for the other. For a zero lift with nonzero coefficients, the quotient \(N_1/N_2\) is prescribed, giving fixed differences of prime exponents. A zero coefficient is immediate. These tests retain precisely the possible right-child outputs. If one child input is torsion, the other has nonzero class by minimality. The ratio prescribes the torsion output in terms of the other child. Test that its constant factor is torsion. This output must have order dividing the order of the torsion input, since towers on rational roots of unity add nothing to integer powers. Apply the order test above. When the right input is torsion, divide the surviving left outputs by \(\rho\) to recover the right outputs. The child supports are disjoint, so the two choices may be made independently before imposing the ratio. Finally multiply the right-child output by \(1+\rho\) to obtain the parent input family.

Induction now computes the possible input families at both roots. Check nonemptiness and the root criterion of Section~\ref{sub:fixed}. Every record passing the tests gives an actual \(\al\)-collision.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[Short lists in a common direction]\label{corollary:four-realization}
Under (Z) and (ZE), fix a primitive progression in a common direction, including the integer level. For either operation one can decide whether an admissible algebraic initial chain and a set of at most four endpoints give a collision under \(\al\). One may also prescribe the endpoint set, still testing arbitrary disjoint supports within it.
\end{corollary}
\begin{proof}
Use the finite outer choices of Theorem~\ref{theorem:fixed-progression} and the same multiplicative test. By Proposition~\ref{proposition:three-surviving-leaves} an additive \(\rr\)-collision needs at least four leaves. Thus any algebraic collision in the stated range would be minimal under \(\rr\), and Proposition~\ref{proposition:minimal-realization} applies.
\end{proof}

A negative decision at the minimum leaf count for \(\rr\) does not, for longer input lists, exclude an \(\al\)-collision using more leaves.

\section{Reducing chains before and after path products}\label{sec:nodebounds}

The common chain acts on each row. The leaf chain acts on the entire product
\[
 X_s(C)=\prod_{j\in J_s}C(w_j).
\]
This order of evaluation leads to two different bounds. At an individual node two tetrations suffice in algebraic evaluations. For the common chain there is no uniform height bound for reproducing the leaf values, even on a fixed progression. Throughout this section \(T(h)\) denotes the map \(x\mapsto T_x(h)\). We count only tetrations with \(h\ge2\).

\subsection{A sharp bound at an individual node}

\Needspace{4.5\baselineskip}
\begin{theorem}[Unary chains at a node]\label{thm:nodechains}
Let \(x,y\) be nonzero algebraic numbers. If an \(\al\)-chain sends \(x\) to \(y\), one of the following chains does so. All the exponents below are nonzero integers.
\[
\begin{gathered}
 P_c,\qquad P_c\circ T(2)\circ P_a,\qquad P_c\circ T(3)\circ P_a,\\
 P_c\circ T(2)\circ P_b\circ T(2)\circ P_a.
\end{gathered}
\]
In the last form both tower bases may be taken positive and rational. In the height-three form the base can be taken to be a negative integer. Both the bound of two tetrations and the bound of three on their heights are sharp, even at leaves of admissible systems. Under (SC) the assertion for prescribed algebraic \(x,y\) holds under \(\un\).
\end{theorem}
\begin{proof}
Group each tower with all powers up to the next tower or the end. Every tower base is rational by Lemma~\ref{lemma:forms-of-algebraic-tetration}. At a negative base \(b\), a block with preceding level \(v\) and following exponent \(c\) gives \(\exp(cv\Log b)\). If this is real then \(cv\in\Z\), so the whole block is an integer power. Thus we can replace every nonfinal negative block by an integer power. A positive base stays positive. A negative block giving a nonreal output must be the last one. All earlier operations then reduce to powers, and the last tower has height two or three. At a positive integer base the tower itself is an integer power.

\lead{Positive rational bases}
It remains to treat a chain whose first remaining tower has a positive rational base. This base is an integer power of \(x\). If the base is one, powers alone suffice. Otherwise write it as \(u^g\). Take \(u=C/D>1\) with coprime positive integers \(C,D\), the gcd of the nonzero prime valuations of \(u\) equal to one, and \(g\in\Z\setminus\{0\}\). For \(D=1\), the construction in Proposition~\ref{proposition:real-integer-power} uses a single height-two tower.

Let \(D>1\). Then \(u^s\) with \(s\in\Q^\times\) is rational exactly when \(s\) is integral, and in that event it is never an integer. Thus only height two is available. For a positive integer \(a\) write \(a_{D'}\) for its largest divisor coprime to \(D\), and similarly for \(C\). Put \(d=|g|\). The exponents \(s\ne0\) of all rational values \(u^s\) reachable from \(u^g\) are precisely the integer multiples of one or more of
\[
 d,\qquad d_{D'}C^d,\qquad d_{C'}D^d.
\]
Indeed, for \(s>0\) the integral results of a block on the exponent, \(s\mapsto sh(C/D)^s\) with \(h\in\Z\setminus\{0\}\), are all nonzero multiples of \(s_{D'}C^s\). This follows by clearing the denominator, since the part of \(s\) supported on primes of \(D\) divides \(D^s\). For \(s<0\) interchange \(C,D\) and use \(|s|\). Starting at \(\pm d\) gives the three asserted families in at most one tower.

For closure, take \(s>0\) in these families. If \(d\mid s\) or \(d_{D'}C^d\mid s\), then \(d_{D'}C^d\mid s_{D'}C^s\). In the remaining case \(d_{C'}D^d\mid s\). All prime powers of \(d\) away from \(CD\) survive in \(s_{D'}\). Also \(s\ge D^d\ge 2d\), so \(C^{s-d}\) contains the entire part of \(d\) supported on \(C\). The same divisibility follows. Negative \(s\) gives the symmetric assertion. Ordinary powers preserve the union. Consequently the last rational base can be reached with at most one tower. A final tower suffices for the output, including a fractional exponent.

\lead{Necessity of height three}
For every integer \(b\le-2\), put \(v=b^b\). The number \(T_b(3)=\exp(v\Log b)\) is nonreal. In a chain from \(b\) using only height two, the final tower producing this output would have base \(b^a<0\) with odd \(a\), followed by \(P_c\). Comparing the modulus and the phase gives
\[
 acb^a=v,\qquad cb^a-v\in2\Z.
\]
Since \(|v/a-v|\le 2|v|<2\), these conditions force \(v/a=v\), whence \(a=1\) and \(c=v/b\notin\Z\).

\lead{Necessity of two towers}
We give a family for every \(\ell\ge3\). Take \(K=\{1,\ldots,\ell-1\}\) at \(n=1\). By Dirichlet's theorem~\cite{Sutherland} choose an odd prime \(p\equiv 1\) modulo the product of all primes less than \(\ell\). Choose an integer \(U>p\) congruent to \(-1\bmod p(p-1)\), and set
\[
 w_0=-p,\qquad w_1=U^p,\qquad W=U^p+p.
\]
The progression is primitive. Every prime less than \(\ell\) divides \(W\), so no two rows have a common prime divisor. All magnitudes exceed one. With initial \(P_1\), the first leaf is a negative integer as required above. With initial \(T(2)\), Proposition~\ref{proposition:common-direction-in-the-tower-case} gives admissibility. Put \(C=U^{U^p}\), \(u=C/p\) and \(L=2C^{2p}\). Then the first leaf and a chain at that leaf satisfy
\[
 X_1=-u^p\xrightarrow{P_2}u^{2p}\xrightarrow{T(2)}u^{2p\,u^{2p}}
 \xrightarrow{P_{p^{2p-1}}}u^L\xrightarrow{T(2)}u^{Lu^L}.
\]
The final exponent has reduced denominator \(p^L\). Thus powers alone cannot suffice. A negative base giving a real output would reduce the block to an integer power. A single tower must therefore have height two and start at \(u^s\), with \(2p\mid s\). It would require
\[
 Lu^L=shu^s,\qquad h\in\Z\setminus\{0\}.
\]
At \(p\) the identity gives \(s-L=v_p(sh)>0\), since \(p\mid s\). For \(q\mid C\) it gives \(v_q(sh)=(L+2p-s)v_q(C)\ge0\), since \(C\) is odd. As \(L\equiv 2\bmod 2p\), the only multiple of \(2p\) in this interval is \(s=2(C^{2p}+p-1)\). Put \(R=C^{2p}+p-1\). This odd integer is prime to \(C\), since \(U\equiv-1\bmod p-1\). Also \(C\equiv-1\bmod p\) gives \(R\equiv p\bmod p^2\). Thus \(R>p\) has a prime divisor outside \(2Cp\), impossible in the displayed identity.

The unrestricted assertion follows from Lemma~\ref{lemma:no-return-in-a-unary-chain}.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[A restriction equivalent to separation]\label{cor:nodeforms}
For each fixed algebraic initial chain, separation under \(\al\) is equivalent to separation under \(\al\) on pruned trees using only the four node forms of Theorem~\ref{thm:nodechains}. Under (SC) the same restricted test is equivalent to separation under \(\un\).
\end{corollary}
\begin{proof}
Prune zero branches. Replace each chain at its actual input while retaining its exact output. Induction from the leaves preserves all surviving supports, the operation and the two root values. For \(\un\) first apply Theorem~\ref{theorem:reduction-to-algebraic-evaluations}, which need not retain the original witnesses.
\end{proof}

\subsection{Transferring the values on every support}

For the rest of this section fix \(n,t,W,K\) with \(|K|\ge2\). Write \(C\preceq D\) if a chain at each leaf can send \(X_s(C)\) to \(X_s(D)\) under \(\al\), allowing a different chain for each \(s\). Both initial chains must be admissible and algebraic throughout. For either binary operation this means exactly that the value sets with \(D\) are contained in those with \(C\) on every nonempty support. Necessity follows by using \(P_1\) on singletons, and sufficiency by prepending the required chains. This is a preorder. In particular \(C\preceq P_a\circ C\) whenever both are admitted. Under (SC), Lemma~\ref{lemma:no-return-in-a-unary-chain} gives the same test for inclusion under \(\un\).

\Needspace{4.5\baselineskip}
\begin{theorem}[Comparing two initial chains]\label{thm:comparechains}
Suppose the progression admits an algebraic initial tower chain. Use \(q_i=u_i^{g_i}\) and \(|\alpha_i(C)|=M(C)u_i^{E_i(C)}\) as in Section~\ref{sub:scale}, with \(E_i=0\) for an ordinary power.
\begin{enumerate}
\item At each single endpoint, the nonzero values from any admissible algebraic initial tower chain and any admissible ordinary initial power are disjoint, even under \(\rr\). The assertion holds under \(\un\) assuming (SC).
\item The two path classes are proportional for each \(s\in K\) if and only if
\[
 E_i(C)=E_i(D)\quad(i\in J),\qquad \operatorname{sgn}(\alpha_i(C)/\alpha_i(D))\text{ is independent of }i.
\]
These conditions are necessary for \(C\preceq D\), and sufficient for transfer under \(\rr\).
\item Given an initial tower chain \(D\), one can list all normalized initial tower chains \(C\) with \(C\preceq D\) by a terminating algorithm, without any torus hypothesis. Here normalization deletes identities, combines consecutive powers and omits a terminal power.
\end{enumerate}
\end{theorem}
\begin{proof}
The \(q_i>1\) are pairwise coprime, so their classes are independent. We have
\[
 [X_s(C)]=\sum_{i\in J_s}\alpha_i(C)[q_i].
\]
Any nonzero common value under \(\rr\) forces proportionality of the two path classes. For a tower and a power this fails on every single path, since it contains at least two rows with distinct absolute tower multipliers by Lemma~\ref{lemma:distinct-magnitudes-and-nonvanishing-interval-sums}. Under (SC) the multiplicative argument of Section~\ref{sec:reduction-under-schanuel-s-conjecture} applies to the two independent algebraic inputs as separate leaves. That argument requires only independence of the input classes.

All paths contain row \(0\), so their proportionality constants must agree. Thus the ratios of the absolute multipliers are constant. In particular \(u_i^{E_i(C)-E_i(D)}\) is independent of \(i\), hence one by coprimality. This proves the necessity in (2), and the converse follows directly from the class formula.

For (3), first enumerate chains with the required \(E_i\). Fix two distinct rows \(i,j\) and take \(H\ge1\) bounding \(|E_i(D)|,|E_j(D)|\). In the proof of Theorem~\ref{theorem:fixed-progression}, the argument starting at the bound on the common scale uses only this \(H\), the tower updates and \eqref{eq:scale}. In particular the scale before the last tower satisfies
\[
 M\le\bigl(2H+\log_2(\max(g_i,g_j)M)\bigr)^2.
\]
The ensuing effective bounds on the number of towers, their heights and the intervening exponents apply also for \(\ell=3\). They require only \(u_i,u_j\ge2\) and use \(T_b(h)\ge h\) at positive integer bases \(b\ge2\). The torus hypotheses in that theorem were used to obtain a bound on the final exponents from the existence of a collision. Here the given \(D\) supplies it directly. Check admissibility for each candidate, then use Proposition~\ref{proposition:prescribed-chain} on the actual input and target at each leaf.
\end{proof}

Consequently the search for initial chains that reproduce all values of a specified tower chain reduces to a finite comparison after normalization. Every prefix ending at a tower is admissible by Proposition~\ref{proposition:common-direction-in-the-tower-case}. Within the finite list one may decide all pairwise transfers and retain one representative from each minimal equivalence class. If the original chain transfers to the target, its normalization does too, by prepending any omitted terminal power at the leaves. These comparisons do not decide whether an individual collision can be reproduced.

\subsection{When is a terminal power reversible?}

Proposition~\ref{proposition:common-terminal-powers} gives inclusion in one direction. To reverse it, the sign of a real value and the exact phase of a nonreal value both matter.

\Needspace{4.5\baselineskip}
\begin{proposition}[Reversing a terminal power]\label{prop:reverseterminal}
Assume \(\ell\ge3\) in the algebraic tower case. Let \(C\) end at a tower of height at least two and put \(J_*=\bigcap_{s\in K}J_s\). For an integer \(a\) with \(|a|>1\), the value sets for \(C\) and \(P_a\circ C\) under \(\al\) coincide on every nonempty support if and only if one of the following holds.
\begin{enumerate}
\item The \(\alpha_i\) all have the same sign, every \(X_s(C)\) is positive real, and every prime divisor of \(a\) divides \(\prod_{i\in J_*}q_i\).
\item The \(\alpha_i\) are all positive. There is a single nonreal row output, at \(i\in J_*\), and the last tower has height two with base \(-1/L\) at this row, where \(L\) is a positive integer divisible by \(|a|\).
\item The last tower has height three. Its base is a negative even integer \(-Q\) at a single \(i\in J_*\) and a positive integer at every other row. We have \(|a|\mid Q^Q\).
\end{enumerate}
For \(\ell\ge4\), the \(q_i\) are odd. Case (3) is then impossible, and no even terminal power is reversible. The same criterion holds under \(\un\) assuming (SC).
\end{proposition}
\begin{proof}
It suffices to decide \(X_s(C)^a\mapsto X_s(C)\) at each leaf. Fix \(x=X_s(C)\). Its modulus differs from one by independence of the \(q_i\). Thus a tower is necessary. All prime divisors of \(a\) must divide \(\prod_{j\in J_s}q_j\) by the denominator argument of Corollary~\ref{corollary:restriction-on-the-common-exponent}. Since the \(q_j\) are pairwise coprime, every prime divisor of \(a\) must occur on a row in \(J_*\).

The \(\alpha_j\) on a path must have the same sign. Otherwise its modulus is \(u^r\) with primitive \(u=C'/D'>1,\ D'>1\). Write \(r=A'/B'\) in lowest terms. At the first rational tower base \(x^{ak}\), the exponent \(akr\) of its modulus is integral, hence divisible by \(A'\). Every such tower strictly increases the absolute reduced numerator of the exponent, by the argument of Proposition~\ref{proposition:prescribed-chain}, also for a nonreal last output by taking absolute values. This precludes return to \(r\). All paths contain row zero, so the sign is common to all rows.

A negative real output would have to be an integer power of \(x^a\), which is impossible. If \(x>0\), clear the denominators of all \(\alpha_j\) on its path by a common \(b>0\) supported on the primes of that path. Then \(x^b=U^{\pm1}\) with the same prime support. Raise \(x^a\) to \(b\) and use Proposition~\ref{proposition:real-integer-power} to reach \(x\).

Now suppose some \(x\) is nonreal. The last tower recovering \(x\) has a negative rational base \(x^{ak}\), \(k\ne0\), by the block argument. Comparing moduli gives effective exponent \(1/(ak)\) and hence \(\arg x=\pi/(ak)\), since \(|a|>1\).

Write \(Q>1\) for the integer magnitude or reciprocal magnitude of a base of the last tower in \(C\). The sign of \(\alpha_i\) is the sign of the logarithm of the output modulus. At height two the nonreal outputs occur only at bases \(-1/Q\). Their arguments are \(-\pi/Q\) and their multipliers are positive. The common sign therefore forces the base at every row with real output to be a positive integer. At height three the only nonreal outputs come from bases \(-Q\). Their arguments are \((-1)^Q\pi/Q^Q\) and their multipliers have sign \((-1)^Q\). Positive bases must be integers and give positive multipliers. Higher towers have only positive integer bases.

The arguments of nonreal outputs agree in sign and have magnitudes \(\pi/L_j\) for pairwise coprime \(L_j>\ell/2\). Here all real outputs are positive. If a path has at least two nonreal rows, the sum \(S\) of the corresponding \(1/L_j\) has reduced denominator \(L=\prod_jL_j\) and satisfies
\[
 1/L<S\le2\ell/(\ell+1)<2-1/L.
\]
The product on this path is nonreal, and \(\pm S\equiv1/(ak)\pmod2\) would force \(|ak|=L\), impossible. Each nonreal row therefore occurs alone on any path through it, and \(|a|\mid L_i\). Since every prime divisor of \(a\) occurs on a common row and on no other row, \(i\in J_*\). Hence exactly one nonreal row occurs in the entire table. The other rows have positive multipliers, ruling out an odd \(Q\) at height three. This gives (2) or (3).

Conversely put \(N=|x|^L\). In (2) we have \(x^{-L}=-1/N\) and \(L\mid N\), since the exceptional row contributes \(L\) to \(N\) and all other outputs are positive integers. Thus \(P_{N/L}\circ T(2)\circ P_{-L/a}\) takes \(x^a\) back to \(x\). In (3) set \(L=Q^Q\). Then \(x^L=-N\), with \(Q\mid N\) and \(N\) even, so \(L\mid N^N\). Since \(T_{-N}(2)=N^{-N}\), the chain \(P_{N^N/L}\circ T(3)\circ P_{L/a}\) gives \(x\). For \(\un\) under (SC), use Lemma~\ref{lemma:no-return-in-a-unary-chain}.
\end{proof}

\subsection{Powers and heights before a tower}

Compare admissible algebraic initial chains on the same progression, starting with \(\ell\ge3\). We test proportionality of the path classes at every endpoint, a necessary condition for transfer in either direction by Theorem~\ref{thm:comparechains}.

\Needspace{4.5\baselineskip}
\begin{proposition}[A power before a tower]\label{prop:powerbeforetower}
Fix a common prefix \(\Psi\), possibly empty. Consider two chains of the form
\[
 T(h_b)\circ P_{k_b}\circ\cdots\circ T(h_1)\circ P_{k_1}\circ\Psi,\qquad b\ge1,\quad h_j\ge2,
\]
with the same heights and with exponents \(k_j,k'_j\), where \(|k_j|=|k'_j|\) for \(j\ge2\). If the path classes are proportional at every endpoint, then \(k_j=k'_j\) for every \(j\), including \(j=1\). Likewise, changing or deleting just one tower while keeping all other operations fixed cannot preserve proportionality on every path.
\end{proposition}
\begin{proof}
The integers \(E_i\) at the end must agree by Theorem~\ref{thm:comparechains}.

Choose a row with \(u_i\ge5\), which exists since there are at least three pairwise coprime \(u_i>1\). Compare its two running values \(G=|\log|b_i||\) and \(\widetilde G=|\log|\widetilde b_i||\) and set \(z=\log(G/\widetilde G)\). Immediately before the first displayed tower and immediately after the last displayed tower we have the same \(z=\log|k_1/k'_1|\), at the latter stage by \(E_i=E'_i\). Intervening powers preserve \(z\). At a tower of height \(h\), \(G=N\log u_i\) and \(\widetilde G=\widetilde N\log u_i\) for positive integers \(N,\widetilde N\). The following formula for absolute values also holds for even \(u_i\).
\[
 z\longmapsto z+\sigma F_h(G)-\widetilde\sigma F_h(\widetilde G),\qquad \sigma,\widetilde\sigma\in\{\pm1\}.
\]
If \(z\ne0\), the added term has absolute value at least
\[
 |F_h(G)-F_h(\widetilde G)|\ge|G-\widetilde G|=|N-\widetilde N|\log u_i>2|z|,
\]
since \(F'_h\ge1\), \(z=\log(N/\widetilde N)\) and consecutive positive integers have ratio at most two.

Thus \(|z|\) strictly increases. For \(z=0\) it increases whenever the signs differ. It follows that \(z=0\) and the two signs agree at every displayed tower. In particular \(|k_1|=|k'_1|\). At the first power whose signs differed, the two bases for the next tower would be reciprocal rationals of magnitude different from one. Only height two could be used for both, giving opposite update signs, a contradiction.

The same argument forbids changing just one height while retaining the remaining operations. At that tower the two input magnitudes agree, and \(\sigma F_h(G)\) differs from \(\widetilde\sigma F_{h'}(G)\) since \(F_h(G)\) increases strictly with \(h\). This also covers deletion of a tower by regarding the identity as adding zero. The ensuing strict increase of \(|z|\) contradicts its required final value of zero.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{theorem}[Rigidity at height two]\label{thm:heighttworigid}
Let \(C_k=T(2)\circ P_k\) be admissible and algebraic throughout, with \(k\ne0\) and \(\ell\ge4\). If an arbitrary admissible algebraic initial chain \(C\) on the same progression has path classes proportional to those of \(C_k\) at every endpoint, then \(C\) reduces to \(C_k\) on normalization. No bound on the length or heights of \(C\) is required.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:comparechains} forces \(E_i(C)=g_i k\) at all rows because \(|\alpha_i(C_k)|=|k|q_i^k\). In particular \(C\) contains a tower.

Among the rows of \(C\) choose two with \(u_i\ge5\) and the same sign of their first tower base. There are at least three eligible rows before comparing signs. By the sign argument of Section~\ref{sub:scale}, at each tower both rows use the same transformation \(G\mapsto G\exp(\sigma F_h(G))\) of \(G=|\alpha|\log q\), with \(\sigma\in\{1,-1\}\). At the first tower \(G\ge\log5>3/2\), and at every later tower \(G>7\). Indeed, for an intervening power of exponent \(a\), the next integer \(N'_i\) in Section~\ref{sub:scale} equals \(|a|N_i u_i^{\Delta_i}\). For a positive increment this is at least \(5\). For negative increments, each of the coprime integers
\[
 D_i=\frac{u_i^{|\Delta_i|}}{\gcd(N_i,u_i^{|\Delta_i|})}\ge\frac{5^{N_i}}{N_i}\ge5
\]
divides \(a\). Thus each \(N'_i\) is divisible by the other row's \(D_j\).

\lead{Interpolation}
Let \(x=\log q\) vary between the two row values. Start at \(G=x\), multiply by the absolute exponents at powers, and use the indicated real updates at towers. These maps are strictly monotone on the input ranges just established, since \(F'_h\ge1\) and \(G>1\). By induction each intermediate \(G\) stays between the corresponding endpoint values. No tetration at an interpolated base is required.

Put \(R=xG'/G\) and \(f=\log(G/(Mx))\) with the running scale \(M\). Powers leave \(R,f\) unchanged. At a tower put \(s=\sigma GF'_h(G)\), \(v=\sigma F_h(G)\). Then \(0<v/s\le1\), with equality only at height two, and
\[
 (R,f)\longmapsto ((1+s)R,f+v),\qquad x^2(f/x)'=R-1-f.
\]
At the start \(R=1,f=0\). After the first tower \(R-1-f=s-v\), which vanishes precisely at height two.

After each tower,
\[
 R<-\tfrac12\text{ or }R>\tfrac52,\qquad |1+f|\le3|R|.
\]
Indeed the first step has \(|s|>3/2\) and \(|1+v|\le|1+s|\), since \(s,v\) have the same sign and \(|s|\ge|v|>1\). At subsequent steps \(|s|>7\), so \(|(1+s)R|>3\), and
\[
 |1+f+v|\le(3+2|s|)|R|<3|(1+s)R|.
\]
The change in \(R-1-f\) at any such step has magnitude
\[
 |sR-v|\ge\tfrac35|sR|>4|R|\ge|R-1-f|.
\]
Thus \(f/x\) has nonzero derivative everywhere unless there is exactly one tower and it has height two. Its final values at the two endpoints are both \(E_i/g_i=k\). The mean value theorem forces the exceptional form. Its exponent before the tower is \(k\), by the same formula.
\end{proof}

In particular, an even \(k\) before \(T(2)\) cannot be replaced by its odd part by transferring the computations at the leaves, even if the replacement chain may contain arbitrary extra towers. The argument concerns the entire set of attainable values on each support. A proof of separation need not preserve all these values.

\subsection{Rigidity at higher initial heights}

\Needspace{4.5\baselineskip}
\begin{theorem}[A single higher tower]\label{thm:higherrigid}
Suppose \(T(h)\circ P_k\) is admissible and algebraic throughout, with \(\ell\ge4\) and \(h\ge3\). If the path classes of an admissible algebraic initial chain are proportional to those of \(T(h)\circ P_k\) at every endpoint, it reduces to \(T(h)\circ P_k\) on normalization.
\end{theorem}
\begin{proof}
We have \(k>0\), since higher towers require integer bases. Put \(x_i=\log q_i\), \(a_i=g_i k\), \(L_i=T_{q_i^k}(h-3)\), and let \(\epsilon_i\) be the sign of \(w_i^k\). A negative base requires \(h=3\), and all \(q_i\) are odd. By Theorem~\ref{thm:comparechains}, the competing chain has a tower and its final integers must equal
\[
 E_i^*=\epsilon_i a_i u_i^{a_i L_i},\qquad |E_i^*|\log u_i=F_h(kx_i).
\]
A single height-two tower gives constant \(E_i/g_i\), whereas the \(|E_i^*|/g_i\) are distinct. A single higher tower preceded by \(P_b\) requires \(b>0\), and \(b/k\) is a power of every \(u_i\). Thus \(b=k\), and strict increase of the absolute exponents with height gives the required height.

\lead{The last input}
Suppose there are at least two towers. Write \(E_i,M,N_i\) just before the last one. If \(E_i>0\) then \(u_i^{E_i}\mid\Delta_i\), hence \(u_i^{\min(E_i,a_i L_i)}\mid E_i\). This forces \(E_i>a_i L_i\) and \(E_i\ge u_i^{a_i L_i}\). But
\[
 |\Delta_i|\le(a_i+1)E_i\le E_i^2<u_i^{E_i}\le N_i,
\]
a contradiction. Write \(E_i=-c_i\) with \(0\le c_i\le\sqrt M\) by Section~\ref{sub:scale}. By Lemma~\ref{lemma:distinct-magnitudes-and-nonvanishing-interval-sums}, at most one \(c_i\) vanishes.

If the last height is at least three, then \(u_i^{N_i}\mid\Delta_i\), so \(u_i^{\min(N_i,a_i L_i)}\mid c_i\). On a row with \(c_i>0\), if \(N_i\le a_i L_i\) this gives \(N_i<c_i\). Otherwise \(u_i^{a_i L_i}\le c_i\) and \(N_i u_i^{N_i}\le|\Delta_i|\le(a_i+1)c_i\), again giving \(N_i<c_i\) since \(u_i^{N_i}>a_i+1\). Two such rows contradict \eqref{eq:scale}. The last height is two.

\lead{Choosing the three largest rows}
At the last input let \(G_i=N_i\log u_i\) and \(L=\log M\). Since \(|\Delta_i|=N_i\), the reverse triangle inequality and Section~\ref{sub:scale} give
\[
 |G_i-F_h(kx_i)|\le c_i\log u_i\le\tfrac32 L,\qquad G_iG_j\ge M(\log Q)^2\quad(i\ne j).
\]
We claim that the three largest \(q_i\) belong to one sign class of the competitor and have common target sign \(\epsilon_i\). If the competitor has one sign class, its final multipliers have the same sign, so the target multipliers do too by Theorem~\ref{thm:comparechains}. Their signs are precisely the \(\epsilon_i\).

If there are two classes, they are the two signs of \(A+iD\). Within either class the target sign is constant. Suppose the two classes have already split before the last tower, in the sense of Section~\ref{sub:scale}. For every \(i\) in the dominant class and \(j\) in the other we have \(G_i/G_j\ge Q^2\). Then
\[
 G_i-G_j\ge(Q-Q^{-1})\sqrt M\log Q>3L,
\]
since \(Q\ge3\) and \(3\log M/\sqrt M\le6/e\). Thus \(q_i>q_j\). The two rows adjacent to the sign change have magnitudes below \(|D|\), and all others exceed \(|D|\). Consequently the class of smaller magnitudes consists of a single row of smallest magnitude.

If there are two classes and they have not yet split, the only earlier tower has height two by Section~\ref{sub:scale}. Its preceding exponent \(b\) must be negative since \(E_i=g_i b\le0\). On a class of at least two rows let \(\sigma\) be the common sign of the last increment. This sign must agree with the common \(\epsilon_i\), since a disagreement gives \(N_i<c_i\) at every such row, contrary to \eqref{eq:scale}. Dividing \(E_i+\Delta_i=E_i^*\) by \(\sigma g_i\) gives
\[
 kT_{q_i^k}(h-2)=M q_i^b+\sigma b
\]
on that class. The two sides cannot agree twice, since the left side increases with \(q_i\) and the right side decreases.

\lead{The penultimate update}
Use only the three largest rows, so \(q_i\ge5\), and denote their common target sign by \(\epsilon\). The last update has this sign, since the opposite sign would force a positive update and a negative target, giving \(N_i<c_i\) at all three rows. The penultimate update has negative sign. Otherwise its three input exponents would have to be negative and its input integers would satisfy \(N_i^{\mathrm{in}}\le|E_i^{\mathrm{in}}|\le\sqrt{M_{\mathrm{in}}}\). By \eqref{eq:scale} equality would be forced throughout and all three output exponents would vanish, contrary to Lemma~\ref{lemma:distinct-magnitudes-and-nonvanishing-interval-sums}.

Order these rows by \(x_1<x_2<x_3\). Write \(b\) for the exponent before the first competing tower. If \(|b|=1\), then \(q_1\ge7\). Indeed \(\omega=\pm1\) in this case, so the rows either have one sign or have a single smallest row of opposite sign. With one sign, including both \(3\) and \(5\) would force step two and the forbidden pair \(3,9\). With opposite signs the singleton cannot be divisible by three, since there is another row at distance three.

\lead{Small first bases}
For the curvature estimate below we exclude \(b=-1\), first height two and \(q_1=7\). The full list of magnitudes in increasing order must then be
\[
 (5,7,9,11)\quad\text{or}\quad(5,7,19,31).
\]
For one sign, the only possible predecessor of \(7\) is \(5\), since step four would give \(3,15\), and a further predecessor \(3\) would conflict with \(9\). With opposite signs the singleton has magnitude five and the step is twelve. After the first tower \(E_i=-g_i\). At the next tower each \(q_i\) divides the running scale since \(\gcd(g_i,q_i)=1\) on these lists. Thus for \(p=5\) or the largest prime on the list, and \(p\nmid q_i\), all subsequent increments \(\Delta_i/g_i\) lie in \(p\Z_{(p)}\), since they are integer multiples of \(N_i/g_i=M u_i^{E_i}\) and \(p\mid M\) thereafter. Hence
\[
 \epsilon_i k q_i^{kL_i}\equiv -1\bmod p.
\]
In particular \(5\nmid k\). Modulo \(11\) on the first list, \(5,9,5/9\) all have order five. For \(h=3\) compare \(5^k,9^k\). For \(h\ge4\), \(5\mid L_i\) at \(q_i=5\) and \(5\nmid L_i\) at \(q_i=9\). In either case the congruences force \(5\mid k\), since \(-1\) has order two. Modulo \(31\) on the second list, \(5^3=1\) and \(7^3=2\) in the residue field, with \(2\) of order five. Cubing the ratio of the congruences for \(5,7\) again forces \(5\mid k\), since \(5\nmid L_i\) at \(q_i=7\). Both lists are excluded.

\lead{Curvature}
Use \(x=\log q,\ G,\ f,\ R\) as in Theorem~\ref{thm:heighttworigid}, interpolating from \(x_1\) to \(x_3\) up to the last input. The first tower has input \(G\ge\log7\), since either \(|b|\ge2\) or \(q_1\ge7\). All later inputs have \(G>7\). Indeed a positive first increment gives \(N'_i\ge q_i^{|b|}\ge7\). A negative update followed by a tower gives \(N'_i\ge9\) by the two other denominators, each at least three. Positive updates preserve a lower bound on \(N_i\). As before, monotonicity extends these bounds to the intervening interval.

Put \(\delta=GG''/(G')^2\). Initially \(\delta=0\) and powers preserve it. With \(s=\sigma GF'_\nu(G)\) at a tower of height \(\nu\), differentiation gives
\[
 \delta_{\mathrm{new}}=1+\frac{\delta}{1+s}+\frac{\sigma G^2F''_\nu(G)-1}{(1+s)^2}.
\]
After every tower through the penultimate one, \(|R|>1\) and \(1/4\le\delta\le2\). If the first tower has height two, a minus sign requires \(G\ge\log9>13/6\) by the small-base exclusion and the first two terms of the series for \(4\operatorname{arctanh}(1/2)\). A plus sign needs only \(G\ge\log7\). These give both bounds directly. At later height-two steps use \(|s|>7\). At any higher step \(F_\nu(G)\ge Ge^G>7\) and \(0\le F_\nu F''_\nu\le 2(F'_\nu)^2\). The latter follows directly for \(F_3\) and then by induction from \((\log F_{\nu+1})'=1/G+F'_\nu\). Thus \(|s|\ge F_\nu(G)\) gives
\[
 |\delta_{\mathrm{new}}-1|\le\frac{2}{|s|-1}+\frac{1+2|s|^2/F_\nu(G)}{(|s|-1)^2}<\tfrac34.
\]
In each case \(R_{\mathrm{new}}=(1+s)R\) proves the bound on \(R\).

Let \(H\) be the input value of \(G\) at the penultimate tower and put \(V=F_\nu(H)>0\). This update has sign \(-1\), so \(\nu=2\) or \(3\). At the last input \(G,f,R\) satisfy
\[
 -x^2 f''=R_{\mathrm{in}}^2\bigl(1+(|s|-1)\delta_{\mathrm{in}}+H^2 F''_\nu(H)\bigr)-1\ge0,
\]
where the subscript refers to the input of the penultimate tower. Since \(|R|>1\) and \(xf'=R-1\), \(f\) is strictly monotone and nonpositive on the whole interval by its endpoint values.

\lead{The three equalities}
We must have \(G+\epsilon f=F_h(kx)\) at each of the three rows, since \(f(x_i)=-c_i\log u_i\). If \(R<0\) then \(x(G\pm f)'=GR\pm(R-1)<0\), impossible. Suppose \(R>1\). Now \(G,f\) both increase. For \(\epsilon=1\), \(G+f\) is positive throughout the interval and \(1/G\) is decreasing and convex by \(\delta\le2\). The product rule shows that \(f/G\) is strictly concave. Hence
\[
 \log\frac{G+f}{x}=\log M+f+\log(1+f/G)
\]
is strictly concave. But \(\log(F_h(kx)/x)=\log k+F_{h-1}(kx)\) is convex, precluding equality at three points.

\lead{Negative target bases}
Here \(h=3\). Put \(\rho=-f\). We show that \(G\) is large enough compared with \(\rho\) to retain strict concavity for \(\log((G+\rho)/x)\). Before the penultimate tower there was another negative update since \(R_{\mathrm{in}}<0\). Thus \(|R_{\mathrm{in}}|>1\) and \(\delta_{\mathrm{in}}\ge1/4\). In the formula for \(-x^2 f''\), use \(|s|=V\) at height two and \(H^2 F''_3(H)\ge s^2/(2V)\) at height three. It follows that
\[
 -x^2 f''\ge R^2/(4V).
\]
Just before the first negative update \(N_i\ge|b|g_i\), and its denominators satisfy
\[
 D_i\ge u_i^{N_i}/N_i\ge q_i/g_i\ge e^{x_i}/x_i.
\]
All three \(D_i\) are at least seven and the two at \(i=2,3\) are at least nine. For \(N_i\ge3\) use \(3^{N_i}/N_i\ge9\). For \(N_i=2\) use oddness to get \(D_i\ge u_i^2\), and for \(N_i=1\) use \(|b|=1,\ q_i\ge7\). Thus \(H\) and \(G\) exceed \(\max(7\cdot9,7e^{x_2}/x_2)\), by the two other denominators at every row. Later updates preserve this lower bound since \(3^N/N\ge N\).

Since \(\log H<H/10\) in this range, \(\rho=V-\log(H/(M_{\mathrm{in}}x))>\tfrac9{10}V\). Thus \(\rho_1=\rho(x_1)>4x_2^2\), using \(e^x/x^3\ge e^3/27>20/27\). On the other hand \(G_1>x_1\) by the same denominator bounds, and \eqref{eq:scale} at the last input gives
\[
 \rho_1=\log(Mx_1/G_1)<\log(N_1N_2)<3kx_2,
\]
since \(N_i<G_i<kx_i e^{kx_i}\) and \(\log y<y/2\). Hence \(\rho_1<(3k/2)^2\). As \(\rho_1>(9/10)\cdot7\cdot9\), we have \(k\ge6\) and \(w=kx_1>9\). Using \(e^w>w^4\) and \(\rho\le\rho_1<w^2\), we obtain
\[
 G\ge G_1=we^w-\rho_1>8\rho_1^2+1.
\]
Finally \(R>2\) by the penultimate update and \(-x^2 f''>R^2/(5\rho)\). Put \(Y=G+\rho\). Using \(xY'=(G-1)R+1\) and \(x^2Y''=(G-1)x^2f''+G(R^2-1)\), we get
\[
 x^2(\log(Y/x))''\le\frac{(G-1)x^2f''+\rho+(\rho+2)R^2}{Y}<0.
\]
Indeed the numerator divided by \(R^2\) is less than \(2-7\rho/20<0\), since \(G-1>8\rho^2,\ R>2\) and \(\rho>10\). This contradicts equality with \(\log k+kx\) at the three rows.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{corollary}[Exact transfer for a single initial tower]\label{cor:singletransfer}
Let \(\ell\ge4\). For \(C=T(h)\circ P_k\), \(h\ge2\), and any \(D\), both admissible and algebraic throughout, the following hold under \(\al\).
\begin{enumerate}
\item \(C\preceq D\) if and only if, after deleting identities and combining consecutive powers, \(D=P_a\circ C\) for some nonzero integer \(a\). We allow an implicit \(P_1\).
\item \(D\preceq C\) if and only if \(D\) has this form and either \(|a|=1\) or all three conditions in Proposition~\ref{prop:reverseterminal}\,(1) hold.
\end{enumerate}
Both statements hold under \(\un\) assuming (SC).
\end{corollary}
\begin{proof}
In either direction Theorems~\ref{thm:comparechains}, \ref{thm:heighttworigid} and~\ref{thm:higherrigid} force the stated form of \(D\). The forward transfer uses \(P_a\) at each leaf. For the reverse, only case (1) of Proposition~\ref{prop:reverseterminal} can arise when \(|a|>1\). Indeed case (2) would require \(k<0\), so every base would have modulus less than one, whereas every other row in that case requires a positive integer base. Case (3) requires an even row. Apply Lemma~\ref{lemma:no-return-in-a-unary-chain} for the unrestricted statement.
\end{proof}

Thus no uniform height bound on the common chain can preserve all attainable leaf values. On any fixed admissible positive integer progression of length at least four, \(T(h)\) is irreducible in this sense for every \(h\ge2\). Such progressions exist at every length. Take \(J=\{0,\ldots,\ell-1\}\), a prime \(A>\ell\), and \(D>0\) coprime to \(A\) and divisible by every prime less than \(\ell\). The rows \(A+iD\) are pairwise coprime. The conclusion concerns simultaneous transfer at the leaves. It leaves open reductions that preserve only the existence of a collision.

\section[Density for ordinary powers]{Density for ordinary powers at the integer level}\label{sec:density-for-ordinary-powers-at-the-integer-level}

We now fix \(n=1\) and a finite \(K\) with \(|K|\ge2\). All initial chains in this section are ordinary powers. In the box \(|t|,|W|\le B\), count each pair once if there is at least one collision for at least one of the permitted nonzero exponents \(m\). The denominator consists of the pairs admissible for an ordinary power. All restrictions on trees apply after pruning. For actual algebraic chains we use the product of the multipliers in the proof of Lemma~\ref{lemma:action-of-a-chain}, even on torsion inputs. A nonfinal addition is an addition at a node other than a root.

For a nonroot leaf \(s\) let \(P\) run over all initial segments, including the empty one, of the nonfinal additions on the path from \(s\) toward the root. Here \(\lambda_s\) refers only to the chain acting on \(B_s^m\). Including the common power, the accumulated multiplier is
\[
            \gamma(s,P)=m\lambda_s\prod_{v\in P}\lambda_v .
\]
At the leaf itself this is \(m\lambda_s\).

\Needspace{4.5\baselineskip}
\begin{theorem}[Density in the integer power case]\label{theorem:density-in-the-integer-power-case}
The denominator is \(\asymp_K B^2\). Assume (Z). For each of the following families the number of pairs with a collision is \(o_K(B^2)\).
\begin{enumerate}
\item Allow all algebraic node chains if \(K\cap(-K)=\varnothing\), or if \(K\) satisfies the factorial test below or the binary digit condition of Proposition~\ref{proposition:dyadic-separation}.
\item For arbitrary \(K\), allow all algebraic node chains with positive multipliers after every nonfinal addition.
\item For arbitrary \(K\), allow algebraic node chains for which the multipliers after all nonfinal additions are integers, or for which every \(\gamma(s,P)\) is an integer.
\item For arbitrary \(K\), allow even \(m\) and algebraic node chains satisfying the denominator condition \eqref{eq:prefix} below.
\end{enumerate}
All final multipliers are unrestricted within the algebraic rule. The condition on integral multipliers after nonfinal additions allows arbitrary algebraic leaf chains. Under (ZU) the counts are \(O_K(B^{2-\epsilon_{|K|}})\) with \(\epsilon_{|K|}=1/(|K|^2+1)\) as in Theorem~\ref{theorem:projection-to-two-integer-coordinates}. Part (1) extends to \(\un\) with (SC) added to the stated hypotheses.
\end{theorem}

By Corollary~\ref{corollary:path-classes-and-short-intervals} there is nothing to exclude when \(\ell=3\). Every row has a private prime divisor, so multiplication is settled by Theorem~\ref{theorem:private-prime-ideals-and-multiplicative-separation}. We prove the additive assertions by excluding the identities arising in Section~\ref{sub:trees}. Theorem~\ref{theorem:projection-to-two-integer-coordinates} then applies to finitely many shapes and labelings. The bounds are uniform in \(m\) since the defining varieties do not depend on \(m\).

\subsection{The factorial test and binary digit sums}\label{sub:binary}

Put \(t=Tz,\ W=T\). The raw integer pairs admissible for any nonzero common power are exactly the primitive pairs with all \(|w_j|>1\) pairwise coprime. Their number in the box is \(\asymp_K B^2\) by Proposition~\ref{proposition:the-input-count}. The path functions are
\[
                    B_s=T^{L_s}\prod_{j\in J_s}(z+j).
\]
First take order at \(T=0\), then a valuation in \(z\), obtaining \((L_s,L_sd_s)\). At \(z=0\), \(d_s=1/L_s\). If \(K\cap(-K)=\varnothing\), no function field identity exists. At \(z=1\), negative endpoints have distinct \(d_s=1/L_s\), and positive endpoints have \(d_s=0\) with leading coefficients \(L_s!\). Thus Lemma~\ref{lemma:separation-by-successive-valuations} gives the \emph{factorial test}. It suffices that for a single prime \(p\) the numbers \(v_p(L_s!)/L_s\) on the positive endpoints are distinct. One can interchange sides by reflection.

\Needspace{4.5\baselineskip}
\begin{proposition}[Dyadic separation]\label{proposition:dyadic-separation}
Let \(A,B\) temporarily denote the sets of path lengths on the positive and negative sides, respectively, after a possible reflection. Suppose that for some power \(q=2^k\ge2\),
\[
        A\subset[2,4q),\qquad B\subset[2,2q),\qquad
        i\longmapsto s_2(i)/i\ \text{is injective on }A\cap[2,q),
\]
where \(s_2\) denotes the binary digit sum. Then the two trees cannot agree under \(\rr\) over \(\overline{\C(t,W)}\).
\end{proposition}
\begin{proof}
After taking order at \(T=0\), substitute \(z=1+qu\) and take the \(2\)-adic Gauss valuation in \(u\). For a path of length \(i\) write the first two values as \((i,i(1-D))\). A factor \(z+j\) contributes \(\min(k,v_2(1+j))\) to the second value. Write \(\sigma(a)=\lfloor a/q\rfloor+s_2(a\bmod q)\). Since \(\sum_{h=1}^k\lfloor a/2^h\rfloor=a-\sigma(a)\), the scores on the two sides are
\[
                 D_+(i)=\frac{\sigma(i)}{i},\qquad
                 D_-(i)=\frac{2-k+\sigma(i-2)}{i}.
\]
For \(i\in B\) we have \(\sigma(i-2)=s_2(i-2)\le k\). A positive numerator of \(D_-(i)\) is either one or two. In the first case \(i-2\ge 2^{k-1}-1\), and in the second \(i-2\ge2^k-1\). Hence \(D_-(i)<2/q\).

Normalize each factor by its Gauss value. In the residue field the factors with \(1+j\equiv0,q\bmod 2q\) become \(\bar u,\bar u+1\), respectively, and all others are constant. At \(\bar u=0\) the third value divided by \(i\) is \(\lfloor i/(2q)\rfloor/i\) on \(A\) and \(1/i\) on \(B\). Within a common score the only possible ties are therefore between two lengths in \(A\) below \(2q\).

Any such tied score is at least \(2/q\). Otherwise both digit sums would be at most three and the fractions \(s_2(i)/i\) would agree. Distinct positive integers with at most three set bits cannot have this property. Digit sums \(1,2\) or \(1,3\) would require a power of two to double or triple with the indicated digit sum, which is impossible. Digit sums \(2,3\) would require \(i=2a,\ j=3a\) with \(s_2(a)=2\), but \(3a\) has either two or four set bits according as the two bits of \(a\) are adjacent or separated.

The tied score therefore contains only positive paths. Refine this whole group at \(\bar u=1\) instead. The normalized third value is \(0,1/i,2/i\) on the successive ranges \(i<q,\ q\le i<3q,\ 3q\le i<4q\). The zero values are distinguished by the assumed injectivity. A remaining tie would require lengths \(i,2i\) with \(3q/2\le i<2q\). But \(\sigma(2i)=\sigma(i)+1<2\sigma(i)\) in this range. Thus each group has an injective refinement, as required by Lemma~\ref{lemma:separation-by-successive-valuations}.
\end{proof}

The binary score is injective for lengths of at most six binary digits. To see this, suppose \(i<j\) have equal scores and let \(b=s_2(j)\). The preceding argument excludes \(b\le3\). If \(b=4\), doubling and quadrupling leave only \(s_2(i)=3\), so \(j=4a\), \(s_2(a)=4\), \(a<2^4\). But \(a=2^4-1\) gives \(s_2(3a)=4\). If \(b=5\), the six digits omit one bit, and \(5\mid j\) forces that bit to be \(2^3\). Thus \(j/5=2^3+2+1\), whose first, second and fourth multiples have three bits and whose third multiple has two. If \(b=6\), then \(j=2^6-1\), and the possible shorter lengths \(j/3,2j/3\) both have three bits. This proves injectivity. In particular, if \(q\) is a power of two with \(2\le q\le2^6\) and \(\ell+2\le4q\), orient the shorter side toward \(B\). Its lengths are at most \(\lfloor(\ell+1)/2\rfloor<2q\), and the other lengths are at most \(\ell<4q\).

\Needspace{7\baselineskip}
\subsection{Positive multipliers at nonfinal additions}

\begin{lemma}[A unique minimum for factorial valuations]\label{lemma:a-unique-minimum-for-factorial-valuations}
Every nonempty finite set of lengths \(i\ge2\) has a prime \(p\) for which \(v_p(i!)/i\) has a unique minimum.
\end{lemma}
\begin{proof}
Let \(a\) be the least length. If \(a>2^4\), choose \(a/2<p<2a/3\) by Nagura's theorem~\cite[pp.~180--181]{Nagura} with parameter three for \(a>18\). For \(a=17,18\) take \(p=11\). Then \(v_p(i!)/i=1/i\) on \([a,2p)\), and on \([2p,\infty)\) it is at least \(2/(3p-1)>1/a\). If \(a=2^4\), take \(p=a+1\).

For smaller \(a\) take \(p=2\). Then \(s_2(a)/a\ge1/8\). We show that the ratios \(s_2(i)/i\) at least \(1/8\) are distinct. Put \(u=s_2(i)\), so \(2^u-1\le i\le 8u\). Hence \(u\le5\), and \(u=5\) forces \(i=2^5-1\), leaving reduced numerator five. For \(u=4\), one has \(4\nmid i\), since a multiple of four with four set bits exceeds \(8u\). The reduced numerator is even, leaving only a possible tie with \(u=2\), which doubling excludes. For \(u\le3\) use the digit-sum argument above. The assertion follows from \(v_2(i!)/i=1-s_2(i)/i\).
\end{proof}

One may also make the maximum unique, possibly at a different prime. If \(b\) is the largest length, choose \(b/2<p\le b\) by Bertrand's postulate. The values are zero for \(i<p\) and \(1/i\) otherwise.

\Needspace{4.5\baselineskip}
\begin{proposition}[Positive internal multipliers]\label{proposition:positive-internal-multipliers}
In the power case the identity in Section~\ref{sub:trees} is impossible for every \(K\) if the multipliers after all sums other than the two final nodes are positive. Leaf multipliers and the two final multipliers may have either sign. Work after pruning zero branches.
\end{proposition}
\begin{proof}
Use the valuation at \(T=0\), followed by the order at \(z=1\) or \(-1\) and a prime valuation of the residual coefficient. Give every leaf its valuation vector multiplied by every multiplier on its path to the root, including the common power. Within one tree a unique lexicographic minimum of these vectors gives the actual output valuation if the final multiplier is positive. For a negative final multiplier take the maximum. This follows inductively from positivity after nonfinal additions. A tie elsewhere in the tree can only move that subtree away from a unique winning term.

Let \(D\ne0\) be the extremal first coordinate. Keep the leaves realizing it, and normalize by \(D\), interchanging minimum and maximum for \(D<0\). The next coordinate is \(0\) on one side and \(1/L\) on the other. A winning \(1/L\) is unique. A tie at zero is broken by one of the primes above. Thus the first two output coordinates are determined independently of which prime was used to certify them.

If the two values of \(D\) agree and the normalized extrema have the same type, select the extremum over the union of the two candidate sets, making it unique as above. For opposite types choose the sign of the center to give zero on a minimum candidate and \(1/L\) on a maximum candidate. This is possible unless all candidates lie on the same side. In that case make all their values \(1/L\), which are distinct. Thus the two trees have distinct values.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Integral exponents along paths}

\begin{proposition}[Integral accumulated multipliers]\label{proposition:integral-accumulated-multipliers}
In the power case there is no disjoint additive identity over \(\overline{\C(t,W)}\) when \(\gamma(s,P)\in\Z\) for every nonroot leaf and every initial segment. All multipliers are nonzero rational numbers, and torsion factors at every node are arbitrary.
\end{proposition}
\begin{proof}
Pass to leading terms in the ordered pair of valuations at \(T=0\) and then \(z=1\). Keep the term of lower order at a sum with unequal pairs. At the first cancellation compare the two leading terms with one sign reversed. In the absence of cancellation compare the two final leading terms instead.

Every retained sum has common nonzero \(T\)-order \(h\). Each surviving leaf \(s\) beneath it gives \(h=L_s\gamma(s,P)\) with \(P\) ending just before that sum. Thus \(h\) is an integer multiple of every surviving length. This argument only needs the accumulated exponents to be integral. Final powers have no bearing on this divisibility.

The order at \(z=1\) divided by the \(T\)-order is preserved by unary steps and retained sums. A nonzero ratio \(1/L_s\) can occur at only one negative endpoint. Since the two branches being compared are disjoint, they use only positive endpoints after retention, and their lengths are distinct.

For a leading coefficient of modulus \(A\) and \(T\)-order \(h\) put \(Y=A^{1/h}\). A rational power with a torsion factor preserves \(Y\), a leaf of length \(i\) has size \(g_i=(i!)^{1/i}\), and a sum gives
\[
                  Y=|Y_1^h+\xi Y_2^h|^{1/h},\qquad |\xi|=1 .
\]
Use the leaf length as its representative, passing on the larger representative for \(h>0\) and the smaller one for \(h<0\). We show that an output represented by \(i\) satisfies
\[
              \beta^{-1}i!<Y^i<\beta i!,\qquad \beta=4/3 .
\]
The intervals for \(Y\) are disjoint. For \(i=2,3\), use \((g_3/g_2)^6=9/2>\beta^5\). For \(j\ge4\), AM--GM on \(v(j-v)\), \(1\le v<j\), gives
\[
 (g_j/g_{j-1})^j=\frac{j}{g_{j-1}}
 \ge\sqrt{6j/(j+1)}>\beta^{1+j/(j-1)}.
\]
The last inequality holds at four and improves thereafter. Thus the desired bound excludes cancellation and equality.

\lead{Error control}
For \(2\le i<j\), put \(n=\operatorname{lcm}(i,j)\) and
\[
 x_{ij}=(g_i/g_j)^n\beta^{n/i+n/j},\qquad
 e_{ij}=e_{ji}=\frac{x_{ij}}{n(1-x_{ij})}.
\]
Under the induction hypothesis the smaller summand has modulus at most \(x_{ij}\) times the larger one, since \(|h|\ge n\). Hence the change in \(\log Y\) from the winning child is at most \(-\log(1-x_{ij})/n\le e_{ij}\).

We give a finite rational verification with a geometric tail. For \(j>8\),
\[
                            x_{ij}\le(5/6)^j .
\]
Indeed let \(c=\gcd(i,j)\) and \(d=j-i\). If \(d=1\), the displayed AM--GM estimate gives \(x_{ij}\le\beta(\sqrt{5/27}\,\beta^2)^{j-1}\le(5/6)^j\), the last inequality by checking \(j=9\) and taking successive ratios. If \(d\ge2\), use \(v/g_{v-1}\ge3/\sqrt2\) for every \(v\ge3\) and telescope to get
\[
 x_{ij}\le\left(\frac{\sqrt2}{3}\,\beta^{2/d+1/i}\right)^{id/c}
 \le\left(\frac{\sqrt2}{3}\,\beta^{7/6}\right)^{j/2}
 <(5/6)^j.
\]
Here \(2/d+1/i\le7/6\), separating \(d=2\) from \(d\ge3\), and \(id/c\ge j/2\).

Set \(b=8,\ B=b^2\) and \(R=5/6\). The required rational comparisons are
\[
 \sum_{j>b}\max_{2\le i\le b} e_{ij}<2^{-b},\qquad
 \sup_{i>b}\ i\!\sum_{j\ge2,\,j\ne i} e_{ij}<1-\beta^{-1}.
\]
For \(U=R^B/(1-R^B)\), the tails from \(j=B\) are at most \(U/(B(1-R))\) and \(U/(1-R)\) when \(i<B\). For \(i\ge B\), the whole second sum is at most \((i+1/(1-R))R^i/(1-R^i)\le(B+1/(1-R))U\). For indices below \(B\) substitute the rational values above. For clarity, in the first sum use \(b<j<B\). In the second use \(b<i<B\) and \(2\le j<B,\ j\ne i\). In both finite sums replace each entry by \(2^{-3b}\bigl(1+\lfloor 2^{3b}e_{ij}\rfloor\bigr)\) before adding the stated tails. These upper sums satisfy the displayed strict inequalities by integer arithmetic.

A continuing representative meets different opponents at each step. Thus for representatives above \(b\) the second inequality proves the desired bound, since \(1-\beta^{-1}<\log\beta\). For smaller winners remove opposing branches with large representatives, recursively retaining all small winners. Each removed sum changes the surviving size by a positive factor. By homogeneity absorb this factor into each surviving leaf below it. Along each path the removed opponents are distinct, even if the small winner changes. The first inequality bounds each leaf scaling between \(\rho^{-1}\) and \(\rho\), where \(\rho=(1-2^{-b})^{-1}\).

\lead{Exact induction on subsets}
For a nonempty \(S\subseteq\{2,\ldots,b\}\), store bounds for \(Y^{n_S}\), where \(n_S=\operatorname{lcm}(S)\). At a singleton \(i\) start from \([i!/\rho^i,i!\rho^i]\). For each bipartition raise each child's stored interval to the integral power \(n_S/n_{\rm child}\). For the smaller and larger representatives write the resulting intervals as \([a,b'],[c,d]\), respectively, checking \(b'<c\). For the two possible winners the bounds are
\[
        [c-b',d+b']\quad\text{and}\quad
        [(a^{-1}+c^{-1})^{-1},((b')^{-1}-c^{-1})^{-1}].
\]
These follow from the triangle inequalities at \(|h|=n_S\) and remain valid at every multiple, since the relative contribution and the absolute outer exponent decrease. Take the interval hull for each representative over all bipartitions. Direct rational comparison gives containment in
\(((i!/\beta)^{n_S/i},(i!\beta)^{n_S/i})\)
in all \(\sum_S |S|\) cases. For an explicit verification, visit the subsets in increasing cardinality. For each proper subset containing the least label, pair it with its complement and loop over their two stored representative indices. Update the lower bound by the minimum and the upper by the maximum, separately for each winning index. The resulting \((b-1)2^{b-2}\) intervals all satisfy the strict bounds above. This closes the induction and rules out both a first cancellation and a final equality.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Fractional powers at the leaves}\label{sub:kummer}

\begin{lemma}[M\"obius transforms in an abelian extension]\label{lemma:mobius-transforms-in-an-abelian-extension}
Let \(k\) be algebraically closed of characteristic zero, \(F=k(t)\), and \(L/F\) finite abelian. For an eigenvector \(y\) whose character has order \(N\ge18\) and \(A\in\operatorname{PGL}_2(F)\) not preserving \(\{0,\infty\}\), \(A(y)\) is not a \(q\)-th power in \(L\) for any integer \(q\ge2\).
\end{lemma}
\begin{proof}
Assume \(U^q=A(y)\). Choose a finite nonzero zero or pole \(a\) of \(A\), maximizing \(\deg((y/a)^N)\) if both are possible. Invert if needed to use \(a\) as the zero. With \(X=y/a,\ S=X^N,\ h=\deg S>0\), write
\[
 U^q=C X^d\frac{1-X}{1-cX},\qquad C\in F^\times,\ d\in\Z,\ c\in F,\ c\ne1 .
\]
Here \(c=0\) if the other point is zero or infinity. Thus \(\deg(c^NS)\le h,\ \deg c\le2h/N\). The subgroup fixing \(X\) acts on \(U\) by scalars in \(\mu_q\). By commutativity \(\sigma U/U\) lies in \(F(X)\) for every \(\sigma\) sending \(X\) to \(\zeta X,\ \zeta\in\mu_N\), and
\[
       (\sigma U/U)^q=\zeta^d\frac{1-\zeta X}{1-X}\frac{1-cX}{1-\zeta cX}.
\]
At \(S(P)=1,\ c(P)\ne1\) take the local branch \(X(P)=1\). All branches are unramified there. Choose \(\zeta\ne1\) with \(\zeta c(P)\ne1\). The last factor has order zero, including at a pole of \(c\), so \(q\mid\ord_P(S-1)\). At most \(2h/N\) points of the fiber over \(1\) have \(c(P)=1\). All other points there have multiplicity at least two, so the fiber has at most \(h/2+h/N\) distinct points. If \(s\) counts all distinct zeros and poles of \(S\), \href{https://stacks.math.columbia.edu/tag/0C1B}{Riemann--Hurwitz} for \(S:\mathbb P^1\to\mathbb P^1\) gives
\begin{equation}
 2h-2\ge 2h-s+h-(h/2+h/N),\qquad
                      s\ge(1/2-1/N)h+2 .
 \label{eq:ramification}
\end{equation}

Let \(w\) be any nonzero character component of \(U\). Since the subgroup fixing \(X\) acts on \(U\) by a single character, \(U/w\in F(X)\), and \(w^q\) is an eigenvector in \(F(X)\), a scalar in \(F^\times\) times a power of \(X\). Put \(V=(U/w)(1-cX)\). Then
\begin{equation}
 V^q=C_1 X^e(1-X)(1-cX)^{q-1},\qquad C_1\in F^\times,\ e\in\Z .
 \label{eq:rotations}
\end{equation}
Write \(V=\sum_{j\in I}v_jX^j,\ I\subseteq\{0,\ldots,N-1\},\ v_j\in F^\times,\ n=|I|\). For each \(P\in\mathbb P^1(k)\) choose an extension of \(\ord_P\), and set
\[
 b_P=\ord_P S,\qquad m_P=\min_{j\in I}\big(\ord_P v_j+jb_P/N\big).
\]
This is the minimum order of the rotations of \(V\), since each component is also a constant linear combination of the rotations. At most one rotation per factor \(1-X,1-cX\) raises its order above the minimum of its two terms, so both minima occur simultaneously. Summing \eqref{eq:rotations} yields
\[
 -\sum_P m_P=\frac{h+(q-1)\deg(c^N S)}{qN}\le h/N.
\]
Use degree zero when \(c=0\). For each \(j\), the nonnegative differences \(a_{Pj}=\ord_P v_j+jb_P/N-m_P\) thus sum over \(P\) to at most \(h/N\).

For \(b_P\ne0\), let \(g_P=\gcd(N,|b_P|)\). The \(a_{Pj}\) are multiples of \(g_P/N\), with multiplicity at most \(g_P\) at each value by reduction modulo one. Consequently
\[
 \sum_{j\in I}a_{Pj}\ge\frac{g_P}{N}\sum_{i=0}^{n-1}\left\lfloor i/g_P\right\rfloor
                    \ge\frac{n(n-g_P)}{2N}.
\]
Since \(\sum_{b_P\ne0}g_P\le2h\), summing shows \(nh/N\ge n(sn-2h)/(2N)\). Using \eqref{eq:ramification},
\[
                    n\le4h/s<8N/(N-2)\le N/2 .
\]
There are two consecutive gaps cyclically. Multiply \(V\) by a power of \(X\), changing \(e\) in \eqref{eq:rotations}, to write \(V=P(X)\) with \(P\in F[Z],\ \deg P\le N-3\).

\lead{The logarithmic derivative}
Extend \(D=\partial_t\) by \(DZ=RZ\) with \(R=S'/(NS)\ne0\). Since \(DX=RX\), the equation
\[
 q\frac{DP}{P}=\frac{DC_1}{C_1}+eR+\frac{D(1-Z)}{1-Z}
                          +(q-1)\frac{D(1-cZ)}{1-cZ}
\]
holds at \(Z=X\). After clearing denominators the numerator has degree at most \(N-1\), so this is an identity in \(Z\). Comparing the simple pole at \(Z=1\) gives \(q\ord_{Z=1}P=1\), a contradiction.
\end{proof}

\Needspace{4.5\baselineskip}
\begin{proposition}[Algebraic leaf chains and integral internal multipliers]\label{proposition:algebraic-leaf-chains-and-integral-internal-multipliers}
In the integer power case of Theorem~\ref{theorem:density-in-the-integer-power-case} allow all actual algebraic unary chains on leaves and final nodes. The density conclusion holds for every \(K\) if the multipliers after nonfinal additions are integers of either sign.
\end{proposition}
\begin{proof}
By the six-digit conclusion of Section~\ref{sub:binary} we may assume \(\ell/2>18\).

For a prime \(p\nmid B_s\), the valuation of \(B_s^m\) is zero and remains zero throughout the leaf chain by Lemma~\ref{lemma:action-of-a-chain}. Each rational level used as a multiplier of a tetration is therefore a \(p\)-adic unit. Thus every prime dividing the reduced denominator of \(m\lambda_s\) divides \(B_s\). Such a prime exceeds \(\ell/2\), since every residue modulo any prime at most \(\ell/2\) occurs at least twice in \(J\). In particular it exceeds the lower bound required in Lemma~\ref{lemma:mobius-transforms-in-an-abelian-extension}.

In a putative identity from Section~\ref{sub:trees} raise both outputs to a common positive integer power to clear the denominators of the final multipliers. If all remaining leaf powers are integral, Proposition~\ref{proposition:integral-accumulated-multipliers} applies. Otherwise set \(k=\overline{\C(W)},\ F=k(t)\). Let \(L/F\) be generated by the leaf outputs. The classes of \(B_s\) are independent modulo \(D\)-th powers for every \(D>0\), since orders at \(t=-jW\) restricted to endpoint rows give triangular matrices on both sides with diagonal 1. To see the independence of rotations directly, take \(D\) to be a common denominator and adjoin \(D\)-th roots of the \(B_s\). A proper rotation subgroup of \(\mu_D^b\), with \(b\) the number of leaves, would be killed by a nontrivial character. This would give a monomial in the roots fixed over \(F\) with at least one exponent nonzero modulo \(D\), contradicting the triangular valuations. Restriction to \(L\) gives \(G=\operatorname{Gal}(L/F)\) as a product of cyclic groups of orders the reduced leaf denominators.

All values in the modified trees lie in \(L\). A nonzero \(f\in L\) is an eigenvector precisely when some positive integer power lies in \(F\). Averaging rotations against inverse characters gives the character decomposition over \(F\). Rotating one side fixes the other output, so each final input is an eigenvector. If a root is a leaf, its effective exponent is now integral.

\lead{A minimal sum}
Choose a smallest subtree containing a fractional leaf whose sum, before its output power, is an eigenvector \(y\) of character \(\chi\). Any proper branch containing a fractional leaf has output outside \(F\). For an internal branch this follows by minimality, since its output power is integral. If \(y\in F\), rotating one child at a time forces both children to be in \(F\). Thus \(\chi\) is nontrivial. Its order \(N=[F(y):F]\) satisfies \(N\ge18\), and \(y^N\in F\).

For any \(A\in\operatorname{PGL}_2(F)\), the decomposition of \(A(y)\) contains a nonzero component for \(\chi\) or \(\chi^{-1}\), and only powers of \(\chi\) occur. This follows by polynomial division and
\[
             (1-cy)^{-1}=\frac{1+cy+\cdots+(cy)^{N-1}}{1-(cy)^N},
\]
handling constant denominators or a denominator proportional to \(y\) directly.

If \(A(y)\) is a sum of two branches, a nonzero \(\chi^{\pm1}\) component must be supported on just one child's leaves. Then all powers of \(\chi\) are supported there. Independence of the two rotation groups puts the other child in \(F\), so it uses integral leaves only.

Starting with \(y\), subtract the child in \(F\) and undo torsion and powers of exponent \(\pm1\). Repeat as long as possible. At a leaf or a power with absolute exponent at least two, the output at that step is a M\"obius transform of \(y\). The forward transform from that output to \(y\) sends zero to a finite nonzero value. Indeed the first surviving sibling has only integral leaf powers. A subsequent first zero would contradict Proposition~\ref{proposition:integral-accumulated-multipliers} by cancellation between disjoint integral branches, and a first pole would require an earlier zero. Thus the inverse transform \(A\) does not preserve \(\{0,\infty\}\).

At a leaf \(A(y)\) is itself an eigenvector. Applying a rotation with \(\chi(\sigma)=\zeta_N\) gives \(A(\zeta_N Z)=\xi A(Z)\) on all \(N\) conjugates of \(y\). Three suffice for a M\"obius identity. Since \(\xi\ne1\), the fixed sets force \(A\) to preserve \(\{0,\infty\}\). In the remaining case absorb constants or invert to obtain \(U^q=A(y)\) with \(U\in L^\times,\ q\ge2\). Lemma~\ref{lemma:mobius-transforms-in-an-abelian-extension} excludes this possibility.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Even exponents and the denominators along a path}\label{sub:even}

\begin{proposition}[A condition on each path]\label{proposition:a-condition-on-each-path}
For \(n=1\) take even \(m\ne0\) and algebraic additive trees after pruning. Suppose that for every nonroot leaf \(s\) and every initial segment \(P\),
\begin{equation}
   v_2(\gamma(s,P))=v_2(m\lambda_s)+\sum_{v\in P}v_2(\lambda_v)\ge1 .
 \label{eq:prefix}
\end{equation}

Then the density conclusion of Theorem~\ref{theorem:density-in-the-integer-power-case} holds for the union over all such choices. All multipliers may have either sign.
\end{proposition}
\begin{proof}
Assume \(\ell\ge4\) by Corollary~\ref{corollary:path-classes-and-short-intervals}. No row is even, since otherwise the same parity class of indices would contain at least two even rows. The leaf multipliers have odd denominators by the valuation argument of Corollary~\ref{corollary:restriction-on-the-common-exponent}. Consequently a sufficient condition for \eqref{eq:prefix} is
\[
        \sum_v v_2(\operatorname{den}\lambda_v)<v_2(|m|)
\]
on each path, summing over nonfinal additions. Condition \eqref{eq:prefix} also credits powers of two supplied by the numerators of earlier multipliers.

Every value from the powered leaves onward is positive, since \(m\) is even and the trees use addition. A chain on such inputs acts by the positive real branch of its rational power. Raise the two final outputs to a common positive integer power so that both final node multipliers are integral. If a component in Section~\ref{sub:trees} of dimension two passes through this point, the identity holds on the actual local real branches. Indeed the monomial equations and recursive sums without the final equality give a smooth local graph over \(t,W\), by solving successively with nonzero partial derivatives. A two-dimensional component contained in this graph is locally the whole graph.

Set \(t=Tz,\ W=T\), with the actual sign of \(T\), and let \(|T|\) decrease to zero. The identity continues on the whole real interval in \(z\) avoiding the row zeros and containing the given point. All terms are positive. Retain the lower orders, adding leading coefficients when the two orders agree. Every retained sum has a nonzero common order in \(|T|\), and the two outputs have the same nonzero order \(H\).

\lead{Continuation through the row zeros}
The leading expressions start at \(\left|\prod_{j\in J_s}(z+j)\right|^{m\lambda_s}\). Near \(x=z+j=0\), after \(x=u^D\) for a suitable odd integer \(D>0\), each has the form \(u^{2a}f(u)\), \(a\in\Z\), with \(f\) real analytic and \(f(0)>0\). At a proper node the order is zero or \(m\lambda_s\prod_{v\in P}\lambda_v\) for a leaf below it and the corresponding initial segment. Thus a nonzero order has even numerator and odd denominator by \eqref{eq:prefix}. The cleared final powers are integers, so preserve this property. At a root consisting of a single leaf the cleared exponent is an integer multiple of \(m\). Take a common odd multiple of these denominators. Positive units have analytic real powers, and sums take the least order without cancellation. The same positive identity therefore continues across each zero, in particular to both sides of \(z=0\).

\lead{The first odd logarithmic coefficient}
Divide each order at \(z=0\) by its \(|T|\)-order. This gives \(1/L_s\) at a leaf, is preserved at powers and inherited from a child at sums. Equal final ratios require opposite endpoints of the same length, one in each tree. Each is unique on its side, so every comparison on its selected path is strict.

For a positive leading expression \(f\), put
\[
        a(f)=\lim_{z\downarrow0}\frac{\log f(z)-\log f(-z)}{2z}.
\]
At a leaf, division by the \(|T|\)-order gives \(\operatorname{sgn}(s)H_{|s|}/L_s\), where \(H_r=\sum_{i=1}^r1/i\). Powers preserve this quotient. At sums the ratio at \(z,-z\) is a weighted average of the child ratios with weights proportional to their values at \(-z\). Each child ratio is \(1+2a(f_i)z+o(z)\). Its weight has a limit since each child has a single leading order and positive leading coefficient. A unique least order gives limiting weight one. The limits exist by induction. Thus the two final \(a(f)/H\) have opposite nonzero signs, a contradiction.
\end{proof}

This proves Theorem~\ref{theorem:density-in-the-integer-power-case}. The first part uses Lemma~\ref{lemma:separation-by-successive-valuations} and Proposition~\ref{proposition:dyadic-separation}, the next two use Proposition~\ref{proposition:positive-internal-multipliers}, Proposition~\ref{proposition:integral-accumulated-multipliers} and Proposition~\ref{proposition:algebraic-leaf-chains-and-integral-internal-multipliers}, and the last uses Proposition~\ref{proposition:a-condition-on-each-path}. The extension in the first part follows from Theorem~\ref{theorem:reduction-to-algebraic-evaluations}.

\section[Joint density and the function-field test]{Joint density and the function-field test}\label{sec:joint-density-and-the-function-field-test}

\subsection{Uniformity in the common power}

At \(n=1\) fix a finite \(K\) with \(|K|\ge2\). Let \(N_K(A,B)\) count the triples \((m,t,W)\) with \(0<|m|\le A\), \(|t|,|W|\le B\) giving an admissible power system and a collision under \(\al\). Write \(\operatorname{rad}(a)\) for the product of the distinct prime factors of \(a\).

\Needspace{4.5\baselineskip}
\begin{theorem}[Joint density for all lengths]\label{theorem:joint-density-for-all-lengths}
Assume (Z). Then \(N_K(A,B)=o_K(AB^2)\) as \(A,B\to\infty\) independently. If \(m=m(B)\) satisfies \(\operatorname{rad}(|m|)\to\infty\), the number of colliding pairs for this power is \(o_K(B^2)\). Under (ZU), for every \(0<\eta<1\),
\[
 N_K(A,B)\ll_{K,\eta}B^2A^\eta+A B^{2-\epsilon_{|K|}},
 \qquad \epsilon_{|K|}=\frac{1}{|K|^2+1}.
\]
Adding (SC) to the respective torus hypothesis gives the same conclusions under \(\un\).
\end{theorem}

\Needspace{4.5\baselineskip}
\begin{lemma}[A finite set of leaf multipliers]\label{lemma:a-finite-set-of-leaf-multipliers}
Fix \(K\) at \(n=1\). Assume (Z). Outside a set of \(o_K(B^2)\) admissible integer pairs in the box, every additive \(\rr\)-collision in the power case, after pruning, has an addition with all effective leaf multipliers in one child branch belonging to a fixed finite set \(\Lambda_K\subset\Q^\times\). The effective multiplier acts on \(B_s\), so includes \(m\). Under (ZU) the exceptional set has size \(O_K(B^{2-\epsilon_{|K|}})\).
\end{lemma}
\begin{proof}
Remove \(|W|=1\), costing \(O(B)\). The numerical classes of \(t,W\) and all \(B_s\) are independent. Start with a prime of each farthest endpoint to remove its coefficient successively. It divides no other row and is prime to \(W\). Then use primitivity and \(|t|,|W|>1\).

Use inputs \(b_v\), with \(b_s=B_s(t,W)\) at leaves, and outputs \(u_v\) at nonroots. Include \(t,W\). For each labeled forest impose just the leaf and sum equations. As in Theorem~\ref{theorem:finiteness-for-fixed-inputs}\,(2), equality gives a dependence among the input classes together with \(t,W\). Repeatedly delete a root, promoting its children, when this leaves a dependence. This cannot end with just leaves. Choose any remaining internal root \(r\). Omitting \([b_r(P)]\) leaves an independent set spanning the coordinate classes at the numerical point \(P\).

Apply Theorem~\ref{theorem:projection-to-two-integer-coordinates} to the finitely many forests, using the dimension reduction of Section~\ref{sub:trees}. The reduced variety has dimension at most \(|K|\) since there are at most \(|K|-2\) remaining additions. Outside the union of their exceptional sets choose an optimal \(Y\) through \(P\) by minimizing defect and then maximizing dimension. Since \eqref{eq:exceptional-fibres} fails, \(D_Y(P)\ge2\). Write \(L\) for the specialization kernel and \(B'\) for the span on \(Y\) of \(t,W,b_w\) for \(w\ne r\). Thus \(V_Y=B'\oplus L\). For each nonroot take
\[
              M_v=[u_v]-\lambda_v[b_v]\ \in L .
\]
Clearing denominators and using the recursion shows that \(t,W\) and representatives of any basis of the span of the \(M_v\) generate a field over which all coordinates are algebraic. Hence \(d_Y-2\le\rk\{M_v\}\le\dim L\le d_Y-2\). Every inequality is an equality, and the displayed generators form a transcendence basis.

\lead{A mixed derivative}
Apply the argument of Theorem~\ref{theorem:finiteness-for-fixed-inputs}\,(2) with \(t,W\) as two extra basis elements. Use the relations
\begin{equation}
 \sum_{v\ \mathrm{nonroot}}c_v[u_v]
     =d_t[t]+d_W[W]+\sum_{w\ne r}d_w[b_w]
 \label{eq:varying-relation}
\end{equation}
in \(V_Y\). If each branch of \(r\) contained a leaf absent from every such relation, their monomials could be chosen as independent variables \(x,y\) in the basis. Both derivations fix \(t,W\), so all leaf inputs are constant for them. For \(b_r=f+g\) the same mixed derivative \(\partial_y(\partial_x b_r/b_r)=-f_xg_y/(f+g)^2\) would be nonzero, whereas the functional vanishes on \(B'\) and every \(M_v\). This contradicts \(V_Y=B'\oplus L\).

Thus for every leaf \(i\) in one branch a relation exists with \(c_i\ne0\). Choose one for each leaf where possible and record the nonzero ratios \(d_i/c_i\). Specialization gives \(\lambda_i=d_i/c_i\) by independence. The choices of forest, root and optimal \(Y\) form a finite list by (Z).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem:joint-density-for-all-lengths}]
Multiplicative collisions are impossible by endpoint primes. Let \(L\) be the lcm of the absolute reduced numerators in \(\Lambda_K\), using 1 for the empty set. At an actual leaf acting on \(B_s^m\) the denominator of its multiplier is supported on primes dividing \(B_s\), by the valuation argument of Corollary~\ref{corollary:restriction-on-the-common-exponent}, which works at every length. Lemma~\ref{lemma:a-finite-set-of-leaf-multipliers} therefore gives
\[
        v_p(m)\le v_p(L)\quad(p\nmid B_s)
\]
at some leaf \(s\) outside the common exceptional set. In particular all primes of \(m\) divide \(L\prod_j |w_j|\).

For \(0<\varepsilon<1\) put \(g(n)=\prod_{p\mid n}(1-p^{-\varepsilon})^{-1}\). At each such pair the number of possible \(m\) is bounded by \(2A^\varepsilon g(L)\prod_jg(|w_j|)\), using \(1\le(A/|m|)^\varepsilon\) and summing geometric series. Expanding over squarefree divisors gives
\[
 \sum_{1\le n\le X}g(n)^\ell
  \le X\prod_p\left(1+\frac{(1-p^{-\varepsilon})^{-\ell}-1}{p}\right)
  \ll_{K,\varepsilon}X.
\]
Each absolute row value occurs \(O(B)\) times and is \(O_K(B)\). H\"older's inequality over the \(\ell\) rows now gives
\[
      N_K(A,B)\ll_{K,\varepsilon} B^2 A^\varepsilon + A\,o_K(B^2).
\]
The second term uses the same exceptional pairs for all \(A\). Under (ZU), Lemma~\ref{lemma:a-finite-set-of-leaf-multipliers} bounds it by \(O_K(A B^{2-\epsilon_{|K|}})\). The denominator has order \(AB^2\) by Proposition~\ref{proposition:the-input-count}. This proves the joint estimate.

\lead{An estimate for a prescribed exponent}
Let \(d=\prod_{p\mid m,\,p\nmid L}p\). On the good set \(d\mid\prod_j|w_j|\), so \(d\ll_K B^\ell\). Choose one row per prime. For each \(W\) this puts \(t\) in a single residue class modulo \(d\). The count is \(O_K(\ell^{\omega(d)}B(B/d+1))\), where \(\omega(d)\) counts prime factors. Using \(\ell^{\omega(d)}\ll_{K,\eta}d^\eta\) with \(\eta=\varepsilon/\ell\) gives
\[
 O_{K,\varepsilon}\!\left(B^2/\operatorname{rad}(|m|)^{1-\varepsilon}
                       +B^{1+\varepsilon}\right)+o_K(B^2).
\]
Under (ZU) the last error is \(O_K(B^{2-\epsilon_{|K|}})\). In particular \(\operatorname{rad}(|m|)\to\infty\) suffices. For any prime \(p\le\ell/2\) no row is divisible by \(p\), so the union over all \(m\) with \(v_p(m)>v_p(L)\) also has density zero. Theorem~\ref{theorem:reduction-to-algebraic-evaluations} gives the extension under (SC).
\end{proof}

\Needspace{7\baselineskip}
\subsection{A decision procedure over the function field}

\begin{theorem}[A zero--one law for the rational multiplier rule]\label{theorem:a-zero-one-law-for-the-rational-multiplier-rule}
In the power case at \(n=1\), fix any finite \(K\) with \(|K|\ge2\). If two disjoint additive trees agree under \(\rr\) over \(\overline{\C(t,W)}\), every admissible integer pair admits an \(\rr\)-collision. In the absence of an identity, the relative density of such pairs is zero under (Z). Under (Z) and (ZE) a terminating algorithm decides which alternative holds. The decision is independent of the nonzero common power.
\end{theorem}
\begin{proof}
Absorb \(m\) into the arbitrary rational leaf multipliers. Use the fixed variety in Section~\ref{sub:trees} with coordinates \(t,W,b_v,u_v\). In an identity with the fewest leaves, let \(Y\) be the irreducible locus of the coordinates over \(\C\). It has dimension two. Among irreducible subvarieties containing \(Y\), choose \(H\) minimizing defect and then maximizing dimension. Thus \(H\) is optimal.

Write each power relation as
\[
 M_v=u_v^{a_v}b_v^{-c_v}=\eta_v\ \text{on }Y,\qquad
 a_v>0,\ c_v\ne0,\ \eta_v\in\mu_\infty.
\]
On \(H\) the group generated by \(M_v/\eta_v\) has no nontrivial constants, by restriction to \(Y\). Choose an integral basis \(z_1,\ldots,z_g\) of this free abelian group. All coordinates are algebraic over \(\C(t,W,z_1,\ldots,z_g)\) by recursion. The classes of the \(z_i\) lie in the restriction kernel, so
\[
                 \dim H-2\le g\le r_H-r_Y\le\dim H-2.
\]
The last inequality is the defect comparison. Thus the \(z_i\) are algebraically independent over \(\C(t,W)\).

\lead{Finitely many child ratios over the base}
Apply the lexicographic monomial valuation in the \(z_i\) over \(F=\overline{\C(t,W)}\). Each \(M_v\) has leading coefficient \(\eta_v\). The first cancellation or discarded term gives a smaller identity as in Lemma~\ref{lemma:uniform-child-ratios}. Hence every coordinate is a rational monomial in the \(z_i\) times an element of \(F\), with matching exponents at every addition. The ratios \(x_v=u_l/u_r\) and \(y_v=b_v/u_r=1+x_v\) are algebraic over \(\C(t,W)\) on \(H\).

Each input of this minimal identity has nonzero \(T\)-order for \(t=Tz,\ W=T\). Indeed a first leading cancellation would give a smaller identity by keeping the leading terms of the two children, restoring their common \(T\)-power. Earlier sums of unequal orders only remove branches and permit composition of powers. Without cancellation the order is inherited and multiplied by a nonzero rational number. Thus no input is torsion. Sibling input classes are independent, since proportionality would allow the two children alone to give a smaller identity by adjusting the final powers.

Enumerate the labeled trees and list the optimal \(H\) in each component by (ZE). Keep only those with \(t,W\) independent and every \(x_v\) algebraic over \(\C(t,W)\). These are dimension tests on projections. On each such \(H\) work with the classes of the leaf inputs and the monomials \(x_v,y_v\). The relations modulo roots of unity are the rational span of the character relations of the special closure. They can be found by enumerating integer characters constant on that closure until their rank reaches its codimension.

These relations remain exact on restriction from \(H\) to the locus \(Y\) of any minimal identity it contains. Indeed every monomial under consideration is algebraic over \(\C(t,W)\). If its restriction is a root of unity, the minimal polynomial over this field has that root after restriction. Since \(t,W\) remain independent, the same polynomial has this root already over the base field. Irreducibility shows that the monomial was that constant on \(H\).

\lead{Reconstruction}
Begin with \(A_s=[B_s]\). At each addition test independence of the children and solve
\[
 [x_v]=\lambda_l A_l-\lambda_r A_r,\qquad
 A_v=\lambda_r A_r+[y_v],\qquad \lambda_l,\lambda_r\in\Q^\times.
\]
Skip the candidate if independence or solvability fails. The solution is unique at every retained step. The final criterion is proportionality of the two nonzero root input classes. By the preceding argument a minimal identity passes all these tests.

Conversely embed the algebraic part of \(\C(H)\) over \(\C(t,W)\) into \(F\). Use the same embedding for all the ratios. Given the two input functions, choose powers of the required slopes. The first equality says their ratio differs from \(x_v\) by torsion, so adjust the phase of one output to get precisely \(x_v\). The input to the next chain then has class \(A_v\), and is nonzero because \(y_v\ne0\). At the end the same freedom gives exact equality. This proves the decision assertion.

\lead{Specialization to algebraic inputs}
An identity gives a collision at every algebraic pair \((t_*,W_*)\) with all leaf inputs nonzero. Take the lexicographic monomial valuation in \(t-t_*,W-W_*\) over \(\C\), extended to \(\overline{\C(t,W)}\). Its residue field is \(\C\) as in the proof of Theorem~\ref{theorem:finiteness-for-fixed-inputs}\,(1). All leaf inputs are units. Each power equation preserves units, and the residues satisfy the same equation with its torsion factor. If a first addition gives a nonunit, its two summands have opposite nonzero residues. Squaring these gives a collision on their two disjoint child supports. Otherwise the final equality passes to the residues. All residues used are algebraic by recursion from the specialized leaves.

If no identity exists, Section~\ref{sub:trees} and (Z) give \(o_K(B^2)\) pairs, with the bound \(O_K(B^{2-\epsilon_{|K|}})\) under (ZU). The denominator is of order \(B^2\) by Proposition~\ref{proposition:the-input-count}.
\end{proof}

A negative decision gives the same zero-density conclusion for \(\al\), and under (SC) also for \(\un\). A positive decision constructs witnesses only for the rule with arbitrary rational powers and torsion factors.

\Needspace{7\baselineskip}
\subsection{Ordinary powers in a common direction}\label{sub:directions}

\begin{corollary}[Powers on cyclotomic lines]\label{corollary:power-lines}
Fix \(n,K\) with \(|K|\ge2\). Restrict to admissible common directions and use the underlying integer parameters \(A_0,D_0\) in \(t=\omega A_0,\ W=\omega D_0\).
\begin{enumerate}
\item The conclusions of Theorem~\ref{theorem:density-in-the-integer-power-case}\,(1)--(3) hold with these parameters. Part (4) holds if, in addition, \(\omega^{mL_s}=1\) for every leaf used.
\item The joint count and the estimate for \(\operatorname{rad}(|m|)\to\infty\) in Theorem~\ref{theorem:joint-density-for-all-lengths} hold with constants also depending on \(n\).
\end{enumerate}
Use the same hypotheses as in the respective statements. Every admissible even power at any cyclotomic level lies on such a line, as does every admissible power at \(n=2\) when \(\ell\ge4\). The extra phase condition for part (4) still applies.
\end{corollary}
\begin{proof}
Write \(B_s=\omega^{L_s}\prod_{j\in J_s}(A_0+jD_0)\). The phase is torsion. It changes neither the class relations in Lemma~\ref{lemma:a-finite-set-of-leaf-multipliers} nor the primes allowed in the denominators. The proofs of (1)--(3), including the Kummer argument, permit these torsion factors. In (4) the extra hypothesis restores the positive real branches. Sum over the \(d\) directions modulo sign, counted in Proposition~\ref{proposition:the-input-count}. The final assertions follow from Theorems~\ref{theorem:sufficient-conditions-for-a-common-direction} and~\ref{theorem:a-bound-simultaneous-in-the-exponent}.
\end{proof}

Fix \(n,K\) with \(d\ge2\) and \(\ell\ge4d\). For \(|m|\ge d-1\) every admissible pair lies in a common direction by Proposition~\ref{proposition:uniformity-in-the-visited-interval}. Under (Z) the relative density of algebraic collisions therefore tends to zero as \(B\to\infty\) for any \(m=m(B)\) with \(\operatorname{rad}(|m|)\to\infty\).

\clearpage
\section[Relative density at higher levels]{Relative density at higher cyclotomic levels}\label{sec:cyclotomic-density}

Among the \(N_{n,K}(B)\) admissible pairs of Section~\ref{sec:prime-divisors-of-coefficients-and-density}, let \(C_{n,K}(B)\) count those giving a collision under \(\al\) for some admissible initial chain. The witnesses may vary with the pair.

\Needspace{4.5\baselineskip}
\begin{theorem}[Relative density for all initial chains]\label{theorem:cyclotomic-density}
Let \(n\ge3\) and \(|K|\ge2\). Assume (Z). Then
\[
                \lim_{B\to\infty}\frac{C_{n,K}(B)}{N_{n,K}(B)}=0.
\]
For \(\ell=3\) the numerator is identically zero. For \(\ell\ge4\) it is \(o_{n,K}(B^{2d-2})\), and under (ZU) it is \(O_{n,K}(B^{2d-2-\epsilon})\) for some \(\epsilon>0\). The relative conclusion also holds on the slice \(m=1\) or \(m=-1\). Adding (SC) to the respective torus hypothesis gives the corresponding assertions under \(\un\).
\end{theorem}

Integer powers commute with embeddings. The base of a first tower must be rational, so all conjugate computations of this base have the same output.

\Needspace{4.5\baselineskip}
\begin{lemma}[Projection of conjugate computations]\label{lemma:conjugate-computations}
Fix \(n,K\) and \(d+1<k\le2d\). Choose any \(k\) coefficient positions of \((t,W)\). Consider pairs giving a pruned additive collision under \(\al\) with inputs \(B_s^m\) for some \(m\ne0\), without imposing the coefficient test. Under (Z), the number of distinct projected tuples in \([-B,B]^k\) is \(o_{n,K}(B^k)\). Under (ZU) it is \(O_{n,K}(B^{k-\epsilon})\) for some \(\epsilon>0\). If the node chains contain only integer powers, it suffices that \(d<k\le2d\).
\end{lemma}
\begin{proof}
Use only the surviving leaves, all with nonzero inputs. Tuples with a zero among the chosen positions contribute \(O_k(B^{k-1})\) in total. For the other tuples split according to which remaining coefficients are zero. Set them to zero and take the nonzero coefficients as torus coordinates, the chosen \(k\) first. For each \(\sigma\in\operatorname{Gal}(E/\Q)\) write
\[
           t_\sigma=\sum_{h=0}^{d-1}t_h\sigma(\zeta)^h,\qquad
           W_\sigma=\sum_{h=0}^{d-1}W_h\sigma(\zeta)^h.
\]
These \(d\) pairs determine every coefficient by the invertible evaluation matrix.

\lead{Computations to retain}
If the trees contain no tetration of height at least two, retain both trees. Otherwise choose a tetration of height at least two with no earlier such operation among its dependencies. Retain just the computation of its base. This consists of sums and integer powers, using \(P_1\) for an unchanged value. That base belongs to \(\Q\) by Lemma~\ref{lemma:forms-of-algebraic-tetration}. In both cases absorb \(m\) into the leaf powers.

For each retained shape construct a closed subvariety \(X\) of a torus. At each embedding introduce nonzero coordinates \(b_{\sigma,v},u_{\sigma,v}\) for the input and output of each node. At leaf \(s\) impose \(b_{\sigma,s}=B_s(t_\sigma,W_\sigma)\), and at each internal node impose the sum of the child outputs as its input. In the first case impose equality of the two root outputs separately at each embedding. In the second impose equality of the single root output across all embeddings. These finitely many varieties are independent of every exponent. At an actual witness \(P\) we have, in addition,
\[
                  u_{\sigma,v} b_{\sigma,v}^{-a_v}=1,\qquad
                          a_v\in\Z\setminus\{0\}.
\]
Indeed the retained computation takes place inside \(E\), and embeddings respect integer powers and sums.

\lead{Dimension after imposing the powers}
If \eqref{eq:exceptional-fibres} fails, some irreducible \(Y\) through \(P\) has \(D_Y(P)\ge k\). As in Section~\ref{sub:trees}, fix a maximal independent family of the displayed monomials on \(Y\) at their values at \(P\). Their rank is at most \(e_Y(P)\). An irreducible component through \(P\) has dimension at least \(d_Y-e_Y(P)\ge k\). All remaining monomials have a power constant there, hence are constant with value one. On this component the \(d\) pairs determine the coefficients and the entire computation. Projection to the \(d\) pairs therefore preserves dimension.

In the first case, Proposition~\ref{proposition:integral-accumulated-multipliers} excludes a rational function identity between the two disjoint trees. Each pair thus belongs to a set of dimension at most one, so the component has dimension at most \(d\).

In the second case the retained tree computes a nonconstant rational function \(F(t,W)\). Indeed, as a function of \(t\) over \(\C(W)\), each \(B_s\) is monic of positive degree. Sums and nonzero integer powers preserve a positive rational leading coefficient and a nonzero degree at infinity, allowing either sign of the degree. There is no cancellation when degrees agree. For any fixed finite value \(q\), the locus \(F=q\) on the domain of this computation has dimension at most one. Allowing one common \(q\) for all conjugates gives dimension at most \(d+1\).

Both dimension bounds contradict the respective lower bound \(k\). Thus \eqref{eq:exceptional-fibres} holds at every witness. Apply Theorem~\ref{theorem:projection-to-two-integer-coordinates} to the finitely many varieties.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem:cyclotomic-density}]
Corollary~\ref{corollary:path-classes-and-short-intervals} settles \(\ell=3\), with a positive-density denominator at \(m=1\) by Theorem~\ref{theorem:full-support-in-primitive-systems}. Let \(\ell\ge4\). Theorem~\ref{theorem:a-bound-simultaneous-in-the-exponent} gives \(N_{n,K}(B)\asymp_{n,K}B^{2d-2}\), with the same leading term for \(m=\pm1\) separately. Inputs admitting \(|m|>1\) contribute a power saving, and inputs admitting an algebraic tower chain contribute \(O_{n,K}(B^2)\) by Proposition~\ref{proposition:the-input-count}. There are only finitely many exceptional multiplicative triples by Theorem~\ref{theorem:finiteness-of-exceptional-data}.

It remains to count additive collisions at \(|m|=1\). Every such pair has \(t_h=W_h=0\) for some \(h\). On each of these \(d\) planes the other \(k=2d-2\) coordinates determine the pair. Since \(d\ge4\), we have \(2d-2>d+1\). Lemma~\ref{lemma:conjugate-computations} now proves the desired estimates. Under (SC), Lemma~\ref{lemma:no-return-in-a-unary-chain} identifies the admissible input sets and Theorem~\ref{theorem:reduction-to-algebraic-evaluations} identifies the existence of collisions.
\end{proof}

\subsection{Joint counts at every level}

For positive integers \(A,B\), let \(D_{n,K}(A,B)\) count admissible triples \((m,t,W)\) with \(0<|m|\le A\) and the coefficients in \([-B,B]\). Let \(J_{n,K}(A,B)\) count those admitting a collision under \(\al\) at that power.

\Needspace{4.5\baselineskip}
\begin{theorem}[Joint density at every level]\label{theorem:all-level-joint}
Fix \(n\ge1\) and \(K\) with \(|K|\ge2\). Under (Z),
\[
                \frac{J_{n,K}(A,B)}{D_{n,K}(A,B)}\longrightarrow0
                        \qquad(A,B\to\infty\text{ independently}).
\]
For \(n\ge3\) the convergence as \(B\to\infty\) is uniform over all \(A\ge1\). Under (ZU) in these levels the ratio is \(O_{n,K}(B^{-\epsilon})\) for some \(\epsilon>0\), uniformly in \(A\). Adding (SC) to the respective torus hypothesis gives the same conclusions for \(\un\).
\end{theorem}
\begin{proof}
For \(\ell=3\) no such collision exists. For \(\ell\ge4\) the cases \(n=1,2\) follow from Theorem~\ref{theorem:joint-density-for-all-lengths} and Corollary~\ref{corollary:power-lines}. Suppose \(n\ge3\), and put \(k=2d-2\).

Outside the common directions, the number of admissible exponents per pair is bounded solely in terms of \(n\), by Theorem~\ref{theorem:finiteness-for-a-fixed-arithmetic-progression}. Thus these pairs contribute at most \(O_n(C_{n,K}(B))=o_{n,K}(B^k)\) collisions to the triple count, uniformly in \(A\). On each common direction all nonzero exponents are admissible whenever one is. In fact, unconditionally and uniformly in \(A\ge1\),
\[
 D_{n,K}(A,B)=2A H_{n,K}(B)+2c_{n,K}(2B+1)^k+o_{n,K}(B^k).
\]
Indeed the first term counts the common directions. Outside them only the exponents \(\pm1\) contribute to the main term, by the uniform bound per pair and Theorem~\ref{theorem:a-bound-simultaneous-in-the-exponent}. Subtracting the common directions from each of the two slices \(m=\pm1\) costs \(O_{n,K}(B^2)\).

On the common directions, Theorem~\ref{theorem:joint-density-for-all-lengths} and its proof with \(\varepsilon=1/2\) give \(O_{n,K}(B^2\sqrt A)+A\,o_{n,K}(B^2)\) with the same error function for every \(A\). Since \(D_{n,K}(A,B)\asymp_{n,K}B^k+AB^2\) and
\[
             \frac{B^2\sqrt A}{B^k+AB^2}\le \tfrac12 B^{1-k/2},
\]
the result follows uniformly. Under (ZU) both error terms in the numerator admit power savings by Theorems~\ref{theorem:cyclotomic-density} and~\ref{theorem:joint-density-for-all-lengths}. Use Theorem~\ref{theorem:reduction-to-algebraic-evaluations} for the last assertion.
\end{proof}

\subsection{Remaining questions}
At \(n=1,2\) relative density zero for arbitrary endpoint sets and algebraic chains is still open in general, even at \(m=1\). At higher levels uniformity in the cutoff for \(|m|\) does not settle the general case of a fixed \(|m|>1\). In every case a density bound allows individual exceptions. For fixed \(n,J\), Theorem~\ref{theorem:finiteness-of-exceptional-data} proves finiteness of the exceptional power triples. Our enumeration in Proposition~\ref{proposition:computing-candidate-lists} assumes (ZE). Emptiness remains open. For addition, realizing rational multipliers by actual chains remains an obstacle. General UUHC remains open.

\begingroup
\fontsize{9.8}{11.6}\selectfont
\phantomsection
\section*{Author contributions and use of AI}
\markboth{Open questions and contributions}{}
\addcontentsline{toc}{section}{Author contributions and use of AI}
\noindent\textbf{Kyeonghun Min.} Min formulated UUHC and its predecessors. He designed the cyclotomic paths, the coefficient and primitivity conditions, and the recursive grammar with a nonempty chain at each node. He distinguished the existence of a collision from preservation of a value set on a fixed support. He proposed restricting powers to negative exponents and tetration to positive heights, reducing to algebraic evaluations under Schanuel's conjecture, constructing coprime coefficients, studying sums of radicals, and returning to the zeros of exponential sums. He proposed the Zilber--Pink approach to fixed inputs, examined coprimality under changes of exponent, and supplied the leaf construction for transfer along divisible powers.

Min proposed a common chain of powers and tetrations before path multiplication, and a single binary operation for both trees. He asked for collision densities among input pairs, including at fixed powers, and proposed algebraic geometry for arbitrary finite endpoint sets. He asked how the order of multiplication and fractional powers affect transfer. He suggested Vojta's conjecture and the extended Riemann hypothesis.

\medskip\noindent\textbf{Earlier assistance.} The contribution record in~\cite{Min} credits OpenAI's ChatGPT with work on the statements and proofs for heights and exponents, quadratic formulations, Schanuel's conjecture, algebraic addition and multiplication, private prime ideals, density, relation lattices, common directions and sums of radicals. This included the admissibility hypotheses for transfer, preservation of coprimality in a common direction, reduction to minimal admissible exponents, and the use of the ESS theorem in Theorem~\ref{theorem:uniform-bound-on-the-number-of-zeros}. An AI assistant developed the fixed-input finiteness proof from Min's proposal. AI tools also assisted with counterexample searches, the Lean specification, drafting, proofreading and typesetting. OpenAI Codex helped prepare the Korean revision of the manuscript dated 19 December 2026 and its English translation.

\medskip\noindent\textbf{Present revision.} OpenAI's ChatGPT and Codex assisted with the least-exponent convention and the proofs for the common initial chain. Codex developed the local constructions, the estimates over varying powers, the restrictions on short intervals and low levels, the torus projection and valuation arguments, and the density proofs for towers, ordinary powers and conjugate computations. Codex developed the decision procedures, phase analysis, sharp node bounds, the divisibility and curvature proofs for transfer, the height and prime divisor arguments for varying intervals, the quadratic residue tests, and the proofs on rank, relation coefficients and paired endpoints. Codex agents separately reviewed proofs and hypotheses, checked sources, ran numerical and symbolic tests and edited the mathematical English. Codex prepared the programs, logs, integrated text and \LaTeX{} source and checked the layout and cross-references.

\phantomsection
\pdfbookmark[1]{Computational verification}{computations}
\section*{Computational verification}
Proposition~\ref{proposition:integral-accumulated-multipliers} states the recurrence and tail estimates for a finite computation. Two programs agree on both ends of every required interval. Independent programs also verify the two rank tests in Proposition~\ref{prop:rowtest}. Other checks cover local constructions and unary chains. \href{https://github.com/google-deepmind/formal-conjectures/issues/10483}{Formal Conjectures issue 10483} gives an earlier Lean specification without primitivity or the new common chain. It leaves the conjecture unproved. The arguments here, including finiteness and density, still require independent review.

\phantomsection
\section*{Acknowledgments}
\addcontentsline{toc}{section}{Acknowledgments}
The author thanks \mbox{Bo Cowgill} for identifying issues in the Lean formalization and suggesting improvements to the definitions of tetration and the conjecture. He also thanks Professor \mbox{Keunyoung Jeong} of Chonnam National University for comments on the introduction, notation, clarity of definitions and mathematical motivation. These acknowledgments imply neither endorsement of the conjecture nor verification of the proofs by either person.

\endgroup
\clearpage
\begingroup
\fontsize{9}{10.2}\selectfont
\setlength{\emergencystretch}{3em}
\phantomsection

\endgroup
\end{document}